\documentclass{amsart}
\usepackage[a4paper,margin=0.98in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newtheorem*{statement9}{Theorem 1}
\newtheorem*{statement12}{Corollary 1.1}
\newtheorem*{statement16}{Corollary 1.2}
\newtheorem*{statement18}{Corollary 1.3}
\newtheorem*{statement28}{Lemma 2.1}
\newtheorem*{statement32}{Lemma 2.2}
\newtheorem*{statement37}{Lemma 2.3}
\newtheorem*{statement48}{Lemma 3.1}
\newtheorem*{statement56}{Lemma 3.2}
\newtheorem*{statement68}{Lemma 3.3}
\newtheorem*{statement79}{Proposition 4.1}
\newtheorem*{statement92}{Corollary 4.2}
\newtheorem*{statement96}{Lemma 5.1}
\newtheorem*{statement101}{Proposition 5.2}
\newtheorem*{statement122}{Theorem 6.1}
\newtheorem*{statement129}{Corollary 6.2}
\newtheorem*{statement134}{Theorem 6.3}
\newtheorem*{statement150}{Theorem 6.4}
\newtheorem*{statement242}{Proposition 7.3}
\newtheorem*{statement250}{Theorem 7.4}
\newtheorem*{statement260}{Proposition 7.5}
\newtheorem*{statement267}{Corollary 7.6}
\newtheorem*{statement272}{Proposition 7.7}
\newtheorem*{statement284}{Theorem 8.1}
\newtheorem*{statement287}{Corollary 8.2}
\newtheorem*{statement288}{Corollary 8.3}
\newtheorem*{statement302}{Theorem 10.1}
\newtheorem*{statement313}{Corollary 10.2}
\newtheorem*{statement317}{Proposition 10.3}
\newtheorem*{statement320}{Proposition 10.4}
\newtheorem*{statement327}{Theorem 11.1}
\newtheorem*{statement334}{Lemma 11.2}
\newtheorem*{statement338}{Lemma 11.3}
\newtheorem*{statement342}{Lemma 11.4}
\newtheorem*{statement345}{Lemma 11.5}
\newtheorem*{statement367}{Lemma 12.1}
\newtheorem*{statement370}{Proposition 12.2}
\newtheorem*{statement378}{Theorem 12.3}
\newtheorem*{statement387}{Theorem 13.1}
\newtheorem*{statement388}{Theorem 13.2}
\newtheorem*{statement395}{Lemma 13.3}
\newtheorem*{statement412}{Lemma 13.4}
\newtheorem*{statement424}{Corollary 13.5}
\newtheorem*{statement429}{Theorem 14.1}
\newtheorem*{statement454}{Corollary 14.2}
\newtheorem*{statement459}{Proposition 15.1}
\newtheorem*{statement461}{Corollary 15.2}
\newtheorem*{statement463}{Corollary 15.3}
\newtheorem*{statement471}{Theorem 16.1}
\newtheorem*{statement483}{Proposition 16.2}
\newtheorem*{statement490}{Theorem 16.3}
\newtheorem*{statement510}{Theorem 16.4}
\newtheorem*{statement523}{Theorem 16.5}
\newtheorem*{statement525}{Lemma 16.6}
\newtheorem*{statement528}{Lemma 16.7}
\newtheorem*{statement534}{Theorem 16.8}
\newtheorem*{statement546}{Proposition 16.9}
\newtheorem*{statement554}{Theorem 16.10}
\newtheorem*{cosetlemma}{Lemma (uniform sampling in a coset)}
\newtheorem*{tracelemma}{Lemma 14.3}
\newtheorem*{marklemma}{Lemma 14.4}
\newtheorem*{markprop}{Proposition 14.5}
\newtheorem*{tracethm}{Theorem 14.6}
\newtheorem*{markcor}{Corollary 14.7}
\newtheorem*{allmarks}{Theorem 14.8}
\newtheorem*{fewmarks}{Corollary 14.9}
\title[Omission bounds for sums of curves and graphs]{Sharp Omission Bounds for Sums of Curves and Quadratic Moment Graphs}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{25 December 2026\quad Preprint\quad \href{https://doi.org/10.5281/zenodo.25606623}{DOI 10.5281/zenodo.25606623}}
\hypersetup{pdftitle={Sharp Omission Bounds for Sums of Curves and Quadratic Moment Graphs},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
How many points can a list of sums miss when its summands and offsets are chosen together? For each fixed \(r\ge3\) we give two sets of tangent hypotheses on bounded-degree curves in affine \(r\)-space over \(\mathbb F_q\). In sufficiently large characteristic, a list of \(m\le c_{D,r}\log q\) sums then omits at least a fraction \((1-o(1))3^{-m}\) of the space. The base three is sharp at order three. The proof averages over permutations within blocks of decompositions, allowing dependence between different sums. At the minimum tangent degree we classify coincidences of the traces of contact points. For the moment curve in characteristic \(p>r\), the union of the pure sum and all its trace matches consists exactly of targets whose Newton polynomial has a rational root. A logarithmic number of descriptions suffices to attain this union. This order is necessary for \(p>r^r\) and all sufficiently large \(q\). A separate argument treats graphs with a common projection onto linear and quadratic moments. For the covering families specified below the optimal numbers of inputs and the optimal energies have orders \((\log q)^{1/r}\) and \(q^N(\log q)^2\) in dimension \(N\). We also obtain necessary conditions on the digits of integer bases.

\end{abstract}
\maketitle\enlargethispage{3pt}

\section{Introduction}\label{introduction}

Ruzsa \cite{Ru} constructed an asymptotic basis of order two whose representation function has bounded square mean. His finite construction illustrates why the corresponding question for higher orders is natural. For \(P_a=\{(x,ax^2)\}\) over \(\mathbb F_p\) and \(a+b\ne0\), a point \((s,t)\) lies in \(P_a+P_b\) exactly when \((a+b)t-ab s^2\) is a square, allowing zero. This follows by eliminating the second parameter and dividing the quadratic discriminant by four. Take \(p>7\) with \(2\) a nonsquare. The pairs \((3,6)\) and \((4,4)\) give \(9(t-2s^2)\) and \(8(t-2s^2)\), so together they cover the plane. For \(P_3\cup P_4\cup P_6\) all nine ordered pairs have at most two representations each. This is the finite mechanism of \cite[Lemma 2.2]{Ru}. Two quadratic tests can have complementary outcomes. The question here is when such a covering is possible for sums of curves in higher dimension.

A different pair, \(P_1,P_{-1}\), covers every target with \(s\ne0\) uniquely in that order, but gives \(p\) representations at the origin. With a third parabola \(P_{2\nu-1}\), where \(\nu\) is a nonsquare and \(2\nu-1\ne0\), the two tests at \(s=0\) from \((1,1)\) and \((1,2\nu-1)\) ensure coverage. This variant has energy \(O(p^2)\) because each individual parabola has energy at most \(2p^2\) and the union inequality of Section 12 applies. It has no uniform pointwise bound.

An order-\(r\) covering set in a group of size \(Q\) with \(E_r\le KQ\) must have between \(Q^{1/r}\) and \(K^{1/(2r)}Q^{1/r}\) elements by counting and Cauchy--Schwarz. Thus a bounded number of curves has the appropriate size in dimension \(r\). Theorems 13.1 and 14.1 treat every fixed order \(r\ge3\) under two alternative assumptions on the tangent directions. \hyperlink{hitres44}{Theorem 14.1} includes the least direction degree and covers different affine frames of the moment curve subject to \hyperlink{hitres45}{Corollary 14.2}. Section 15 tracks the loss from carries in cyclic groups. Section 16 studies surfaces by projection and gives an all-orders result for quadratic moments. The projection argument can be read independently starting at Section 16.6. We begin with three summands, where the constant \(1/3\) is sharp and more general dilations can be treated.

On one affine twisted cubic, the first three moments determine the unordered triple. Off the diagonals each target in the image has six ordered representations. The rational image then has size \(\binom{q+2}{3}\). With different summands the symmetry disappears. Several sums can also share branch surfaces, making a product of their individual omission probabilities unreliable.

Theorem 14.8 makes one dependence explicit in every order. With the first summand on the moment curve, vary the other \(r-1\) copies together through all normalized trace partners. A rational root of the target polynomial is necessary and sufficient for coverage by this family. For example, in order four the family misses \(3/8+O(q^{-1})\) of the space even when all \(q^2\) parameter choices are used. Corollary 14.9 asks how many choices give the very same union.

We ask how many targets must remain uncovered when all the summands and translations are chosen together. \hyperlink{hitres1}{Theorem 1} gives a uniform lower bound for such lists. Its proof singles out permutations arising from ramification and averages over the blocks they generate. \hyperlink{hitres18}{Theorem 6.4} treats dilations, where a single branch surface can affect several different sums. \hyperlink{hitres23}{Proposition 7.7} gives an example in which a common cubic reduces the joint omission rate from the independent prediction \(29/128\) to \(9/64\).

One source of dependence is visible even for the moment curve. Write \(X(t)=(t,\ldots,t^r)\) and obtain \(Y\) by adding \(\lambda t\) to its last coordinate, with \(\lambda\ne0\). After an appropriate translation the unordered sums of \(r-1\) points of either curve describe the same hypersurface. A decomposition into one \(X\) and \(r-1\) copies of \(Y\) can then be read as a pure decomposition with one entry marked. In order four the resulting pair of sums misses a limiting fraction \(119/144\). Section~\ref{matching} explains the permutation count. Section~\ref{traceclass} classifies the pairs of minimal tangent degree that give this phenomenon.

Let \(D\ge3\) be fixed and let \(q\) have characteristic \(p>D^3\). All input curves are geometrically integral closed affine curves \(X\subset\mathbb A^3\) over \(\mathbb F_q\) of degree at most \(D\). We use projective degree. Define the \textbf{direction curve} \(T_X\subset\mathbb P^2\) as the closure of the image of the map sending a point to the direction of its tangent in the three-dimensional vector space, initially on the smooth locus. Use the smooth projective normalization for the extended direction map. Singular points are included when counting rational points on the original affine curve. Direction curves and translations are compared over the algebraic closure. Assume the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every \(T_X\) is a curve of degree \(d_X\ge2\), and \(X\to T_X\) is birational.
\item
  For every direction curve of degree at most six, all the inputs giving that direction curve are translates of one curve.
\end{enumerate}

There is no restriction on the number of inputs giving the same direction curve of degree at least seven. Section 4 weakens hypothesis 2 to linear independence modulo constants. Section 6 gives a signed variant and a separate trace criterion for arbitrary scalar copies when all direction curves have degree at least four. Requiring that a direction curve have degree at least two ensures that the tangent vectors span the vector space.

\pdfbookmark[2]{Theorem 1}{res1}\hypertarget{hitres1}{}
\begin{statement9}

Set \(c_D=(60D^3\log D)^{-1}\). For all sufficiently large \(q\) as above the following holds. Take any list of \(m\ge1\) sums \[
       S_i=b_i+X_{i1}(\mathbb F_q)+X_{i2}(\mathbb F_q)+X_{i3}(\mathbb F_q)
\] from a collection satisfying the hypotheses, with arbitrary offsets \(b_i\in\mathbb F_q^3\). Curves may recur in one sum or across sums. If \(m\le c_D\log q\), then \[
       \#\left(\mathbb F_q^3\setminus\bigcup_i S_i\right)
                 \ \ge\ (1-O_D(q^{-2/5}))\,3^{-m} q^3 .                         \tag{1}
\] Here and below logarithms are natural. All offsets and frames may be chosen deterministically. For the minimum over such lists the bound is asymptotically sharp, by Section 7.1. For fixed \(m\) the omitted fraction stays bounded away from zero. For growing \(m\) the displayed lower bound can tend to zero.

\end{statement9}

\par\smallskip\noindent\textbf{The dilation problem.} Theorem 6.4 permits arbitrary nonzero scalars and arbitrary translates of a single twisted cubic, or of each of several twisted cubics with distinct leading directions. It applies to all cross-sums without requiring uniqueness of pair sums. Theorem 6.3 also considers reconstruction under additional restrictions. Theorem 7.4 gives the main term for two dilations in one frame. Proposition 7.5 exhibits two different sums with the same two branch surfaces and computes their joint omission. Their limiting correlation can have either sign.

\hyperlink{hitres24}{Theorem 8.1} allows arbitrary exceptional points and arbitrary subsets of the curves. In particular an almost basis with energy \(O(q^3)\) has at least a constant times \(q\) points outside every union of a fixed number of admissible curves. The general existence problem for additive bases is not decided here.

\pdfbookmark[2]{Corollary 1.1}{res2}\hypertarget{hitres2}{}
\begin{statement12}

If \(A\) is a union of \(t\) input curves' rational point sets and \(3A=\mathbb F_q^3\), then \[
 t\gg_D(\log q)^{1/3},\qquad
 \sum_y r_{3,A}(y)^2\gg_D q^3(\log q)^2 ,
\] where \(r_{3,A}\) counts ordered representations. In particular no bounded number of such curves covers, even without an energy assumption.

\end{statement12}

\noindent\emph{Proof.} Discard duplicate curves. If \(\binom{t+2}{3}\le c_D\log q\), apply (1) to the unordered triples of curves including repetitions. Their combined image is exactly \(3A\) by commutativity and the right side of (1) is positive for sufficiently large \(q\). Thus a covering forces \(\binom{t+2}{3}>c_D\log q\) and the stated lower bound for \(t\).

For the size of an input curve, take its smooth projective normalization over \(\mathbb F_q\). Geometric integrality and perfection of the field ensure a geometrically connected smooth curve. Its genus is bounded by \((D-1)(D-2)/2\) as in \hyperlink{hitres5}{Lemma 2.1}. The Hasse--Weil bound gives \(q+1+O_D(\sqrt q)\) rational points there. Removing the points above infinity costs at most \(D\). For the singularities, a general plane projection over the algebraic closure is finite birational onto its image of degree at most \(D\). The inclusions of the plane curve's structure sheaf into the direct image from the original projective curve and then into that from its normalization bound the total normalization defect by the plane arithmetic genus. Each singular point contributes at least one to the defect, since a normal curve over a perfect field is smooth. A point with \(b\) branches contributes at least \(b-1\) by evaluating the independent residues on the branches modulo the diagonal constants. This bounds both the number of singular points and the number of points over them by \(O_D(1)\), even if a rational singularity has no rational lift.

For two different curves project generally to the plane over the algebraic closure, separating their finite intersection. Their images are different since a center outside the cone joining a point of the first off the second to the second curve separates that point from the second image. Plane Bézout gives at most \(D^2\) common points. Choose \(j\asymp_D(\log q)^{1/3}\) distinct curves allowed by the first bound. Counting them and subtracting all pairwise intersections gives \(|A|\ge jq-O_D(j\sqrt q+j^2)\gg_D jq\). Finally \(\sum_y r_{3,A}(y)=|A|^3\). Cauchy--Schwarz over \(q^3\) targets gives \(\sum_y r_{3,A}(y)^2\ge |A|^6/q^3\). \qed

\pdfbookmark[2]{Corollary 1.2}{res3}\hypertarget{hitres3}{}
\begin{statement16}[twisted cubics]

For affine images of \((t,t^2,t^3)\) and \(p>27\) it suffices that two curves which are translates of nonzero scalar multiples of each other already be translates. Arbitrarily many translates in any one frame are allowed.

\end{statement16}

In fact the derivative parametrizes a smooth conic using the complete quadratic system \((1,2t,3t^2)\). The inverse parameter is rational. If two such curves have the same conic, the parameter change on its normalization is fractional linear. Write their parametrizations as \(X(t)\) and \(Y(u)\) and put \(u=(at+b)/(ct+d)\). The two triples of quadratic forms defining the same parametrized conic differ by a single scalar after clearing the denominator, since neither triple has a common homogeneous zero. Consequently \[
 \frac{dY(u(t))}{dt}=\lambda(ct+d)^{-4}\frac{dX(t)}{dt}
\] for a nonzero constant \(\lambda\). If \(c\ne0\) the pole of \(Y(u(t))\) moves. Thus equality of the direction conics alone does not force a homothety. Section 6 uses the distinct poles to prove the corollary under the strengthened version of Theorem 1 in Section 4.

\pdfbookmark[2]{Corollary 1.3}{res4}\hypertarget{hitres4}{}
\begin{statement18}[any two twisted cubics]

Let \(X,Y\) be any two affine polynomial twisted cubics and \(p>27\). All sums drawn from translates of \(X,Y\), including repetitions, obey (1).

\end{statement18}

\noindent\emph{Proof.} Corollary 1.2 applies unless \(Y=\lambda X+v\) over the algebraic closure. If two such identifications existed, their composite would be an affine homothety stabilizing \(X\) and preserving each tangent direction. Birationality of the direction map forces it to fix a generic point of \(X\). A homothety fixing two distinct points has scalar one and zero translation. Thus the identification is unique. Its Frobenius conjugate is another such identification and hence is the same. Both \(\lambda\) and \(v\) descend to the ground field. Apply Theorem 6.4 to the single frame with scales \(1,\lambda\) after discarding any repetition. \qed

\subsection{Method and prior results}\label{method-and-prior-results}

Erdős problem 1192 \cite{B}, posed in \cite[p.~99, after (10)]{Erdos80}, asks about the square mean of representation functions of asymptotic bases. For a finite model at order three, the energy bound \(E_3(A)=O(q^3)\) forces \(|A|=O(q)\) by Cauchy--Schwarz. A basis needs at least \(q\) points. Curves consequently have the required order of magnitude, and Newton's identities give \(E_3(X)\le6q^3\) for the moment curve. The difficulty is to cover the target while retaining this energy bound. An obstruction for this finite class alone does not rule out other models or settle the integer problem. Cinna Davis and OpenAI Codex \cite{D} obtain the threshold and a joint density formula for signed translates of a fixed moment curve, among other examples. The present question concerns arbitrary placements and all the mixed triples across frames. We extract transpositions without assuming independence of the full splitting fields. For a single action they generate symmetric groups on blocks. Across a list, the number of blocks stabilized by Frobenius has mean one per action, even when the block permutations are dependent. Convexity converts this mean into the factor \(1/3\). Sections 2.1 and 5 address the obstruction to applying this argument simultaneously to all the actions.

The coordinates of the moment curve also occur in the moment subset sum problem. Lai, Marino, Robinson and Wan \cite{LMRW} ask whether a subset of prescribed size in an evaluation set realizes specified power sums. Here the slots may repeat, their curves may differ, and we count targets missed by an entire list of sums.

For background on sectional monodromy see Kadets \cite{K}. We use Entin's sectional monodromy theorem \cite{E} on the union of the distinct curves \(T_X\) in the direction plane. This is a theorem about line sections of those plane curves. Passing from it to inertia for addition in three-space is the main geometric step here. The companion paper \emph{Cubic Branch Descent and Sums of Twisted Cubics} \cite{Cubic} classifies addition degrees two and three and counts selected sums in arbitrary affine frames. Here the assumptions apply to the collection of curves and all its triples, whatever their addition degrees. Neither proof relies on the other.

\subsection*{How the arguments fit together}
The basic difficulty is dependence. Two addition maps may ramify over a common surface. Even if every map misses many points, those omissions need not overlap. For \hyperlink{hitres1}{Theorem 1} it is enough to find permutations acting independently \emph{inside} selected blocks. The permutations of the blocks themselves can remain dependent.

\begin{center}\small
\begin{tabular}{@{}p{.26\linewidth}p{.64\linewidth}@{}}
\toprule
Question & Where the needed input enters\\\midrule
Which sums ramify? & Sections 2--4 pass from moving contacts to individual exchanges of sheets. \hyperlink{hitres8}{Lemma 3.1} controls finite limits at infinity.\\
Can all sums fail at once? & Section 5 averages over the arithmetic coset. Section 7 converts this probability to a count with a uniform error.\\
What if shapes repeat? & Section 6 treats signed copies and dilations separately. Sections 10--11 distinguish ordered inputs, quotient sheets and repeated tangent directions.\\
What transfers to bases? & Section 8 allows arbitrary extra points. Sections 12 and 15 track carries for integer and cyclic models.\\
What changes with order? & Sections 13--14 give the curve arguments for higher orders. Section 16 uses a common moment projection for graphs.\\
\bottomrule
\end{tabular}
\end{center}

\hyperlink{hitres1}{Theorem 1} does not use the dilation analysis. For \hyperlink{hitres18}{Theorem 6.4} the geometric input ends at Step 3. Steps 4 and 5 isolate the finite permutation actions, and Step 6 handles arithmetic signs. Section 13 uses the local arguments of Sections 3 and 11 and the count in Section 7. For the binary cubic law one can go directly to Sections 16.1--16.4 and 16.11.

\section{Critical values indexed by a general normal}\label{critical-values-indexed-by-a-general-normal}

Let \(k=\overline{\mathbb F}_q\). A normal \(\ell\) determines a line \(\ell=0\) in the direction plane. On a chart write \(\ell=(s,t,1)\) after choosing axes. For a direction curve \(T\) of degree \(d\) let \(P_1,\ldots,P_d\) be its intersections with this generic line. For every input \(X\) with direction curve \(T\), use the birational inverse \(x_X:T\dashrightarrow X\). The critical values at moving contacts on \(X\) are \[
                h_{X,j}=\ell\cdot x_X(P_j).
\] Here is the precise choice of open sets. On each normalized source remove poles, the points where all position differentials vanish and the complement of an open on which the birational direction map is an isomorphism to a smooth open of \(T\). Each set removed is finite. In particular the position map is an immersion on the preimage of the smooth affine locus, since normalization is an isomorphism there. The extended direction map exists because a rational map from a nonsingular curve to a projective variety extends across each missing point by the valuative criterion. Exclude the pencils through the images of all removed points and the tangent lines to the smooth part of \(T\). These are proper closed conditions after taking closures. The finite list of exclusions still leaves a dense open.

At any remaining intersection choose a local parameter \(u\) and a lift \(v(u)\) of the direction. Write \(x'_X=\lambda v\) with \(\lambda\) a unit. Transversality means \((\ell\cdot v)'\) is a unit at the zero. Hence \(\ell\cdot x''_X=\lambda(\ell\cdot v)'\ne0\) there. The implicit function theorem makes the local intersection parameter étale over the normal chart. A critical point left over on the affine normalization for this general normal must have zero position differential. Its position is fixed, so its contribution to a scalar critical value is linear in the normal. This includes possible branches over affine singularities.

\pdfbookmark[2]{Lemma 2.1}{res5}\hypertarget{hitres5}{}
\begin{statement28}

The permutations of all the intersection indices over \(k(s,t)\) form the product \(\prod_T S_{\deg T}\), with one factor for each distinct direction curve.

\end{statement28}

\noindent\emph{Proof.} \textbf{The degree of one direction curve.} Let \(E\) be the pullback of the hyperplane at infinity to the smooth projective normalization \(C\) of the input. Its degree is the degree of the input by a general hyperplane section. At a place of multiplicity \(b\) in \(E\), a coordinate has order at least \(-b\) and its differential has order at least \(-b-1\ge-2b\). Thus the three sections of \(\Omega^1_C(2E)\) define the direction map after removing their common zero divisor. A base-point-free linear system pulls the hyperplane bundle back to its defining line bundle. Its degree is \(d_X\) because the map has degree one to its image. For the genus bound, a general projection of the projective curve to the plane is birational. In fact the incidence of a distinct pair and a center on its secant has dimension at most three, so a general center in three-space has at most finitely many identified pairs. Centers on tangent lines form a set of dimension at most two, hence the projection is also generically separable. The plane image has degree at most \(D\), and normalization can only lower arithmetic genus by the normalization exact sequence. The plane genus formula gives \(g(C)\le(D-1)(D-2)/2\). Combining the inequalities gives \[
 d_X\le 2g(X)-2+2D\le D(D-1)<p.
\] \textbf{Contact in positive characteristic.} On the direction curve choose an affine linear coordinate \(x\) whose differential is nonzero at some smooth point. The extension over \(k(x)\) is separable, so differentiation with respect to \(x\) extends uniquely. If \(d^2y/dx^2\) vanished in the field, complete at a general point where \(x-x_0\) is a parameter. Each coefficient of order \(j\) in \(y\) for \(2\le j<p\) would vanish because \(j(j-1)\) is invertible. The tangent line would meet the curve with multiplicity at least \(p\). It cannot be a component of this integral nonlinear curve, contrary to Bézout and \(d_X<p\). Thus the tangent has contact exactly two at a general point.

\par\smallskip\noindent\textbf{Passing to the union.} Use the reduced union of the distinct direction curves. On each component its intersections with the others remove only finitely many points. Thus the nonflex condition holds at a general point of each component. In odd characteristic this is the criterion for reflexivity in \cite[Proposition 2.1]{E}. Reflexivity of the reduced union is equivalent to reflexivity of each component \cite[Section 2]{E}. For a reflexive projective curve with no linear components, \cite[Theorem 2]{E} gives the product of the symmetric groups on the sections of the individual components. We use the result over the algebraically closed field \(k\). These hypotheses concern each direction curve separately, so no bound on their total degree is needed.

\par\smallskip\noindent\textbf{A direct check of independence in the plane.}
Here is a second proof of the product step. It explains why passing to a union of high total degree does not couple the signs. Restrict to the open of lines meeting the reduced union transversely away from singularities and intersections. For any one component \(T\), the incidence of a section with an ordered pair of distinct points of \(T\) is the open of pairs in \(T\times T\) whose join lies in this open. The inverse sends a pair to its unique join. This space is nonempty since \(\deg T\ge2\), and irreducible. Its generic fiber is transitive as a Galois set. Hence the projection of the joint group to this component is doubly transitive.

In a chart write the tangent as \(y=mx+b\). Along the smooth point \((x,y)\) we have \(m=y'\), \(b=y-mx\), so \(dm/dx=y''\ne0\) generically and \(db/dm=-x\). At a general smooth point of the dual curve its tangent thus recovers \(x\) and then \(y\). This gives a rational inverse, excludes a pencil as dual curve, and shows that different components have different dual curves. Choose coordinates general for the finite list. The finitely many omitted points give pencils that can be avoided. A general tangent to \(T\) is consequently tangent there just once, with contact two, and meets every other component transversely. In particular it avoids singular points and component intersections.

For clarity, in the incidence chart over \((m,b)\) the projection is \((x,m)\mapsto(m,y(x)-mx)\). In the completed local ring the derivative in \(x\) vanishes simply at the tangency. Solve \(y'(x)=m\) for the critical section and translate it to zero. After subtracting its critical value the second coordinate is the square of a local parameter times a unit, whose constant coefficient is nonzero because \(2\) is invertible. At a general point all other sections are étale by transversality. Equivalently the strict local inertia at the generic tangent exchanges just the two adjacent sheets on \(T\) and fixes the others. Conjugating by the joint group and using double transitivity supplies every transposition on this component alone. Repeating for all components proves the product assertion.

\par\smallskip\noindent\textbf{Identifying the action.} Restrict the dual plane to the open of transverse lines missing singularities and component intersections. The incidence of a point on such a section is finite étale over this open. At its generic point the factors of the incidence algebra are separable fields. Their embeddings in a separable closure correspond to the points \(P_j\), with the component recorded. The kernel of the permutation action fixes precisely the field generated by all their coordinates. The geometric monodromy of the incidence cover is therefore the Galois action on these same indices over \(k(s,t)\). Restricting to the chosen affine chart leaves this field unchanged. \qed

\pdfbookmark[2]{Lemma 2.2}{res6}\hypertarget{hitres6}{}
\begin{statement32}[comparison]

Suppose two sums of critical values, allowing linear terms in \(\ell\) from offsets, agree in the common splitting field. For a fixed direction curve assign to each index \(j\) the vector-valued rational function \(F_j\) on \(T\) obtained by summing the \(x_X\) assigned to that index on the left and subtracting those on the right. Then all \(F_j\) agree modulo constant vectors.

\end{statement32}

\noindent\emph{Proof.} The affine gradient of \(h_{X,j}\) is the first two coordinates of \(x_X(P_j)\), since \(\ell\) kills the tangent. The value and the two derivatives recover the entire vector. Therefore the equality implies that \(\sum_{T,j}F_j(P_j)\) is constant. Apply a transposition of two indices fixing all other indices using Lemma 2.1 and subtract. This gives \[
                (F_i-F_j)(P_i)=(F_i-F_j)(P_j).
\] To justify the last inference about functions, map the open of distinct pairs in \(T\times T\) to the dual plane by their join. Its fibers are finite since a line cannot contain \(T\). Both spaces have dimension two, so the map is dominant. The displayed equality therefore holds on the generic pair. For a coordinate function \(f\) of \(F_i-F_j\) it gives \(f(P)=f(Q)\) on a dense open of \(T\times T\). Fix a general \(Q\) in the domain. Then \(f\) agrees with a constant on a dense open of \(T\). This argument detects even nonconstant functions with zero differential. \qed

For use below let \(H_{X,j}\) be the two-by-two symmetric Hessian of \(h_{X,j}\) in the normal chart. If \(u\) is a local parameter and \(v\) consists of the first two coordinates of the tangent vector \(x'_X\), implicit differentiation gives \[
           H_{X,j}=-\frac{v v^{\mathsf T}}{\ell\cdot x''_X}.
 \tag{2}
\] It has rank one and its column line identifies the point \(P_j\) on \(\ell=0\). Distinct points on this line have distinct column lines. These facts use the generic simple contact and the isomorphism \(\ker\ell\to k^2\) given by the first two coordinates.

\subsection{What the trace remembers for a conic}\label{what-the-trace-remembers-for-a-conic}

The case of two directions on a general line has a particular ambiguity. A contact count \((2,1)\) can be reduced to \((1,0)\) by subtracting a constant vector. The lost pair contributes the trace of the critical value. The following lemma classifies the only possible replacements by a pair from a different shape.

\pdfbookmark[2]{Lemma 2.3}{res7}\hypertarget{hitres7}{}
\begin{statement37}[conic trace]

If \(T_X\) is a conic, the homogeneous rational function \[
      L_X(\ell)=h_{X,1}+h_{X,2}
\] is nonlinear. If \(L_X-L_Y\) is linear for a second such input, either the curves are translates, or after a common linear change, separate translations and reparametrizations they are \[
       X(t)=(t,t^2,t^3),\qquad Y(t)=(t,t^2,t^3+\lambda t),\qquad \lambda\ne0 .
\] Conversely these pairs have equal traces modulo linear forms.

\end{statement37}

\noindent\emph{Proof.} The smooth projective model is the conic itself. Differentiating with respect to all three homogeneous coefficients gives \[
       \nabla L_X=x_X(P_1)+x_X(P_2).
\] If this vector were constant, a general pair of points on the conic would have constant position sum, which is impossible. If \(T_X=T_Y\) and \(L_X-L_Y\) is linear, the same argument applied to \(x_X-x_Y\) gives a translation. We may therefore assume the conics distinct.

\par\smallskip\noindent\textbf{Poles.} A pole of the vector \(x_X\) of order \(b\) at \(P\) has \(b\le D\). On the conic take a projective parameter \(r\) vanishing there and a vector basis in which the tangent direction is \((1,r,r^2)\). Then \[
          dx_X=(1,r,r^2) f(r)\,dr.
\] The pole order of \(f\) is \(b+1\) because \(p>b\). Exact differentials have zero residues in each coordinate. The coefficients of \(r^{-1},r^{-2},r^{-3}\) in \(f\) are therefore zero, so \(b\ge3\).

\par\smallskip\noindent\textbf{Polar divisors of the trace.} The incidence of a point on the smooth conic and a line through it is projective over the dual plane and has finite fibers, since no line contains the conic. It is finite by \cite{Fin}. At the generic point of a pencil through a marked pole \(P\) the line is transverse, misses all other marked poles, and its other intersection is distinct. In a parameter \(r\) at \(P\) the incidence equation begins with a local equation of the pencil plus a unit times \(r\). Solving for \(r\) therefore gives order one across that pencil. The other contact contributes a regular vector. At least one coordinate has a pole of exact order \(b\), and there is no cancellation in that coordinate. Conversely at the generic point of any divisor missing the marked pencils both evaluated vectors are integral over its local ring, by finiteness. Their sum belongs to the base field and hence to this integrally closed local ring. This includes the dual conic where the contacts coalesce. The polar lines and their orders are therefore precisely the marked pencils with orders \(b\). Equality of gradients modulo constant vectors identifies these data for both conics.

\par\smallskip\noindent\textbf{Contact between the conics.} At a common marked point choose affine coordinates on the direction plane in which the two smooth branches have expansions \[
    (1,r,g(r)),\qquad (1,s,h(s)),\qquad g(0)=h(0)=0.
\] The second coordinate can be chosen separating at both points. The first position coordinate of either vector has the full pole order \(b\), since its derivative has the leading direction \((1,0,0)\). Use the line with normal \((z,1,u)\) where \(u\) is transcendental and \(z=-r-u g(r)\). The intersection near the same marked point on the second conic satisfies \[
                s+u h(s)=r+u g(r)
\] and admits a unique solution \(s\in r k(u)[[r]]\). In fact the linear coefficient in \(s\) on the left is \(1+uh'(0)\ne0\), so successive coefficients are obtained by division by this unit. The coefficient of \(r\) in the solution is \((1+ug'(0))/(1+uh'(0))\ne0\).

\par\smallskip\noindent\textbf{Regularity of the difference.} At \(r=0\) the line is the generic member of the pencil through the pole. Its second intersection on each conic is simple and avoids every pole. Those two branches therefore extend over the power series ring with regular position coordinates. Write \(X_1(r),Y_1(s)\) for the escaping first coordinates. The homogeneous gradient identity expresses \(X_1(r)-Y_1(s)\) as a constant plus the difference of the regular coordinates. This proves integrality before differentiation.

\par\smallskip\noindent\textbf{Differentiation in the pencil.} Differentiate coefficients in \(k(u)\) with respect to \(u\), keeping \(r\) fixed. This derivation preserves \(k(u)[[r]]\). The first coordinate \(X_1(r)\) is independent of \(u\), and \(Y_1(s)\) depends on \(u\) only through \(s\). Thus \(Y_1'(s)\,\partial s/\partial u\) is integral. The leading term of \(Y_1\) is \(\gamma s^{-b}\) with \(\gamma\ne0\). Since \(p>b\) and \(s\) has order one, its derivative in \(s\) has order \(-b-1\). Hence \(\partial s/\partial u=O(r^{b+1})\). Differentiating the line equation gives \[
 g(r)-h(s)=(1+u h'(s))\,\partial s/\partial u=O(r^{b+1}).
\] The line equation gives \(s-r=O(r^{b+1})\). Since \(h(s)-h(r)\) is divisible by \(s-r\) in the complete ring, we obtain \(g(r)-h(r)=O(r^{b+1})\). In local coordinates \((r,y)\) the quotient by \(y-g(r)\) and \(y-h(r)\) is \(k[[r]]/(g-h)\), so its length is at least \(b+1\). Completion preserves this finite length. Distinct conics meet with total length four by Bézout. Two poles would contribute at least eight and a pole of order at least four would contribute at least five. A nonconstant projective position function has a pole. Thus precisely one pole occurs, of order three.

\par\smallskip\noindent\textbf{One pole of order three.} Both position vectors are polynomials of degree three in parameters with that pole at infinity. The three nonconstant coefficient vectors are independent, since their derivatives span space. For \(\ell\cdot X(t)=a t^3+b t^2+c t+e\) the mean at the two critical points is \[
       L_X/2=e-bc/(3a)+2b^3/(27a^2).
\] Indeed the two parameters have mean \(-b/(3a)\). Translation by that mean eliminates the quadratic coefficient, so the odd part cancels in their average. We work over \(k=\overline{\mathbb F}_q\) throughout this comparison. Proportionality of the leading vectors permits a cube root rescaling of the second parameter to give both cubics the leading form \(a\). Denote the other forms for \(Y\) by \(b',c'\). Multiply the difference of the two means by \(27a^2\) and reduce modulo \(a\). Linearity forces \(b'^3=b^3\) in the domain obtained by quotienting the polynomial ring of normals by \((a)\). Factoring the difference of cubes gives \(b'=\zeta b\) there for some \(\zeta^3=1\). Replacing the parameter of \(Y\) by \(\zeta\) times itself preserves \(a\) and multiplies \(b'\) by \(\zeta^2\). The remaining discrepancy is a constant multiple of \(a\). A translation by \(h\) adds \(3ha\) to the quadratic coefficient, so it can be removed. In the resulting coordinates the difference of the means is linear precisely when \(a\) divides \(b(c'-c)\). Since \(a,b\) are independent, \(c'-c\) is a constant multiple of \(a\).

Using the coefficient basis of \(X\) now gives the stated pair. Conversely the formula shows that the trace modulo linear forms allows \(c'=c+\lambda a\). This is a genuine ambiguity. For instance \(X=(t,t^2,t^3)\) and \(Y=(t,t^2,t^3+t)\) have traces differing by a linear form. \qed

\section{Detecting a transposition}\label{detecting-a-transposition}

For a triple let \(h\) be the sum of the three chosen critical values and the linear offset. Let \(Y\) be the vector sum at these contacts, including the offset. Fix a connected component of the finite étale ordering cover over the chosen open normal chart, shrinking the chart if necessary. This component is integral since it is smooth and connected. Differentiating gives \[
 Y=(h_s,h_t,h-sh_s-th_t),\qquad \ell\cdot dY=0 .
\] When the Hessian is nonsingular, the first two coordinates have independent differentials. They are algebraically independent over the perfect field \(k\) by the differential criterion for a separating transcendence basis. The closure \(B\) of the image is irreducible and has dimension two. At a general point its tangent plane equals the image of \(dY\) by equality of dimensions. Its unique projective normal is \(\ell\). The composite of the contact map with this normal map is the dominant projection to the normal chart. Thus \(B\) has dominant normal map. We have to check that the same normal detects every competing branch, including those arising from a different triple.

\paragraph{Why a boundary argument is necessary.}
A critical value obtained from three finite parameters gives local information about one branch of the addition map. To use it in the joint extension we must also exclude ramification arriving from the boundary. Compactifying the three inputs separately allows several poles of the same order to cancel. We keep this cancellation and vary just one summand by an amount regular on the arc. This produces an entire line of finite limits with direction fixed by that pole.

\pdfbookmark[2]{Lemma 3.1}{res8}\hypertarget{hitres8}{}
\begin{statement48}[escape to infinity]

Every two-dimensional component of the locus of finite limits of triples with at least one escaping entry has normals in a proper closed subset of the normal plane.

\end{statement48}

\noindent\emph{Proof.} \textbf{3.1a. The space on which a limit is taken.} For \(i=1,2,3\) write \(C_i\) for the normalization of the projective closure of \(X_i\) and \(U_i\) for the inverse image of the affine curve. Normalization is finite for varieties over a field \cite{Norm}. A normal curve is regular, and over our algebraically closed field it is smooth \cite{Curves}. If a point lies above infinity, some homogeneous numerator coordinate is nonzero while the denominator vanishes, giving an actual pole. The largest pole order is the multiplicity there of the pulled-back hyperplane at infinity, so it is at most \(D\). Conversely all coordinates on \(U_i\) are regular, even above singularities.

\textbf{3.1b. Properness and dimension.} Set \(C=\prod_i C_i\), \(U=\prod_i U_i\), and let \(\Gamma\) be the reduced closure of the graph of the sum on \(U\) in \(C\times\mathbb A^3\). The graph is closed in \(U\times\mathbb A^3\) by separatedness. Thus it is exactly the part of \(\Gamma\) with all entries in \(U\). Its closure is integral of dimension three. The projection \(\pi:\Gamma\to\mathbb A^3\) is proper by base change of the projective morphism \(C\to\operatorname{Spec}k\) and restriction to a closed subscheme \cite{Proper}. The complement of the graph in \(\Gamma\) is a proper closed subset of dimension at most two. It is the finite union of the closed conditions \(Z_{i,P}\) fixing the \(i\)th entry at a pole \(P\). Each image \(B_{i,P}=\pi(Z_{i,P})\) is closed and has dimension at most two.

\textbf{3.1c. Realizing a specialization.} Fix a closed point of \(B_{i,P}\) and a closed lift \(\gamma\in Z_{i,P}\). Such a lift exists over \(k\) by the Nullstellensatz. Apply the discrete valuation specialization lemma \cite{Arc} to the generic point of \(\Gamma\) specializing to \(\gamma\). Pass to the completion \(R\) of the resulting discrete valuation ring. The generic point still maps into the open graph by injectivity into the completion. The residue field can be larger than \(k\). We need only that the original limiting coordinates come from \(k\).

\textbf{3.1d. Perturbing one entry.} Write \(\widehat{\mathcal O}_{C_i,P}=k[[z]]\) and denote the image of \(z\) in \(R\) also by \(z\). It is nonzero with positive valuation, possibly greater than one. The continuous substitution \(z\mapsto z+cz^{b+1}\) for \(c\in k\) gives a new local map from this power series ring to \(R\). Restricting to the ordinary local ring gives a morphism to \(C_i\). The new parameter is nonzero, so the generic entry remains off the poles. Leave the two other entries unchanged. If the leading term of the selected position is \(vz^{-b}\) with \(v\ne0\), its change has residue \(-bcv\).

To see the effect on the limit, write \(x(z)=vz^{-b}+\sum_{i<b}v_i z^{-i}\) in the completed local field. In the discrete valuation ring of the arc, \[
 \begin{aligned}
 (z+cz^{b+1})^{-b}-z^{-b}
    &=z^{-b}\big((1+cz^b)^{-b}-1\big)=-bc+O(z^b),\\
 (z+cz^{b+1})^{-i}-z^{-i}
    &=z^{-i}\big((1+cz^b)^{-i}-1\big)=O(z^{b-i})\qquad(i<b).
 \end{aligned}
\] The regular tail changes by an element of the maximal ideal. The sum on the original arc belongs to \(R^3\) since the target of the original specialization is affine. The changed sum differs from it by an element of \(R^3\), so it also extends to the closed point. This argument takes the difference before specializing. It makes no assumption about the relative pole orders of different entries. In particular it covers cancellation among two or all three escaping entries.

\textbf{3.1e. Staying in the closed image.} The new source arc and the new sum define a morphism to \(C\times\mathbb A^3\) whose generic point lies in the graph. Every defining equation of \(\Gamma\) therefore vanishes in the fraction field of \(R\) and hence in \(R\). The special point remains over \(P\) and its target is the original target shifted by \(-bcv\). Even if the arc required a residue extension, this shifted target is \(k\)-rational and lies in the closed image \(B_{i,P}\). Since \(1\le b\le D<p\), these shifts give the entire line in direction \(v\).

\textbf{3.1f. From a set to a component.} Let \(Z\) be any irreducible component of \(B_{i,P}\) of dimension two. The morphism \((t,y)\mapsto y+tv\) on \(\mathbb A^1\times Z\) has image in \(B_{i,P}\), as proved on the dense set of closed points. Its source is irreducible, so its image closure is irreducible. This closure contains \(Z\) by setting \(t=0\). Maximality of the irreducible component forces equality with \(Z\). At each smooth point the derivative with respect to \(t\) is \(v\ne0\). Thus all its smooth normals lie in the projective line \(\ell(v)=0\). Finally any surface component of the whole boundary image is contained in one of the finitely many closed images \(B_{i,P}\) by irreducibility, and equals one of their components by dimension. This proves the assertion. \qed

\pdfbookmark[2]{Lemma 3.2}{res9}\hypertarget{hitres9}{}
\begin{statement56}[fold]

For a sum with nonsingular contact Hessian as above, every chosen tuple with at least two distinct tangent directions gives simple ramification at the geometric generic point of \(B\). Any other ramification above that point, for this or another ordered sum, is detected by equality of critical values. Here simple ramification means index two at each geometric ramified point. Inertia gives a single transposition only when there is just one such point on the cover in question. Proposition 4.1 counts these points after the indicated quotients.

\end{statement56}

\noindent\emph{Proof.} \textbf{3.2a. The generic degree.} Work on the product of the three affine normalizations. The directions of the first input span space because its direction curve is contained in no line. Choose a nonzero tangent there, a second tangent outside the first line, and a third outside the plane of the first two. Independence is open. The Jacobian criterion therefore gives an étale point of the map to affine three-space and hence dominance and generic separability \cite{Et}. On the original affine product the same function field is obtained because the normalization maps are birational. Its degree as an affine variety is the product of the three degrees. In fact the associated graded vector space for the total-degree filtration on the tensor product is the graded tensor product of the individual associated graded spaces, by choosing bases respecting the filtrations. The three Hilbert series multiply, so their leading pole coefficients at one multiply. These coefficients are the affine degrees. Intersecting with the three linear target equations cannot increase the degree by affine Bézout. The generic fiber avoids the products involving singular inputs, whose images have dimension at most two. It is reduced by separability. Its degree \(n\) thus satisfies \(n\le D^3<p\).

\textbf{3.2b. A finite neighborhood of the generic point.} Let \(\eta\) be the generic point of \(B\). For each competing sum repeat the graph construction in Lemma 3.1. Its boundary image is closed, has dimension at most two and cannot contain \(B\), since \(B\) has dominant normal map. Remove the boundary images. Over the remaining open each proper graph is the original graph on the product of smooth normalizations. The inverse image of \(B\) is a strict closed subset of the integral threefold, by dominance. A positive-dimensional fiber at \(\eta\) would give a component of dimension at least \(\dim B+1=3\) by the fiber dimension formula. This is impossible. Upper semicontinuity of fiber dimension for proper maps allows further shrinking around \(\eta\) until all fibers are finite. Properness and finite fibers imply finiteness \cite{Fin}. Intersect these neighborhoods for the finite list of sums.

\textbf{3.2c. Separability along the divisor.} Localize the target at \(\eta\). Its local ring \(R\) is a discrete valuation ring since the target is smooth and \(\eta\) has codimension one. The finite source algebra \(S\) is normal, as it comes from a smooth integral variety, and is the integral closure of \(R\) in the source field. It is torsion-free of rank \(n\) over \(R\), hence free. At each maximal ideal above the uniformizer \(\pi\) it is a discrete valuation ring. If \(e_j\) is the valuation of \(\pi\) there and \(f_j\) the residue degree, the special fiber has dimension \[
                  n=\dim_{\kappa(\eta)}(S/\pi S)=\sum_j e_j f_j .
\] This follows by decomposing the Artinian special fiber into local factors and filtering each by powers of its maximal ideal \cite{Val}. Thus every \(f_j<p\). A nontrivial inseparable degree is divisible by \(p\), so all residue extensions are separable even though \(\kappa(\eta)\) need not be perfect. Also \(p\nmid e_j\). Unramified local factors are étale because the algebra is flat and the residue extensions are separable.

\textbf{3.2d. Why a competitor has the same normal.} The reduced source divisor at each such place maps generically separably to \(B\) by 3.2c. Restricting to dense smooth opens, this map of surfaces is étale by the differential criterion for a separable extension of equal dimension. Its tangent image is the full tangent plane of \(B\). At a ramified place the ambient differential cannot have rank three by \cite{Et}, and therefore has rank exactly two. The normal of \(B\) annihilates each of its three columns. Each nonzero column then supplies a contact on the generic line. A nonzero column at one of the finitely many excluded parameter points would force the generic normal into a fixed pencil, contrary to dominance. A zero column occurs only at a fixed point of the normalized input and contributes a linear form. This is where the use of the normalization matters for singular curves.

\textbf{3.2e. Equality in a common field.} The dominant normal map embeds \(k(s,t)\) in \(k(B)\) with finite extension since both have transcendence degree two. Embed all geometric points over \(\eta\) into one algebraic closure of \(k(B)\). Their moving contact parameters belong to the common line-section splitting field by the birational inverses of Section 2. The chosen tuple and a competitor have the same target vector, so evaluating the same normal gives an equality in that field. It is an identity at the generic normal, to which Lemma 2.2 applies. This proves detection.

\textbf{3.2f. The kernel test.} We next compute the ramification index at the selected tuple. We can perform the local calculation at a general closed point on the selected divisor. All rank and nonvanishing conditions hold on a dense open there.

At a chosen tuple let \(V\) be the two-by-three matrix of the projected tangents, and \(L\) the diagonal matrix of the three nonzero second derivatives paired with \(\ell\). Put \(K=\ker V\). Projection to the first two coordinates is an isomorphism on the plane annihilated by \(\ell\) in our chart. Thus \(V\) has rank two, and \[
 K^{\perp_L}=\operatorname{im}(L^{-1}V^{\mathsf T}),\qquad
 \ker(VL^{-1}V^{\mathsf T})\simeq K\cap K^{\perp_L}.
\] The second identification sends \(u\) to \(L^{-1}V^{\mathsf T}u\). It is injective because \(V\) has rank two and surjective by the first identity. Formula (2) gives the sum Hessian \(-VL^{-1}V^{\mathsf T}\). Its invertibility is equivalent to the one-dimensional space \(K\) having nonzero quadratic form \(v^{\mathsf T}Lv\) on any generator \(v\).

\par\smallskip\noindent\textbf{A coordinate test including repeated directions.}
If the columns are \(v_i\), put \(m_1=\det(v_2,v_3)\), \(m_2=\det(v_3,v_1)\), \(m_3=\det(v_1,v_2)\). Laplace expansion gives \(Vm=0\) and rank two makes \(m\ne0\). For \(L=\operatorname{diag}(l_1,l_2,l_3)\), Cauchy--Binet gives
\[
 (l_1l_2l_3)\det(VL^{-1}V^{\mathsf T})
      =l_1m_1^2+l_2m_2^2+l_3m_3^2.
\]
For example \(v_2=c v_1\) gives \(m_3=0\) and the test becomes \((c^2 l_1+l_2)m_2^2\ne0\). One must still exclude cancellation. In the common parameter of Section 4 we have \(l_2=c l_1\), so it is precisely \(c=-1\) that causes a problem here.

\textbf{3.2g. Computing the completed local map.} Use two independent output coordinates \(r_1,r_2\) and as third coordinate the linear form given by the normal at the chosen closed point. Translate origins. The formal inverse function theorem on the smooth source supplies coordinates \((r_1,r_2,z)\) with \(z\) tangent to \(K\) when \(r_1,r_2\) are fixed. In the completed local rings the last output is a power series \(F(r_1,r_2,z)\). Its first derivative in \(z\) vanishes at the origin. The chain rule gives \(F_{zz}(0)=v^{\mathsf T}Lv\ne0\), since the normal kills the term from differentiating the source coordinates a second time. The formal implicit function theorem applied to \(F_z\) gives a unique critical section \(z=\phi(r_1,r_2)\). Put \(Z=z-\phi\) and subtract \(F(r_1,r_2,\phi)\) from the third target coordinate. The resulting expression is \[
               Z^2 U(r_1,r_2,Z),\qquad U(0)=F_{zz}(0)/2\ne0.
\] The constant and linear coefficients vanish by construction. Only division by two is used. Over the algebraically closed residue field a square root of the constant term lifts by Hensel's lemma, since twice that root is a unit. Replacing \(Z\) by \(Z\sqrt U\) gives the square map. The critical locus is one smooth divisor with image a smooth divisor. The selected contact family has two-dimensional image there, so these are precisely the local divisors under consideration. Equivalently the pullback of a local equation of the smooth branch has order two on the critical divisor. Completion preserves the length of the transverse Artinian quotient, and the order is the generic divisorial index after excluding intersections with other components.

\textbf{3.2h. Inertia on the joint fiber.} Strict henselization at \(\eta\) separates the residue embeddings in 3.2c. After completion, a selected index-two branch has uniformizer \(t\) with \(\pi=t^2 u\) for a unit \(u\). Its square root exists by the same simple-root argument. Thus this degree-two factor is obtained by adjoining \(\sqrt\pi\). Unramified factors have split. For a finite list the joint geometric Galois group embeds in a product of groups \(S_{n_i}\) with \(n_i<p\). Its order is prime to \(p\). The local tame inertia group is cyclic in every such finite quotient \cite{Tame}, and a generator restricts to a generator on each ramified factor. In particular it swaps the two letters for \textbf{every} geometric fold above that divisor. Only after counting those folds can one claim a single transposition. \qed

\subsection{Nondegeneracy with three distinct contacts}\label{nondegeneracy-with-three-distinct-contacts}

We record the determinant argument used to choose contacts. The polar form \[
          [A,B]=\det(A+B)-\det A-\det B
\] is nondegenerate on the three-dimensional space of symmetric two-by-two matrices. Two nonzero rank-one matrices with distinct column lines have nonzero pairing. In particular their difference is nonsingular. Three rank-one matrices with distinct lines are linearly independent by the quadratic Veronese embedding.

\pdfbookmark[2]{Lemma 3.3}{res10}\hypertarget{hitres10}{}
\begin{statement68}

Suppose three contacts can vary independently among at least two choices each on the generic line, with all three sets of choices disjoint. If one set has at least three choices, some choice has nonsingular sum Hessian. The same conclusion holds for three distinct conics, one contact from each.

\end{statement68}

\noindent\emph{Proof.} Suppose all sums were singular. Fix the third matrix \(C\). Subtract the four vanishing determinant equations for \((A,B),(A',B),(A,B'),(A',B')\) with signs \(+,-,-,+\). The pure terms and all pairings with \(C\) cancel, leaving \([A-A',B-B']=0\). Varying the frozen slot gives pairwise orthogonality of the three difference spaces. Each contains a nonsingular matrix since the difference of two rank-one matrices with distinct directions has determinant equal to the negative of their nonzero pairing. Three choices in one slot give two independent differences by the linear independence in the preceding paragraph. The orthogonal complement of their span has dimension at most one. It cannot contain two orthogonal nonsingular vectors, because \([H,H]=2\det H\) and \(p\ne2\).

\par\smallskip\noindent\textbf{The case of three conics.} Write \(G_i\) for the two-matrix difference in slot \(i\). Each is nonsingular. At a general tangent line of the first conic, choose a parameter \(u\) on that conic so both nearby intersections are finite and the leading coefficient of the intersection quadratic is a unit. In a projective parameter the line equation is a binary quadratic with coefficients forming coordinates on the dual plane. Its discriminant defines a smooth conic in odd characteristic, hence has valuation one at its generic point. On adjoining its square root, the roots \(u_+,u_-\) differ by a uniformizer. The contact equation \(\ell\cdot x'_X(u)\) is a unit times \((u-u_+)(u-u_-)\) near the two roots. The scalar factor is a unit because the general contact avoids the finite exceptional set. Differentiating at the roots gives opposite leading terms in the denominators of (2). The projected numerator vectors have the same nonzero limit in a chart containing the generic tangent. Subtracting doubles the principal term, nonzero in odd characteristic. Thus \(G_1\) has a simple pole with nonzero rank-one leading matrix.

The other two conics have distinct dual curves. At this generic specialization their intersections are simple and avoid the finitely many exceptional points of the inverse parametrizations, since lines through a fixed point form a line in the dual plane. Thus \(G_2,G_3\) specialize to nonsingular matrices. If all three pairings vanished, the leading coefficient of \(G_1\) would lie in the orthogonal complement of two orthogonal nonisotropic vectors. That complement is a nondegenerate line, so it contains no nonzero rank-one matrix. This contradiction proves the lemma. \qed

\section{Separating the sums}\label{separating-the-sums}

Call a direction curve \textbf{small} if \(2\le d\le6\) and \textbf{large} if \(d\ge7\). We prove a slightly stronger form of \hyperlink{hitres1}{Theorem 1}. For each small direction curve choose representatives of the input curves modulo translation. Assume, in place of hypothesis 2, that their vector functions \(x_X\) on \(T\) are linearly independent over \(k\) modulo constant vectors. This is automatic with one representative. We call representatives modulo translation shapes, choosing these on both small and large direction curves. On a large direction curve there is no independence assumption at all.

Write each triple by its multiset of shapes and a total translation. This can be done over the ground field. A curve has no nonzero translational stabilizer over \(k\). Otherwise through any point the line in the direction of the translation would meet the curve at \(p>D\) points and be contained in it. An irreducible curve containing that line would equal it, contrary to \(d_X\ge2\). Thus a geometric translation between two rational curves is unique and Frobenius invariant. Remove duplicate descriptions, as these have equal rational image.

We distinguish two kinds of triple.

\begin{itemize}
\tightlist
\item
  A pure triple consists of three copies of a single shape on a small direction curve.
\item
  Every other triple is called mixed in this proof. This includes the triple of three copies of one shape on a large direction curve.
\end{itemize}

For a mixed triple keep the ordered parameters on small direction curves. On large direction curves take the quotient by permutations of slots belonging to the same shape. For a pure triple take the quotient by the transposition of the first two slots only. In each case the quotient is over the target and is geometrically irreducible. We use the action on the generic geometric fiber of the quotient. On a common finite étale open a rational ordered representation induces a rational point of the quotient fiber. The reverse implication is not required.

\par\smallskip\noindent\textbf{How the quotient is used.} Form it on the affine product of the affine normalizations by the indicated finite permutation group \(J\). Each element of the coordinate ring is integral over the invariant ring by its orbit polynomial. The quotient is finite, and invariants form a normal domain since the original domain is integrally closed and a fixed fraction integral over the invariants belongs to it. On geometric points each fiber is one orbit. For two disjoint finite orbits the Chinese remainder theorem supplies a function equal to zero on one and one on the other. Averaging over \(J\) separates them by an invariant function since \(|J|\) divides six. The same averaging projector commutes with extension of scalars. These arguments also apply after restriction to the finite neighborhoods in Lemma 3.2. For rational representations involving singular inputs, restrict first to the complement of the closures of the images of triples with a singular entry. Those images have dimension at most two. A rational point on the smooth locus has a unique rational lift. The counting argument of Section 7 works directly with the original curves and makes no assumption about lifting singular rational points.

\pdfbookmark[2]{Proposition 4.1}{res11}\hypertarget{hitres11}{}
\begin{statement79}

For each mixed triple there is a prime divisor with dominant normal map along which the quotient action has simple transposition inertia and every other retained triple, even before quotient, is unramified. For a pure triple there is such a divisor relative to the list of pure triples. The only other descriptions that can ramify there are a triple \(X,Y,Y\) for pure \(X,X,X\), with \(X,Y\) as in \hyperlink{hitres7}{Lemma 2.3} up to translation.

\end{statement79}

\emph{Proof for mixed triples.} On each large direction curve choose \textbf{distinct} contact indices for all slots from that curve. On each small direction curve use the following rules.

\begin{itemize}
\tightlist
\item
  If the three slots use distinct direction curves, choose one contact from each.
\item
  If exactly two slots use the same small direction curve, use the same contact index for these two slots.
\item
  If all three slots use one small direction curve, use two different indices. Assign the repeated shape, if there is one, to a single index twice. If there are three different shapes assign two to one index and the third to the other.
\end{itemize}

When two slots come from one large direction curve and the third from another curve, the third slot is unconstrained. If there is a repeated contact on a small curve, its two Hessians add to a nonzero rank-one matrix. To check this write the two tangent vectors using a common parameter on \(T\) as \(v\) and \(c v\), with the same proportionality for the full three-dimensional tangents. Pairing the differentiated tangents with \(\ell\) kills the derivative of \(c\) times the first tangent. Formula (2) therefore scales by \(c\). Cancellation would make the vector function \(x_X+x_Y\) have zero differential. Every pole of a coordinate of this sum on the normalized \(T\) has order at most \(D<p\), so the sum would be constant. This contradicts independence, or \(p\ne2\) for identical shapes. The remaining Hessian has a different column line, giving nonsingular total.

Otherwise we have three distinct contact points. For three distinct direction curves apply \hyperlink{hitres10}{Lemma 3.3}. For two slots on one large direction curve, reserve disjoint sets of three and two indices on it. For three slots on one large direction curve use disjoint sets of sizes three, two and two. The remaining cases are covered by these choices. \hyperlink{hitres10}{Lemma 3.3} supplies a nonsingular Hessian. Thus the chosen contacts give a surface \(B\) as in \hyperlink{hitres9}{Lemma 3.2}.

\par\smallskip\noindent\textbf{Counting lemma for mixed triples.}
\emph{For the contacts just chosen, every competing ramified tuple uses all three slots at moving contacts. It has the same shapes at each index and the same total translation.}

\textbf{4.1a. Counting occupied indices.} Compare with any ordered ramified tuple over the geometric generic point of the chosen surface using 3.2d--e. On a large direction curve both tuples together occupy at most six indices. At an unused index their difference function is zero. Lemma 2.2 forces the difference at each other index to be constant as a vector function. A chosen index on this curve carries exactly one nonconstant function. It therefore requires at least one corresponding moving slot on the other side. This uses no linear independence for large direction curves.

\textbf{4.1b. Counting multiplicities.} On a small curve let \(n_{X,j}\) and \(n'_{X,j}\) denote the counts of a particular shape at index \(j\) in the selected and competing tuples. Subtract the identities of Lemma 2.2 at indices \(i,j\) and pass to functions modulo constants. Linear independence implies \[
 n'_{X,i}-n_{X,i}=n'_{X,j}-n_{X,j}
\] in \(k\). The difference between the two integers lies in \([-6,6]\), so equality holds in the integers. Write \(n'_{X,j}=n_{X,j}+c_X\). A shape occurring once has an unused index because \(d\ge2\). A shape occurring twice was placed at the same index. A shape occupying all three slots on a small direction curve is pure and is excluded from this case. Thus every such count has a zero entry, including shapes absent on the selected side. Evaluating there gives \(c_X\ge0\).

\textbf{4.1c. Exhaustion of the three slots.} Let \(b\) count selected large indices and \(f\) the competitor's fixed slots. The selected small shapes use \(3-b\) slots. The preceding two bounds give
\[
 3-f\ \ge\ b+(3-b)+\sum_{X\ {\rm small}} d_X c_X\ \ge\ 3 .
\]
Here the sum includes small shapes occurring on either side. On the other side every fixed critical point would use a slot without contributing to that sum. Hence none occurs, no extra large index occurs and each lower bound is attained. In particular every \(c_X\) vanishes. At a selected large index the equality of one function on each side modulo constants identifies their shapes by translation, since the images of their common dense domain are dense in the curves. After fixing representatives, the critical-value identity reduces to \(\ell\cdot(v-v')=0\) at the generic normal. The independent coefficients \(s,t,1\) force \(v=v'\). This proves that the descriptions coincide. By 3.2h the other ordered actions are unramified.

\textbf{4.1d. Descent of the fold.} For this one description there is only one geometric point at a prescribed moving contact on each normalized input because the direction map is an isomorphism on the chosen open. Two identical small slots have been assigned the very same point. Identical large slots carry distinct points. All the ordered ramified tuples therefore form a single orbit under the large-slot permutations and the stabilizer is trivial. To check ramification on passing to the quotient, complete at a geometric orbit. A finite algebra over a complete local ring decomposes as the product of its completions at the finitely many points above the closed point, by lifting the idempotents in its special fiber. Taking invariants commutes with this completion by the averaging projector. Invariants of a transitive product of factors identify with the invariants in one factor under its stabilizer, by transporting a value in that factor to every other one. For a free orbit the map on the chosen completed local ring is consequently an isomorphism. The order two of the fold survives. The same calculation at general closed points computes the divisorial index. Ordered unramified places cannot acquire new ramification in a subextension, by multiplicativity of indices and separability of residues. Exactly one geometric fold remains, proving the mixed assertion.

\emph{Proof for pure triples.} \textbf{4.1e. A possible loss of two slots.} Choose a double contact \(u\) and a different singleton \(v\). The matrix sum has nonzero determinant because the two rank-one column lines differ and two is a unit. For \(d\ge3\) the count \((2,1,0,\ldots)\) has an unused index, so 4.1a--c applies. For \(d=2\) the only nonnegative count vectors of shape \(X\) differing from \((2,1)\) by a constant vector and using at most three slots are \((2,1)\) and \((1,0)\). In particular another pure triple cannot match the second possibility. In the first possibility all slots are used and the offset is determined as before.

\textbf{4.1f. Accounting for the missing trace.} In the second possibility the residual critical value, modulo a linear function, is \(L_X\). Fixed contacts contribute zero in that quotient. A contribution on a large curve has a vacant index in the comparison, so at each index its vector sum is constant, even if two additional terms cancel there. A contribution on another small shape must have constant count across its indices. With only two spare slots a positive constant count requires a conic and one contact at each index. Nonlinearity of \(L_X\) rules out all the alternatives that give only linear terms. The second conic must therefore have \(L_Y-L_X\) linear. A return to the original shape would restore the original count. For distinct shapes Lemma 2.3 identifies the exceptional pair, both smooth polynomial curves.

\par\smallskip\noindent\textbf{The quotient at repeated inputs.} Write \(u\) for the double contact and \(v\) for the singleton. The three ordered ramifying points fall into two orbits under the exchange of the first two slots, \[
    \{(v,u,u),(u,v,u)\},\qquad \{(u,u,v)\}.
\] For the two-element orbit the stabilizer is trivial, so 4.1d gives quotient index two over the target. At the fixed tuple choose the same parameter on both copies near \(u\). In the complete local ring put \(r=u_1+u_2\), \(z=u_1-u_2\) and \(w=u_3\). This linear change is invertible since \(2\ne0\). The exchange sends \(z\) to \(-z\) and fixes \(r,w\). Comparing coefficients of each power of \(z\) identifies the invariant subring with \(k[[r,z^2,w]]\). The quotient index along \(z=0\) is two. This diagonal lies in the critical locus because its first two differential columns agree. It is a smooth divisor, and the local square map of 3.2g has just one critical divisor. Thus it is the divisor carrying the ordered index two. Writing \(Z\) for the ordered source, \(Z'\) for the quotient and \(Y\) for the target, the tower formula of \cite{Val} gives \[
        2=e(Z/Y)=e(Z/Z')\,e(Z'/Y)=2e(Z'/Y)
\] at this point. Separability of the residues follows as in Lemma 3.2. Thus this orbit contributes no ramification in the quotient. No extra ramification arises from ordered unramified points. This proves the proposition. \qed

The distinction between the pure and mixed assertions is necessary. For the pair of \hyperlink{hitres7}{Lemma 2.3}, take the two critical parameters \(r,s\) on \(X\) and the two \(u,v\) on \(Y\). The values \(2h_{X,r}+h_{X,s}\) and \(h_{X,r}+h_{Y,u}+h_{Y,v}\) agree after correcting a translation. Their gradients then agree as well. The common Hessian is nonsingular and the mixed contacts include two different directions. \hyperlink{hitres9}{Lemma 3.2} therefore gives ramification on both maps. The exact count in Section 7.3 describes the resulting dependence.

\pdfbookmark[2]{Corollary 4.2}{res12}\hypertarget{hitres12}{}
\begin{statement92}[reconstruction from branch support]

For two ordered sums obeying the joint hypotheses, equality of the reduced supports of the divisorial branch loci of the function-field extensions implies that the multisets of shapes and the total translations agree. It suffices to compare only components whose normal map is dominant. Conversely these data give isomorphic ordered maps.

\end{statement92}

\noindent\emph{Proof.} Assume there are two distinct descriptions with the same indicated support. If one is mixed, its separating divisor ramifies on its quotient and is unramified on the other ordered field. Multiplicativity of ramification indices forces ramification on the first ordered field, contradicting equality of supports. If both are pure, apply the pure assertion of Proposition 4.1 with the same tower argument. Conversely, a permutation aligning the shapes followed by translations identifying their source factors gives an isomorphism over the fixed target because the offsets have the same sum. For inputs with all direction curves large the hypotheses on the two lists are individual, with no compatibility requirement. \qed

\section{A sharp simultaneous derangement estimate}\label{a-sharp-simultaneous-derangement-estimate}

Let \(G\) be the arithmetic group on the joint ordered generic fibers and \(G_0\) its geometric subgroup. They come from the compositum of the Galois closures over the target function field. Write \(\mathcal F\) for the coset inducing \(q\)-power Frobenius on the constant field of this compositum. Use the uniform measure on \(\mathcal F\). Each auxiliary quotient in Section 4 is defined over the ground field and carries an induced action. A derangement on a quotient is a derangement on the ordered fiber.

\pdfbookmark[2]{Lemma 5.1}{res13}\hypertarget{hitres13}{}
\begin{statement96}[averaging over blocks]

Consider a collection of quotient actions, each geometrically transitive. Suppose for each action there is a geometric element acting as one transposition there and trivially on every other action, and also trivially on some additional protected actions. Then there is a normal subgroup \(H\) of \(G\), contained in \(G_0\), fixing the protected actions, with the following property. Each chosen action has a \(G\)-invariant partition into blocks of common size \(b_i\ge2\). For fixed \(g\in\mathcal F\) and uniform \(h\in H\), the probability that \(hg\) is fixed-point-free on all chosen actions is \[
                \prod_i d(b_i)^{f_i(g)},\qquad
     d(b)=\sum_{j=0}^{b}(-1)^j/j!,
\] where \(f_i(g)\) counts setwise fixed blocks. Moreover \(\mathbb E_{\mathcal F} f_i=1\).

\end{statement96}

\noindent\emph{Proof.} \textbf{5.1a. Constructing the subgroup.} Generate \(H\) by the chosen elements and all their arithmetic conjugates. Normality of \(G_0\) places \(H\) inside it. Conjugation keeps a permutation trivial on an action where it was trivial. Thus each generating transposition still acts on just one chosen set and fixes the protected sets. In each chosen set draw an edge for each transposition obtained there. The graph is carried into itself by \(G\), and its components are permuted transitively by \(G_0\). They have equal sizes. There is an edge, so no component is a singleton.

\textbf{5.1b. Independent permutations inside components.} On a simple path, conjugating the next edge swap by the previously obtained swap from the starting vertex gives the swap from that vertex to the next. Induction gives every transposition within a component. Each of these constructions is supported on that component alone on the chosen sets. The image of \(H\) is therefore the full direct product of the component symmetric groups. Under uniform measure its coordinates are independent and uniform because every fiber of a surjective homomorphism is a coset of its kernel.

\textbf{5.1c. Fixed blocks.} A block moved by \(g\) cannot contain a fixed letter of \(hg\). On a block stabilized by \(g\), composition by its fixed permutation preserves the uniform measure. The probability of no fixed letter is \[
   \frac1{b!}\sum_{j=0}^b(-1)^j\binom bj(b-j)!=d(b)
\] by inclusion and exclusion. Multiplying gives the asserted product. Finally, if there are \(t_i\) blocks, a uniform element of the coset \(G_0g\) sends any specified block uniformly among the \(t_i\) by orbit-stabilizer. Linearity of expectation gives \(t_i/t_i=1\). \qed

\paragraph{Averaging before conditioning.}
Let $D_b$ be the number of derangements of $b$ letters. Separating the cases in which a specified letter lies in a two-cycle or a longer cycle gives $D_b=(b-1)(D_{b-1}+D_{b-2})$. The initial values $D_2=1$ and $D_3=2$ give $3D_b\ge b!$ for $b\ge2$ by induction. Thus $d(b)\ge1/3$, with equality at three.

In the absence of protected actions, write $F=\sum_{i=1}^m f_i$ for the total number of fixed blocks. For a given outer permutation the conditional probability of joint omission is at least $3^{-F}$. Part 5.1c gives $\mathbb EF=m$. Since $u\mapsto3^{-u}$ is convex,
\[
 \mathbb E\prod_i d(b_i)^{f_i}\ \ge\ \mathbb E\,3^{-F}
 \ \ge\ 3^{-\mathbb EF}=3^{-m}.
\]
This step uses only the first moment of each block count. For protected actions the conditional first moments have to be calculated again.

\pdfbookmark[2]{Proposition 5.2}{res14}\hypertarget{hitres14}{}
\begin{statement101}

For the \(m\) distinct descriptions of Section 4, the probability \(\rho\) of a simultaneous derangement on the \textbf{ordered} fibers in \(\mathcal F\) is at least \(3^{-m}\).

\end{statement101}

\noindent\emph{Proof.} Protect the \(r\) pure triples whose direction curve is a conic and whose input is a polynomial twisted cubic up to affine change. All other actions in Section 4 possess separate transpositions fixing every other quotient by Proposition 4.1 and its proof. Inertia is geometric, and an inertia generator in the joint Galois closure has the indicated projections. Use Lemma 5.1 on these \(m-r\) actions.

For a protected triple the ordered geometric action is the regular action of \(S_3\). In moment coordinates the three power sums recover the elementary symmetric functions, and the generic fiber consists of all six orderings. This remains the regular action arithmetically, since permutations of the identical source slots are defined over the ground field and the centralizer of their regular action has order six. The quotient retaining one distinguished parameter is the natural action of \(S_3\). In particular, avoiding the identity on this three-letter action suffices for derangement on the ordered fiber. On the protected actions the geometric image is \(S_3^r\). Indeed pure inertia gives a transposition on one of them and the identity on the rest. Geometric conjugation generates its full factor. Hence the event \(E\) of avoiding the identity on each protected action has probability \((5/6)^r\), and is unchanged under \(H\).

Here the assertion about the arithmetic action can also be checked without rationally normalizing the polynomial curve. Choose one geometric ordering. Every ordering is obtained uniquely by a permutation of the slots. A permutation commuting with all slot permutations is determined by the image of the chosen ordering, so the centralizer has at most six elements. The geometric group already supplies six by the invariant field of three independent variables under slot permutations. This proves equality. Its action on the three orbits of the exchange of the first two slots is faithful, because the intersection of the three point stabilizers in the natural action is trivial.

\par\smallskip\noindent\textbf{Conditioning away from the exceptional pair.} Suppose the selected protected inertia elements all act trivially on a particular unprotected action. Their geometric conjugates generate a subgroup fixing this action and mapping onto the full protected product. On each of its cosets the unprotected permutation is constant and the protected coordinates are uniform. Conditioning on \(E\) therefore leaves the mean block count equal to one by Lemma 5.1. By Section 4 the only cases still to consider have shapes \(X,Y,Y\) as in Lemma 2.3, with offsets allowed.

For such an action the ordered degree is six. The leading power sums of degrees one, two and three vanish simultaneously only at the origin, since Newton's identities then force all three elementary symmetric functions to vanish. There is no contribution at infinity. Projective Bézout gives \(1\cdot2\cdot3=6\). Both inputs here have small direction curves, so the mixed action retains the ordered slots. Write \(\iota\) for the exchange of the two \(Y\) slots. It acts freely on the generic fiber since the equal-slot diagonal has dimension two and cannot dominate the target. It commutes with monodromy since it is defined over the base. Conjugating a transposition \((a\ b)\) by \(\iota\) gives \((\iota a\ \iota b)\). Equality forces the set \(\{a,b\}\) to be an \(\iota\)-orbit. Thus every edge in \hyperlink{hitres13}{Lemma 5.1} stays inside one pair, and there are no isolated vertices. The blocks have size two, with three blocks.

\par\smallskip\noindent\textbf{The kernel on the protected actions.} Denote the protected map by \(\alpha:G\to S_3^r\) and this block action by \(\beta:G\to S_3\). Both are defined on the arithmetic group. Put \(K=\ker(\alpha|_{G_0})\). Its image under \(\beta\) is normal in the transitive group \(\beta(G_0)\). The orbits of a normal subgroup are permuted transitively, hence have equal size. There are three letters, so \(\beta(K)\) is either transitive or trivial. If transitive, the permutation on each \(K\)-coset sends each specified block uniformly among the three. Every protected coordinate is fixed on that coset. Summing the three probabilities \(1/3\) gives \(\mathbb E(f_i\mid E)=1\).

\par\smallskip\noindent\textbf{The case of a trivial kernel image.} Define \(\bar\beta(\alpha(h))=\beta(h)\) for \(h\in G_0\). This is well defined since \(\beta(K)=1\). The domain is \(S_3^r\). A transitive image in degree three has order three or six, and the abelianization of the domain has exponent two. Thus the image is \(S_3\). Each factor has normal image, and all proper normal subgroups of \(S_3\) are contained in \(A_3\). Some factor must surject. Every other factor commutes with that image and hence lies in the trivial center. It follows that \(\beta(h)=\varphi(\alpha_j(h))\) for one index \(j\) and one automorphism \(\varphi\) of \(S_3\).

\par\smallskip\noindent\textbf{Extension to the arithmetic coset.} Put \(\gamma=\varphi\circ\alpha_j\) on \(G\). For \(g\in G\) and \(h\in G_0\), normality gives \[
  \beta(g)\beta(h)\beta(g)^{-1}
  =\beta(ghg^{-1})=\gamma(ghg^{-1})
  =\gamma(g)\beta(h)\gamma(g)^{-1}.
\] Hence \(\gamma(g)^{-1}\beta(g)\) centralizes \(\beta(G_0)=S_3\), so \(\beta(g)=\gamma(g)\). On \(\mathcal F\) the full protected product is uniform. Conditioning on \(E\) restricts it to the product of the five nonidentity permutations in each factor. The supplying coordinate is uniform on these five and \(\varphi\) preserves that set. The three transpositions each fix one letter and the two three-cycles fix none. In this case the conditional mean is exactly \(3/5\).

The exceptional blocks have \(d(2)=1/2\) and conditional mean at most one. In every case \(\mathbb E(f_i\mid E)\log(1/d(b_i))\le\log 3\). Averaging \hyperlink{hitres13}{Lemma 5.1} conditionally and applying Jensen's inequality to the exponential proves \[
          \rho\ \ge\ (5/6)^r\,
          \mathbb E\left(\prod_i d(b_i)^{f_i}\mid E\right)
          \ \ge\ (5/6)^r 3^{-(m-r)}\ \ge\ 3^{-m}.
\] This argument uses the natural three-letter actions only for conditioning. On the protected \textbf{ordered} fibers every nonidentity element acts freely. \qed

\section{Identical directions and signed copies}\label{identical-directions-and-signed-copies}

\subsection{Affine twisted cubics}\label{affine-twisted-cubics}

We now prove \hyperlink{hitres3}{Corollary 1.2}. Identify the normalization of a common direction conic with \(\mathbb P^1\). For each polynomial twisted cubic with this direction conic, its position vector on \(\mathbb P^1\) has a single pole, at the direction given by its leading cubic vector. If two such poles agree, the parameter change preserves infinity and is affine. The derivative relation in Section 1 is then constant, and the curves are scalar copies up to translation by integration of cubics in characteristic \(p>3\). Thus distinct translation classes in the corollary have distinct poles on their common conic. Their position vectors are linearly independent modulo constants, by inspecting each pole separately. \hyperlink{hitres11}{Proposition 4.1} applies. Notice that different conics may have the same leading vector direction.

\subsection{Signed variant}\label{signed-variant}

For the small direction curves we can instead permit translates of \(X\) and \(-X\) for each representative \(X\), now selected modulo translations and reflection. Distinguish the sign of a slot in its description. No \(-X\) can be a translate of \(X\). Indeed reflection preserves the direction map, and birationality forces the translating reflection to fix a generic point of \(X\). Assume their vector functions for each small \(T\) are independent modulo constants as in Section 4. Put \[
              M_X(\ell)=d_X^{-1}\sum_j h_{X,j}.
\] Assume further that the \(M_X\) over \textbf{all small representatives} are linearly independent over \(k\) modulo linear functions of the homogeneous normal \(\ell\). Large inputs retain the assumptions of Theorem 1. These additional hypotheses are required here only for the signed variant.

In comparing two critical values, use signed counts for the small indices. \hyperlink{hitres6}{Lemma 2.2} shows that differences are constant per shape across the indices. Each such constant contributes its multiple of \(d_X M_X\) to the critical value difference. For a large direction curve there is an unused index, so all its vector differences are constant positions and contribute only linear terms. The mean hypothesis forces all the small signed count differences to vanish.

For a mixed triple keep the same assignment as before, except that two opposite signs of the same small shape must have different indices. If all three slots are on one small direction curve, choose two different indices so that repeated equal signs coincide and opposite signs are separated. Each occupied group of two at one index still has nonzero summed Hessian by the same proof with signs. If two opposite copies of one shape are on one direction curve and the third slot is on another, their combined Hessian \(R\) is the difference of two rank-one matrices of distinct lines. It is nonsingular. Swapping the first two contact assignments changes it to \(-R\). For the remaining rank-one matrix \(H\) one has \(\det(R+H)+\det(-R+H)=2\det R\ne0\), so one assignment works. In all other distinct-contact cases use \hyperlink{hitres10}{Lemma 3.3} with the indicated signs. Since the sum of the absolute signed counts at each shape is now the number of slots used there, comparison again exhausts the three slots.

Pure triples now include all sign patterns of one small shape. For equal signs use the previous quotient. For signs \(+,+,-\) or \(-,-,+\) put the like signs together at one contact and the third at a different one. Keep the ordered action. Its Hessian is nonsingular and its signed counts force the unique critical tuple, since there is no room for cancellation. All selected pure patterns have absolute signed counts summing to three. The signed count comparison therefore separates them even from mixed triples and prevents fixed critical points. Thus every action has its own transposition fixing all others. \hyperlink{hitres13}{Lemma 5.1} applies directly without protected actions and gives the same bound. \hyperlink{hitres12}{Corollary 4.2} follows as before.

For twisted cubics distinct leading directions of the representatives suffice for the signed variant. Writing \(\ell\cdot X(t)=at^3+bt^2+ct+e\) gives \[
                 M_X=e-bc/(3a)+2b^3/(27a^2).
\] Each mean has a genuine double pole on its own line \(a=0\), since the three nonconstant coefficient forms are independent. The means are independent modulo linear forms by these distinct poles. This includes the signed moment-curve setting as well as multiple such frames. For a single signed frame \cite{D} gives more precise counts.

\subsection{Scalar multiples with four or more directions in a line section}\label{scalar-multiples-with-four-or-more-directions-in-a-line-section}

We give a second version that requires no comparison between means on \emph{different} direction curves. It permits arbitrary scalar multiples. This version is independent of the signed extension in Section 6.2.

\pdfbookmark[2]{Theorem 6.1}{res15}\hypertarget{hitres15}{}
\begin{statement122}[trace criterion]

Suppose all the direction curves have degree at least four. Retain the degree and birationality assumptions of Section 1. For each individual \(T\) of degree four, five or six, form the space \[
 U_T=\operatorname{span}_k\{x_X:T_X=T\}\pmod {k^3}.
\] Suppose the following map to homogeneous functions modulo linear forms is injective on \(U_T\). \[
       x\longmapsto \mathcal T_T(x)=\sum_{j=1}^{d}\ell\cdot x(P_j)
                                     \pmod{\text{linear forms}}.
\] Then (1) and both conclusions of Corollary 1.1 hold. The reconstruction conclusion of Corollary 4.2 holds under the joint hypotheses. No condition on \(U_T\) is imposed for \(d\ge7\).

\end{statement122}

\noindent\emph{Proof.} Treat every triple as mixed and divide by all permutations of identical shapes. Choose distinct indices on each direction curve. In the comparison of two critical values, Lemma 2.2 gives a common difference class in \(U_T\) at all indices of a given \(T\). A nonzero common class requires every index to occur on at least one side. There are six slots across both triples, so at most one direction curve can carry such a class, and it must have degree at most six. All the other contributions are linear forms. The critical value identity and injectivity now kill the remaining class. Each selected index needs at least one moving slot on the other side, leaving no room for fixed critical points. This proves separation and uniqueness up to the quotient, exactly as in Proposition 4.1, once we exhibit a nonsingular sum Hessian.

If three direction curves occur, use \hyperlink{hitres10}{Lemma 3.3}. If two occur, take two disjoint pairs of indices on the repeated curve and three indices on the other. For a single curve of degree at least seven use the argument of Section 4. It remains to treat three slots on one \(T\) of degree \(4\le d\le6\).

At index \(i\) write the three rank-one matrices as \(a_i A_i,b_i A_i,c_i A_i\) with \(A_i\) fixed and all coefficients nonzero. This is possible since their column lines coincide. Put \(p_{ij}=[A_i,A_j]\ne0\) for \(i\ne j\). If every distinct assignment were singular, division by \(a_i b_j c_k\) would give \[
       p_{jk}/a_i+p_{ik}/b_j+p_{ij}/c_k=0
                  \qquad(i,j,k\text{ distinct}).
\] Swapping \(i,j\) gives \(p_{jk}u_i=p_{ik}u_j\) for \(u_i=1/a_i-1/b_i\). If one \(u_i\) is nonzero then all are, and for every four distinct indices \[
                      p_{jk}p_{il}=p_{ik}p_{jl}.
\] This is impossible for all orderings of the four column lines. Indeed normalize them projectively to \(\infty,0,1,z\). Up to a common factor and individual rescalings, the pairings are the squared two-by-two determinants of representatives. The three complementary products are therefore proportional to \((1-z)^2,z^2,1\). Equality of all three contradicts \(z\ne0,1\) in characteristic greater than three. Hence \(a_i=b_i\), and exchanging the last two slots gives \(b_i=c_i\).

We now have identical matrices \(H_i\) in the three slots at each index. Write \(R=\sum_i H_i\). For \(d=4\) the supposed singularity gives \(\det(R-H_i)=0\) for every \(i\). Thus \([R,H_i]=\det R\), and summation gives \(2\det R=4\det R\). Consequently \(R\) pairs to zero with all the \(H_i\), which span the symmetric matrices, so \(R=0\). For \(d=5,6\) compare the zero determinants on adjacent triples. Put \(w_{ij}=[H_i,H_j]\). For two distinct indices \(i,l\) and any distinct \(j,k\) outside them, subtraction gives \[
       (w_{ij}-w_{lj})+(w_{ik}-w_{lk})=0.
\] There are at least three outside indices, so every difference vanishes. All \(w_{ij}\) are equal by symmetry, and their sum over a triangle is zero, contradicting \(w_{ij}\ne0\).

In the four-index case \(R=0\) says the trace of the first slot has zero Hessian. We justify explicitly why characteristic \(p\) cannot make this happen here. On the normalization of \(T\) the coordinates of \(x_X\) have a common pole divisor \(E\) of degree at most \(D\), the pullback of the hyperplane at infinity. For a general affine line in the normal chart with parameter \(z\), its pencil on \(T\) gives a finite separable map to \(\mathbb P^1_z\) of degree \(d\). The restriction of the trace is the field trace of \(\ell(z)\cdot x_X\). Its poles are bounded by the pushforward of \(E\) plus a single simple pole allowance at infinity. Indeed for each coordinate of \(x_X\) multiplication by a uniformizer of the base to the sum of the pole orders upstairs makes it integral at every point over the base place. Its trace is then integral there. The affine coefficients of \(\ell(z)\) add at most one at infinity. Thus the trace has total pole degree at most \(D+1<p-1\). A rational function of this degree with zero second derivative has no finite pole, by differentiating a leading pole twice, and its polynomial degree is at most one. Hence the homogeneous trace is linear. More explicitly, a finite pole divisor in the normal chart would meet a general line, and a polynomial of degree at least two would retain that degree on a general line. This contradicts injectivity on the nonconstant first slot.

We have obtained a nonsingular Hessian in all cases. \hyperlink{hitres9}{Lemma 3.2} gives one transposition after the indicated quotient because the selected contacts are distinct and the permutations act freely. The separating divisors give reconstruction, and Sections 5 and 7 give the count. \qed

\pdfbookmark[2]{Corollary 6.2}{res16}\hypertarget{hitres16}{}
\begin{statement129}[polynomial embeddings]

Take any collection of polynomial closed embeddings \[
        X(t)=v_n t^n+v_{n-1}t^{n-1}+\cdots+v_0,\qquad 5\le n\le D,
\] with birational direction maps. For \(5\le n\le7\) require \(v_n,v_{n-1}\) to be linearly independent and the leading direction \([v_n]\) to be a smooth point of \(T_X\). Then Theorem 6.1 applies to all invertible affine images of all these curves together, with no restriction on scalar copies. In particular it applies to arbitrary affine images of \((t,t^{n-1},t^n)\) for any mixture of degrees \(5\le n\le D\).

\end{statement129}

\noindent\emph{Proof.} The derivative system has no finite base point by immersion and none at infinity. Birationality gives \(d=n-1\). For a fixed \(T\) of degree four through six all the parametrizations therefore have the same \(n\). Choose one representative per pole on the normalization of \(T\). Parametrizations with the same pole differ on the source by an affine change. Their derivatives after this change give the same base-point-free homogeneous system up to a constant, and integration in degree \(n<p\) identifies their positions up to scaling and translation. The representatives span \(U_T\).

Write \(\ell\cdot X(t)=a t^n+b t^{n-1}+\cdots\). At a general point of \(a=0\), \(b\) is a unit. Exactly one critical point goes to infinity, with \[
          t=-\frac{(n-1)b}{na}+O(1).
\] This follows from the simple root at zero of the reversed derivative at \(a=0\). The others are integral. At the escaping root, \(at+b\) specializes to \(b/n\), so the trace has a pole of order \(n-1\). Away from \(a=0\) all roots are integral in each local discrete valuation ring of the chart. The selected poles have distinct images on \(T\) because normalization is one-to-one over the smooth locus and the leading directions are smooth by hypothesis. Each representative therefore has a pole of its trace on a line where all the other traces are regular. Linear independence modulo linear forms proves injectivity. In the displayed example the derivative ratios include nonzero multiples of \(t^{n-2}\) and \(t^{n-1}\), giving a rational inverse. Only infinity maps to the leading direction, where the ratio of the last two coordinates is a local parameter. Thus the image is smooth there. \qed

\subsection{Unequal dilations of twisted cubics}\label{unequal-dilations-of-twisted-cubics}

In this section a dilation is the scalar image \(cX=\{cx:x\in X\}\) in \(\mathbb F_q^3\). We write \(X+X\) for the sum of two copies when the distinction matters. The following extension allows, for example, all translates of \(X\) and \(2X\) together. One cannot simply use Section 6.2 for these inputs. Two copies of a contact on \(X\) have exactly the weight of one contact on \(2X\).

\pdfbookmark[2]{Theorem 6.3}{res17}\hypertarget{hitres17}{}
\begin{statement134}[dilations]

Let \(p>27\). Let \(X_j\) be affine polynomial twisted cubics over \(\mathbb F_q\) with pairwise distinct leading directions. For each \(j\) choose a set \(A_j\subset\mathbb F_q^\times\). For each such set \(A\), write \(U=A\cap(A+A)\) and assume the following two conditions, with repetitions allowed.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each nonzero sum of two members of \(A\) determines the unordered pair.
\item
  \((U+U)\cap A=\varnothing\).
\end{enumerate}

Take arbitrary translates of \(aX_j\) for \(a\in A_j\). The omission bound (1) with \(D=3\), the reconstruction conclusion of \hyperlink{hitres12}{Corollary 4.2} under the joint hypotheses, and the consequences of Section 8 hold for these inputs. In particular each frame can have \textbf{any two} nonzero scales.

\end{statement134}

For the last assertion normalize the scales to \(1,c\) with \(c\ne1\). The sums \(2,1+c,2c\) are distinct. The only cases with \(U\ne\varnothing\) are \(c=2,1/2\). In each of them \(U\) consists of the element \(2a\) in the presentation \(\{a,2a\}\), and \(4a\) is absent. Larger examples are \(\{1,3,\ldots,3^{s-1}\}\), where the notation means consecutive powers of three and \(2\cdot3^{s-1}<p\). Base-three expansions give condition 1 and \(U\) is empty.

\noindent\emph{Proof.} Regard each \(X_j\) as a frame. Its two indexed contacts have the critical values of Section 2. Scaling multiplies both values and Hessians by the scale. The vector functions of distinct frames sharing a conic are independent modulo constants by their distinct poles, as in Section 6.1. The means of all frames are independent modulo linear forms by Section 6.2. Consequently equality of critical values forces equality of the \textbf{sum of the scales at each frame and each contact index}. Indeed Lemma 2.2 first shows that the two differences per frame coincide. Summing the equal differences against the two contacts and using independence of the means forces each difference to be zero.

We choose contacts that determine their three weighted slots uniquely, up to permuting identical slots. We check the Hessian at the same time.

\par\smallskip\noindent\textbf{Three frames.} Each occupied frame costs a slot, so the three weights and indices are forced. For distinct conics use Lemma 3.3, which allows nonzero scalar factors. If two frames share a conic, put them at one index, using the other index for the third frame if necessary. The two rank-one terms cannot cancel, by the distinct-pole argument and the differential calculation in Proposition 4.1. Two different column lines remain.

\par\smallskip\noindent\textbf{One frame.} Among three scales select a pair with nonzero sum \(s\), leaving a singleton \(c\), so that either \(s\notin A\) or \(c\notin U\). To prove existence, if all three scales belong to \(U\), any pair of nonzero sum works by condition 2. Such a pair exists in odd characteristic. If some \(c\) lies outside \(U\), first try the complementary pair. If it sums to zero the scales are \(a,-a,c\). At least one of \(c+a,c-a\) is nonzero, and neither can belong to \(A\), since adding the opposite scale would put \(c\) in \(U\).

Place the pair at one index and the singleton at the other. The two nonzero weights give a nonsingular Hessian. The other side of a comparison needs at least one slot at each of these two indices. There is no room for another frame, since a lone scale cannot disappear. Reversing the two multiplicities would require both \(s\in A\) and \(c\in U\), which was excluded. Condition 1 now identifies the pair.

\par\smallskip\noindent\textbf{Two frames.} Call them \(X,Y\) with \(X\) repeated. Put the two \(X\) slots at different indices. This occupies three frame-index pairs, forcing every scale and assignment. We must still find a nonsingular Hessian. If the frames share a conic, the \(Y\) slot joins one \(X\) slot without cancellation, again by distinct poles. Suppose the conics are distinct. Write \(H_1,H_2\) for the \(X\) matrices and \(K\) for a chosen \(Y\) matrix, absorbing the third scale into \(K\). Let \(a,b\) be the two \(X\) scales.

When \(a=-b\), switching the two indices replaces \(R=aH_1+bH_2\) by \(-R\). Since \(\det R\ne0\) and \(\det K=0\), the two determinants sum to \(2\det R\ne0\). For the remaining cases suppose that both assignments always give singular matrices. Specialize the normal to a general tangent line of the \(Y\) conic as in \hyperlink{hitres10}{Lemma 3.3}. The \(H_i\) are regular with distinct column lines. The simple pole of \(K\) on the local double cover has rank-one leading term \(K_0\ne0\). The two leading determinant equations are \[
      [aH_1+bH_2,K_0]=[bH_1+aH_2,K_0]=0
\] with \(H_i\) now specialized. If \(a^2\ne b^2\) this forces \(K_0\) to share both column lines, impossible.

It remains that \(a=b\). Normalize \(X(t)=(t,t^2,t^3)\) and use the chart of normals \((c,b',1)\). The Hessian of its critical mean \(-b'c/3+2(b')^3/27\) in \((c,b')\) is \[
 R_0=\begin{pmatrix}0&-1/3\\-1/3&4b'/9\end{pmatrix}.
\] The first two contacts together have Hessian \(2aR_0\). On the direction conic of \(Y\) write a general point as \([1:t:g]\). The function \(t\) is a separating parameter, since projection to \(t\) has degree at most two and is nonconstant. Write \(dY/dt=f(1,t,g)\) with \(f\ne0\) in its function field. The normal line through this point is given by \(c=-b't-g\) with \(b'\) free over that field. If the third scale is \(e\), formula (2) gives \[
     K=-\frac{ef}{b'+dg/dt}
            \begin{pmatrix}1&t\\t&t^2\end{pmatrix}.
\] In fact differentiation of \(f\) contributes a tangent, killed by the normal. The rank-one numerator matrix \(N\) has determinant zero. The cross term in the determinant expansion is \(\operatorname{tr}(\operatorname{adj}(R_0)N)=4b'/9+2t/3\). Using \(\det R_0=-1/9\) gives \[
 9(b'+dg/dt)\det(2aR_0+K)
   =-4a\bigl(a(b'+dg/dt)+ef(2b'+3t)\bigr).
\] The factor \(b'+dg/dt\) is generically nonzero because \(b'\) is free. Consequently identically vanishing determinant implies \[
             a(b'+dg/dt)+ef(2b'+3t)=0 .
\] The coefficient of \(b'\) forces \(f=-a/(2e)\) constant. Let \(u\) be the original polynomial parameter of \(Y\). At any finite pole of \(t(u)\) the differential \(dt\) would have a pole, since its pole order as a function is at most two. The equality \(dY_1=f\,dt\) forbids this. Thus \(t\) is polynomial of degree one or two. From \(dY_2=ft\,dt\) and \(\deg Y_2\le3\) we obtain \(\deg t=1\), since a quadratic \(t\) would give a derivative of degree three. Now \(\deg Y_1=1\) and \(\deg Y_2=2\) in characteristic greater than three. The leading direction of \(Y\) is \([0:0:1]\), also that of \(X\), contrary to hypothesis. This completes the Hessian check.

\par\smallskip\noindent\textbf{Quotients and count.} Distinct leading directions identify the frame. Within it a nonzero dilation preserving a curve up to translation must be the identity, since it preserves each tangent direction and the direction map is birational. Thus the weighted descriptions modulo translations are unambiguous. The comparisons have recovered every weighted assignment up to permutations of identical slots. Equality of the values then recovers the total offset. For three identical slots use the pure quotient of Proposition 4.1. For exactly two identical slots exchange them in the quotient if they were placed at distinct contacts, and keep the ordered action if they coincide. The former exchange is free on the ramifying tuples and the latter case has just one such tuple. In every other case keep the ordered action. Lemma 3.2 now gives a separate transposition for every description. Apply Lemma 5.1 with no protected actions, followed by Section 7. Equality of branch supports also forces equality of descriptions by the proof of Corollary 4.2. \qed

The second hypothesis is sufficient. For instance \(\{1,2,4\}\) fails it because \(2,4\in U\) and \(2+2=4\). Here the indexed weights \((4,2)\) can arise from \((2,2)\) at the first contact and \(2\) at the second, or from \(4\) at the first and \((1,1)\) at the second. This is an actual ambiguity in the comparison, and does not by itself yield a covering.

\subsection{Arbitrary dilations}\label{arbitrary-dilations}

A private branch surface can fail even for two sums. For weights \((1,1,3)\) and \((2,2,1)\) at the same offset, the two branch surfaces agree as a set. Their roles are interchanged. We now retain the action on the ordered fiber and allow such coincidences. The conclusion here concerns omission. The reconstruction assertion of \hyperlink{hitres17}{Theorem 6.3} requires its own hypotheses.

\pdfbookmark[2]{Theorem 6.4}{res18}\hypertarget{hitres18}{}
\begin{statement150}[unrestricted scale sets]

Let \(p>27\). Take any number of affine polynomial twisted cubics with pairwise distinct leading directions. From each take arbitrary nonzero scalar multiples and arbitrary translates. For every list of sums of three of these curves, including repetitions and all sums across frames, (1) holds with \(D=3\). The conclusions of \hyperlink{hitres2}{Corollary 1.1} and Section 8 hold as well. Here the term frame refers to a chosen base curve before scalings and translations. In particular the scale set on a single twisted cubic may be all of \(\mathbb F_q^\times\). The restriction on \(m\) in (1) still applies.

\end{statement150}

\paragraph{How the seven steps fit together.}
A necessary condition for a rational decomposition is a fixed letter in the corresponding permutation action. Our aim is to count joint elements for which every action fails that test. The following order specifies what may still be varied at each stage.
\begin{enumerate}
\item Step 1 separates the frames and records a split by its unordered pair of weights. The offset and total weight remain part of each label.
\item Steps 2 and 3 determine the permutation actions. A balanced split has two contact assignments. Repeated slots require separate permutations of the blocks and of the letters inside them.
\item Step 4 identifies the changes that can be made without disturbing earlier choices. Only the indicated subgroup factors can be sampled independently. In particular equal rotation supports must be treated together.
\item Step 5 counts derangements for nonzero totals. Step 6 treats zero totals, for which a sign at one label can constrain the next label under doubling.
\item Step 7 combines these estimates with the contributions from different frames and applies the counting result of Section 7.
\end{enumerate}
For sums each using only one frame, the proof uses only the elementary geometry of the moment curve and the count of Section 7. The part for sums across frames also uses the contact and Hessian arguments of Section~\ref{unequal-dilations-of-twisted-cubics}. We give the proof in steps. We work on generic fibers throughout. Geometric inertia means an inertia generator in the joint geometric Galois closure. All the orders here are prime to \(p\), since the permutation degrees are at most 27.

\pdfbookmark[3]{Step 1. Separating the frames.}{arbitrary1}
\par\medskip\noindent\textbf{Step 1. Separating the frames.} Absorb constant terms into the offsets. Descriptions are identified up to permutations of their slots. On one frame choose coordinates in which its curve is \(M(t)=(t,t^2,t^3)\). A description has weights \((a,b,c)\), sum \(s=a+b+c\) and offset \(v\). Write \[
 [e]=\{e,s-e\},\qquad B_{[e]}=v+\overline{\{eM(t)+(s-e)M(u):t,u\in k\}}
\] in these coordinates, taking only \(e(s-e)\ne0\). A label always includes the frame, \(v\) and \(s\). It specifies a surface with dominant normal map. Indeed the annihilating normal recovers the two distinct contact parameters as the roots of a quadratic. The two columns of the differential are independent there. Its general point has one assignment for unequal weights and two for equal weights. For unequal weights, interchanging the contacts changes the sum by \((2e-s)(M(t)-M(u))\).

The determinant of the sum differential is \(-6abc(x-y)(x-z)(y-z)\). Thus the indicated surfaces, for \(e\) a singleton weight, exhaust the divisorial critical images with dominant normal map. A zero pair weight gives only a curve. On a diagonal with nonzero pair weight the kernel is transverse to the diagonal, since it is spanned in the paired coordinates by \((b,-a)\) for pair weights \(a,b\). The determinant has a simple zero there. This gives a fold at each assignment. In particular a balanced split \(2e=s\) can give \textbf{two} disjoint transpositions even for three distinct weights. For a single frame there are no further branch points over the generic point of such a surface. One can either use Lemmas 3.1--3.2 or fix the first two generic coordinates and use the conic and rational parametrizations below. For repeated weights the singleton equation has leading coefficient independent of the last target coordinate, and the remaining parameters satisfy a monic quadratic. This also rules out escape at a finite last coordinate for generic first two moments.

For clarity, within a single frame the label is intrinsic. At homogeneous normal \(\ell\) the critical value is \(e h_1+(s-e)h_2+\ell\cdot v\), with \(h_i=\ell\cdot M(t_i)\) at the two roots. These roots are interchanged by the nontrivial automorphism of a generic quadratic. Subtracting conjugates of a comparison recovers the coefficient difference up to sign. The sum \(h_1+h_2\) is nonlinear by the explicit mean of Section 6.2, hence comparison recovers \(s\) and then \(v\). The same conclusion across frames follows from the indexed coefficient comparison at the start of the proof of \hyperlink{hitres17}{Theorem 6.3}, which uses no conditions on scale sets. Two nonzero indexed coefficients on one frame take at least two slots there. A single remaining slot on a different frame cannot disappear. Consequently inertia at these surfaces fixes every description using more than one frame.

\par\smallskip\noindent\textbf{What an inertia label records.} Fix a general point of the indicated surface and order its two contacts \(u,v\) temporarily. The ordered tuples above that point that can ramify have each coordinate in \(\{u,v\}\) by 3.2d. Constant tuples have image of dimension one. Every other tuple gives a partition into one slot and two slots. The coefficient of \(M(u)\) is the sum of the weights in the first part assigned to \(u\). Equality at the generic point forces both indexed coefficients by the previous comparison. For each admissible assignment, the Hessian is a sum of two nonzero rank-one matrices with distinct column lines and is nonsingular. The local calculation of 3.2g--h gives one exchange for each such tuple, with disjoint supports. A balanced coefficient permits interchanging the two contacts even when the slot weights are all distinct.

Let \(H\) be generated by these one-frame inertia elements and their arithmetic conjugates. It lies in \(G_0\). We prove, for every \(g\in\mathcal F\), that a uniform element of \(Hg\) deranges all \(l\) one-frame descriptions with probability at least \(3^{-l}\). This uniformity allows the other descriptions to be treated last. For total zero we can merge a triple with its negative at the same offset. In moment coordinates after removing the offset, let the target be \((A,B,W)\). Replacing every parameter \(t\) by \(B/A-t\) and negating all weights preserves all three coordinates when \(s=0\). This is an involution over the generic target. Merging reduces \(l\) and only improves the bound.

\pdfbookmark[3]{Step 2. The distinct-weight actions.}{arbitrary2}
\par\medskip\noindent\textbf{Step 2. The distinct-weight actions.} Work over the algebraic closure of the first two generic coordinates and vary \(W\). This gives a subgroup of geometric monodromy by extension of the constant field of this one-variable problem. We use the following three cases.

\emph{No vanishing subsum.} The first two equations cut out a smooth affine conic. After subtracting \(A/s\) from each variable the quadratic form on the weighted-mean-zero plane is nondegenerate, since the orthogonal complement is the constant vector of norm \(s\). Its two points at infinity are distinct. The third coordinate has a triple pole at each. Indeed a common nonzero zero of the first three weighted homogeneous power sums would give a vanishing subsum. Group the nonzero parameter values and use the invertible matrix of their first through \(j\)th powers for \(j\) distinct values. Thus the map has degree six.

Each of the three singleton choices gives two critical points on the conic. For a split \(e,s-e\) the two first-moment equations for the contacts give two distinct solutions, and they give different last coordinates unless \(2e=s\). For example after centering the first moment the third moment is proportional to \((s-2e)(t-u)^3\) with nonzero remaining coefficient. Distinct split labels give disjoint finite branch values over generic \((A,B)\), since different surfaces meet in dimension at most one. Two labels in a triple agree only for equal entries or a zero third entry. Thus at most one finite branch value gives a double transposition. All other finite inertia is simple.

The graph of conjugates of simple transpositions is connected. Otherwise its equal-sized components give a transitive quotient on two or three blocks. On two blocks of size three the possible double transposition cannot exchange blocks. On three blocks of size two it can induce at most one transposition. In the corresponding intermediate cover of the line the total ramification contribution is at most \(1\) in degree two and \(1+2\) in degree three, allowing maximal ramification at infinity. Both contradict the tame Riemann--Hurwitz lower bound \(2n-2\) in degree \(n\) \cite{RH}. The edge transpositions therefore generate \(S_6\). This argument avoids a generation assertion about the full affine fundamental group.

Here is the intermediate-cover argument in detail. The geometric generic line problem has connected source, the smooth conic with its pole points removed. Take the smooth projective curve with function field fixed by the stabilizer of one graph component in the splitting field. It is connected, and its degree over the target projective line is the number of components by orbit-stabilizer. The image of a transposition used as an edge fixes every component. A permutation exchanging two size-three components must move at least six letters. On three components of size two the exceptional involution can give only the identity or a transposition. Thus the finite branch contribution in the quotient is at most zero or one respectively. Over infinity the sum of the indices is the degree \(n\) and the contribution is at most \(n-1\). Tameness follows because the full group embeds in \(S_6\) and \(p>27\). Riemann--Hurwitz gives total contribution \(2g-2+2n\ge 2n-2\), where \(g\) is the genus of this intermediate curve. The two upper bounds are \(1<2\) and \(3<4\). This also explains why one may not simply discard the balanced label before establishing connectivity.

\emph{An opposite pair.} Write the weights as \((r,-r,s)\), with \(s\ne0,\pm r\). Then \(x-y=(A-sz)/r\), \(x+y=(B-sz^2)/(A-sz)\) and \[
 4W=(A-sz)^3/r^2+3(B-sz^2)^2/(A-sz)+4sz^3 .
\] The simple pole is at \(z=A/s\) where \(B-A^2/s\ne0\) generically. At infinity the coefficient of \(z^3\) in \(4W\) is \(s(1-s^2/r^2)\ne0\). The parameters \(x,y\) are recovered rationally from \(z\), so this is a connected degree-four map. Inertia at infinity has cycle lengths \(3,1\). Of \(r,-r\) at most one equals \(s/2\), so at least one finite split gives a single transposition. Transitivity and the element of order three make the order divisible by twelve. The only index-two subgroup of \(S_4\) is \(A_4\) because the conjugate transpositions generate and must all have the same image in a quotient of order two. The odd element therefore forces \(S_4\).

\emph{Total zero.} Translate the parameters by \(-B/(2A)\), giving target \((A,0,C)\) with \(C=W-3B^2/(4A)\). Set the three translated parameters equal to \(z+u,z+v',z\). Then \[
 v'=(A-au)/b,\quad z=-\frac{au^2+b(v')^2}{2A},\quad
 C=au^3+b(v')^3-\frac{3(au^2+b(v')^2)^2}{4A}.             \tag{7}
\] The coefficient of \(u^4\) is \(-3a^2(a+b)^2/(4Ab^2)\ne0\). This polynomial map is connected of degree four. With two weight totals \(e,-e\), centering the second moment gives \(e(t^2-v^2)=0\) and the first gives \(e(t-v)=A\ne0\). Hence \(v=-t\) and \(t=A/(2e)\), giving \(C=A^3/(4e^2)\). Distinct singleton weights cannot be negatives since the third weight would vanish. Thus there are three distinct finite simple branch values. The polynomial derivative has degree three, so these exhaust its finite critical points. A disconnected transposition graph would have two components of size two. The resulting degree-two intermediate cover would have no finite branch contribution and at most one at infinity, contradicting \cite{RH}. The group is \(S_4\).

\textbf{2a. The ramification totals on the generic line.} Each smooth projective source above has genus zero. Each map is separable and tame since its degree is less than \(p\). A pole of order \(j\) contributes \(j-1\) to Riemann--Hurwitz and each simple fold contributes one. A balanced split counts twice when its two points have the same image. For the opposite pair the two noncollapsed splits each have two assignments over generic \((A,B)\). Both are in the chart \(A-sz\ne0\), since its complement forces \(B=A^2/s\). For total zero the centered calculation gives one point for each split. Thus the counts are

\begingroup\normalfont\small\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
Weights & Degree & Pole orders & Finite contribution & Total \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
No vanishing subsum & \(6\) & \(3,3\) & \(2+2+2\) & \(4+6=10\) \\
Opposite pair & \(4\) & \(3,1\) & \(2+2\) & \(2+4=6\) \\
Total zero & \(4\) & \(4\) & \(1+1+1\) & \(3+3=6\) \\
\end{longtable}\endgroup

Each total equals twice the degree minus two. This exhausts the ramification on the generic line. Divisors with nondense image in the \((A,B)\)-plane need not meet this line. We do not need to determine their inertia. The selected fold inertia groups and their arithmetic conjugates generate a normal subgroup \(H\) of \(G_0\). Each arithmetic coset \(G_0g\) is a disjoint union of equal-sized cosets \(Hh\). A lower bound valid on every such coset therefore survives averaging, even if other divisors contribute further inertia.

\textbf{2b. Equations of the split surfaces.} Work in the target coordinates after subtracting the offset. For \(s\ne0\) let \[
 \begin{aligned}
 D_s&=sB-A^2, & J_s&=s^2W-3sAB+2A^3,\\
 \Phi_{s,e}&=\bigl(e(s-e)J_s^2-(s-2e)^2D_s^3\bigr)/s^2 .
 \end{aligned}
\] At the split \(eM(t)+(s-e)M(v)\) expansion gives \[
 D_s=e(s-e)(t-v)^2,\qquad J_s=e(s-e)(s-2e)(t-v)^3.
\] The change from \((A,B,W)\) to \((A,D_s,J_s)\) is triangular with invertible diagonal. For \(2e\ne s\), the equation \(\Phi_{s,e}=0\) is irreducible, since a nonzero constant times \(D_s^3\) has odd valuation at \(D_s=0\) and cannot be a square in \(k(A,D_s)\). For \(2e=s\) it is the square of \(J_s/2\). In each case the split image is dense in the reduced hypersurface by the rank-two calculation in Step 1.

For \(s=0\) the split gives \(A=e(t-v)\) and \(B=A(t+v)\). Substituting in \(W=e(t^3-v^3)\) gives the polynomial \[
       T_e=A^4+3e^2 B^2-4e^2 A W.
\] It is primitive and linear in \(W\), since \(A\) does not divide \(A^4+3e^2B^2\). Hence it is irreducible and defines the split surface. In particular the entire plane \(A=0\) is not a component.

\textbf{2c. Discriminants over all three target coordinates.} For the opposite pair put \(U=A-sz\), \(V=B-sz^2\). Multiplication of the rational equation by \(r^2U\) gives \[
 G(z)=U^4+3r^2V^2+4r^2U(sz^3-W).
\] Its leading coefficient is \(s^2(s^2-r^2)\). For total zero put \(c=-a-b\). Multiply (7), with the right side subtracted from \(C\), by \(4Ab^2\). This gives \[
 \begin{aligned}
 Q(u)={}&b^2(4AW-3B^2)-4A\bigl(ab^2u^3+(A-au)^3\bigr)\\
       &+3\bigl(ab u^2+(A-au)^2\bigr)^2 .
 \end{aligned}
\] Its leading coefficient is \(3a^2c^2\). The two polynomial identities are \[
 \begin{aligned}
 \operatorname{disc}_z G
   &=-6912\,r^6s^4(r^2-s^2)\Phi_{s,r}\Phi_{s,-r},\\
 \operatorname{disc}_u Q
   &=-6912\,a^4b^4c^4 T_aT_bT_c .
 \end{aligned}
\] Here are explicit operations for checking the factorizations. For coefficients \((l,m,n,o,h)\) in descending order form \[
 I=12lh-3mo+n^2,\qquad J=72lnh+9mno-27lo^2-27m^2h-2n^3.
\] Expansion of the Sylvester determinant of the quartic and its derivative, divided by \(l\), gives \((4I^3-J^2)/27\). For \(G\) shift \(z\) by \(A/s\). The shift preserves all root differences and the leading coefficient. In the shifted variable \(v=z-A/s\) one obtains \[
 s^2(s^2-r^2)v^4-6r^2D_s v^2+
 \frac{4r^2J_s}{s}v+\frac{3r^2D_s^2}{s^2}.
\] Thus the two invariants for this polynomial are \[
 \begin{aligned}
 I&=36r^2s^2D_s^2,\\
 J&=432r^4\bigl((4r^2-3s^2)D_s^3+(r^2-s^2)J_s^2\bigr).
 \end{aligned}
\] For \(Q\) put \(H_0=4AW-3B^2\) and \(C_0=a^2b^2c^2\). The corresponding invariants are \[
 I=36 C_0 H_0,\qquad J=432 A^2 C_0\bigl(A^4-(a^2+ab+b^2)H_0\bigr).
\] Substitute the first pair and collect the coefficients of \(J_s^4,J_s^2D_s^3,D_s^6\) to get the first factorization. For the second use \[
 \prod_{e\in(a,b,c)}(X-e^2H_0)
   = X\bigl(X-(a^2+ab+b^2)H_0\bigr)^2-C_0H_0^3
\] at \(X=A^4\), where the product counts multiplicities. This identity follows by expansion using \(c=-a-b\). These operations take place over the integers with the displayed denominators inverted. The leading coefficients and the scalar factors in both identities are units under the weight and characteristic restrictions.

\textbf{2d. Consequence for the field extensions.} The rational recovery formulas identify the solution fields with the fields generated by a root of \(G\) and \(Q\), respectively. Both quartics are minimal up to a scalar by the degree-four calculations. Over the local ring of an affine prime divisor outside the indicated factors divide by the constant leading coefficient. The resulting polynomial is monic and its discriminant is a unit. The resultant identity makes the derivative invertible in the quotient, so the quotient is finite étale. Over a strict henselization it splits into four copies of the base. Inertia therefore acts trivially on all four roots and on the splitting field. This argument also applies at the generic point of \(A=0\) for \(Q\). It requires no assertion about the original affine parameters being integral at every target. Inertia on the listed divisors is determined by the folds in Step 1. The exponent of a discriminant factor alone would not identify its cycle type.

In each case \(H\) projects onto the full symmetric group just obtained. It is normal under geometric conjugation and contains a simple transposition. In the last two cases call these the quartic actions.

\pdfbookmark[3]{Step 3. Equal weights.}{arbitrary3}
\par\medskip\noindent\textbf{Step 3. Equal weights.} The following list includes all remaining cases. We record the actions that will be needed even when two descriptions share a branch surface.

\begin{itemize}
\tightlist
\item
  For \((a,a,a)\) the group is \(S_3\) on the parameters and regular on their six orderings. Inertia at \([a]\) is a transposition on the parameters. This follows directly from Newton's identities.
\item
  For \((a,a,-a)\) the ordered degree is two. The nontrivial permutation occurs at \([-s]\), where \(s=a\). Call this a quadratic action.
\item
  For \((a,a,-2a)\) there are two pairs of orderings. The group on them and their letters has order eight. Inertia at \([a]\) exchanges pairs, and at \([2a]\) flips just one pair. The exchange conjugates this flip into the other flip.
\item
  In all other cases \((a,a,c)\) with \(c\ne a\), there are three pairs. Inertia at \([a]\) exchanges two pairs. Inertia at \([2a]\) flips one pair, or two pairs if \(c=2a\).
\end{itemize}

Here an exchange at \([a]\) is the product of two transpositions on the orderings, from joining the singleton to either equal slot. For the degrees, divide by \(a\) and put \(d=c/a\). With normalized target \((A,B,W)\) the singleton parameter \(z\) satisfies \[
 P_d(z)=3(A-dz)(B-dz^2)-(A-dz)^3+2dz^3-2W=0 .
\] The cubic and quadratic coefficients are \(d(d+1)(d+2)\) and \(-3Ad(1+d)\). At \(d=-1\) the linear coefficient is \(3(B-A^2)\). Each root has two orderings, which gives the list. The pair action for three pairs is \(S_3\) by transitivity and the indicated transposition. Its geometric conjugates lie in the image of \(H\).

\par\smallskip\noindent\textbf{The two tests for repeated weights.} Put \(D_d(z)=2(B-dz^2)-(A-dz)^2\). This is the squared difference of the first two parameters. For \(d\ne-1,-2\) the singleton equation has constant nonzero leading coefficient. Its discriminant detects coalescence of singletons, while the resultant with \(D_d\) detects a repeated entry within a pair. Expanding the cubic discriminant and the Sylvester determinant gives \[
 \begin{aligned}
 \operatorname{disc}_z(P_d)&=-108d^2(d+1)\Phi_{d+2,1},\\
 \operatorname{Res}_z(P_d,D_d)&=-2d^2(d+2)\Phi_{d+2,d}.
 \end{aligned}
\] Off these factors the singleton algebra is étale and \(D_d\) is a unit in it. Adjoining its square root is étale as well. At \(d=2\) the second factor is a square up to a constant, in agreement with the two assignments below. At \(d=-2\) one must compute with the actual quadratic, whose discriminant is \(12T_1\). The total-zero calculation for \(Q\) with \(a=b=1\) also applies directly. Here \(u\) distinguishes the two equal slots generically by (7), and the discriminant is a nonzero constant times \(T_1^2T_2\). At \(d=-1\) the singleton is \(z=(A^3-3AB+2W)/(3(B-A^2))\). Substitution gives \(9(B-A^2)^2 D_{-1}(z)=-2\Phi_{1,-1}\). Clearing the square denominator leaves only the indicated split factor.

\par\smallskip\noindent\textbf{Checking the assignments.} At label \([a]\) the singleton of weight \(a\) may be either copy. With \(c\ne-a\) the pair weight \(a+c\) is nonzero and differs from \(a\). These two ordered folds exchange the same two blocks. To see the latter statement, the equal-slot exchange acts freely on those two points and interchanges them. The completed quotient calculation of 4.1d gives one fold on the singleton cover. At label \([2a]\) the repeated slots meet. For \(c\ne2a\) there is a single assignment, fixed under slot exchange, so the ordered fold flips the two orderings in one pair while the quotient is unramified there. For \(c=2a\) there are two assignments with different singleton values. They flip two distinct pairs. The labels coincide only if \(a=0\) or \(c=a\), both excluded here. For \(c=-a\) the first split collapses to a curve and only the flip remains. For \(c=-2a\) the singleton equation is quadratic with leading coefficient \(-6A\) at the normalized generic target. Its exchange and the single flip generate the eight permutations preserving two pairs, since the exchange conjugates the flip to the other pair.

The group preserving three pairs is \(\mathbb F_2^3\rtimes S_3\). It is the direct product of the central simultaneous flip and \(V\rtimes S_3\simeq S_4\), where \(V\) is the plane of even flip vectors. The latter is the affine action on the four points of \(V\), with the permutations of the coordinates giving all six linear automorphisms. We retain the \(S_4\) projection, recording total flip parity separately. The image of \(H\) in this projection is full, since the conjugates of either kind of flip at \([2a]\) span \(V\) after projection. The \(S_4\) sign is the sign on pairs. In the three-pair case we will only need to derange the orderings when the pair permutation is a three-cycle or transposition. The first always succeeds. For a transposition a uniform even flip changes the order within its unique fixed pair with probability \(1/2\), regardless of total flip parity.

In this decomposition subtract the total flip parity times \((1,1,1)\) from the flip vector. The result is in \(V\) and the subtraction commutes with all coordinate permutations. A single flip therefore projects to the vector with ones in the other two positions. Two flips project to their original nonzero even vector. The orbit of either vector under \(S_3\) is the set of three nonzero elements of \(V\), which spans it. The action on the four points of \(V\) is faithful and has order \(4\cdot6=24\). In this action a nonzero translation is a double transposition. A lift of a pair exchange of order two with nontrivial permutation part must be a transposition, since double transpositions are translations. This establishes the entries needed for the next step.

\pdfbookmark[3]{Step 4. Independent permutations.}{arbitrary4}
\par\medskip\noindent\textbf{Step 4. Independent permutations.} We distinguish the image of the joint group from the product of its individual projections. Only certain subgroups can be separated.

\paragraph{The conditional sampling order.}
It is useful to separate four operations. First sample the sign data in the arithmetic coset, including any deterministic shifts. Next condition on the rotations allowed by those data. Then condition on a coset of the subgroup of supported flips and Klein groups. Finally sample within that coset. The following arguments identify the images and kernels that justify these operations. In particular, surjectivity onto each coordinate by itself would not justify the last step.

\par\smallskip\noindent\textbf{4a. Sign information.} For each sign under consideration make a row of a matrix \(M\) over \(\mathbb F_2\). Its columns correspond to all geometric labels in the list, and an entry is one if inertia is odd in that sign. Replacing a generator by any conjugate preserves all its signs. Since \(H\) is generated by these conjugates, its image on the signs is exactly the column span. Every element of the image has the same number of preimages under \(M\). Consequently for independent fair label bits \(x\), the law of \(Mx\) is the geometric sign law and \(Mx+\operatorname{sign}(g)\) is the law on \(Hg\). Two characters agree on \(H\) exactly when their rows agree. Even if \(M\) has a kernel, one can use the independent bits for averaging all functions of the observed signs.

\textbf{4b. Isolating the six-letter actions.} For a distinct-weight six-letter action the three split labels are distinct. To obtain a second tuple with the same labels one can match labels first and then replace a subset of its entries \(e\) by \(s-e\). A single replacement preserving the sum fixes the entry. Two replacements force the sum of those two entries to be \(s\), leaving a zero weight. Three replacements send the sum \(s\) to \(2s\), impossible since here \(s\ne0\). Frame, offset and sum are part of the label. Hence two different such actions have unequal three-element label sets.

Fix one action \(i\). For each other six-letter symmetric action \(j\) there is a label in the support of \(i\) absent from \(j\). Its inertia acts nontrivially on \(i\) even when balanced. The kernel \(K_j\) of projection onto \(j\) therefore projects to a nontrivial normal subgroup of \(S_6\) on \(i\). This subgroup contains \(A_6\) by simplicity of \(A_6\) and triviality of its centralizer in \(S_6\). For the latter assertion, a permutation commuting with all three-cycles preserves each three-element support, and intersections of these supports distinguish individual letters.

Start with \(H\) and replace the current normal subgroup \(N\) successively by \([N,K_j]\). This is contained in \(N\cap K_j\) by normality. Its projection on \(i\) still contains \([A_6,A_6]=A_6\) since a homomorphism carries commutator subgroups onto the commutators of the images. After this process, take successive derived groups at least once and sufficiently often to kill the remaining solvable projections. These lie in \(S_4\times C_2\), the group preserving two pairs, \(S_3\) or \(C_2\). The projection on \(i\) is now exactly \(A_6\). Repeating for each \(i\) supplies the product of independently supported alternating groups. In either parity of \(S_6\) the derangement fraction is at least \(13/36\). In fact inclusion and exclusion give \(265\) derangements, and their signed sum is \(\det(\mathbf J-I)=-5\) for the all-ones matrix \(\mathbf J\). Thus the counts are \(130\) and \(135\) out of \(360\). Averaging over this product can be deferred to the last stage because the bound holds separately on each coset.

Project away those six-letter symmetric factors and keep the notation \(H\). For every retained \(S_4\) use its quotient \(S_3=S_4/V_4\), with \(V_4\) the normal Klein four group. Include also the \(S_3\) of each pure triple. Record the sign supports of these \(S_3\) actions.

\begingroup\normalfont\small\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Source & Sign support & Label with nontrivial inertia in \(V_4\) alone \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Pure & \([s/3]\) & none \\
Three pairs & \([a]\) & \([2a]\) \\
Opposite pair, \(r\ne\pm s/2\) & \([r],[-r]\) & none \\
Opposite pair, \(r=\pm s/2\) & \([-s/2]\) & \([s/2]\) \\
Distinct, total zero & \([a],[b],[c]\) & none \\
\end{longtable}\endgroup

The last column lists a nonidentity double transposition in the \(S_4\) projection. For any fixed support of size two or three there is just one action. Indeed \([r]\) and \([-r]\) determine \(\{r,-r\}\) since replacing both entries by their complements would change their sum by \(2s\), and replacing one while preserving the sum does nothing. In total zero the same replacement argument on the three weights gives only the previously merged negative. For fixed singleton support \([a]\) at most two three-pair descriptions occur, with repeated weights \(a,s-a\). Their last-column labels differ, since equality would give \(2a=s\) or \(s=0\). At the exceptional support \([-s/2]\) these two possible labels are \([-s]\) and \([3s]\), both different from \([s/2]\). At the pure support there is at most one three-pair description in addition to the pure one. All comparisons here take place for \(p>27\).

\textbf{4c. Rotations and character projections.} After the six-letter projections are dropped, write \(H'\) and \(H''\) for the first two derived groups. Map \(H'\) to all the three-letter quotients in the table. Its image \(R\) lies in a product of \(A_3\) groups and projects onto each of them because the corresponding projection of \(H\) is \(S_3\). Identify each \(A_3\) with the additive group of \(\mathbb F_3\). Then \(R\) is a vector subspace stable under conjugation by \(H\). A transposition inverts a three-cycle, so conjugation acts by the corresponding sign on each coordinate.

Let \(E\) be the image of the signs on these coordinates. It is a group of order a power of two, invertible in \(\mathbb F_3\). For a sign character \(\chi\) of \(E\) occurring in the table consider \[
      \Pi_\chi(v)=|E|^{-1}\sum_{e\in E}\chi(e)\,e\cdot v .
\] On a coordinate with character \(\psi\), the multiplier is the average of \(\chi\psi\). This equals one when the characters agree. Otherwise multiplication by an element with \(\chi\psi=-1\) pairs opposite summands. Thus \(\Pi_\chi\) preserves \(R\) and projects onto the coordinates of exactly one support by 4a. Summing these projections decomposes \(R\) into a direct product across different supports. Uniform measure on a coset of \(H'\) therefore gives independent rotations between supports, with uniform marginals within a support. The rotations within one support may be linked.

\textbf{4d. Klein groups at different supports.} The image of \(H''\) on each four-letter projection is \(S_4''=V_4\) and lies in the product of these groups. The other projections vanish because \(S_3''=1\), the two-pair group has central first derived group, and sign coordinates are abelian. Fix a four-letter coordinate. Choose \(r\in H'\) whose rotation there is nontrivial and whose rotations outside its support vanish, using 4c. Choose \(v\in H''\) with nonzero projection there. On the selected coordinate \([v,r]\) acts as \((1-R)v\) in the Klein plane, where \(R\) cycles its three nonzero vectors. This map is invertible since it has no nonzero fixed vector. On every other support \(r\) acts in the abelian Klein group or trivially, so the commutator vanishes there. This isolates the chosen factor when its support is unique.

\textbf{4e. Klein groups at the same support.} If other four-letter coordinates share the support, it is a singleton by the label comparisons. Let \(u\) be inertia at the selected last-column label. This label is distinct from the common sign label and from every competing last-column label of that support. On the selected coordinate it is a nonzero Klein translation. On all competing coordinates of that support it is trivial. Consider \([[u,r],r]\) for the element \(r\) of 4d. On the selected coordinate this is \((1-R)^2u\ne0\). On a different support, \(r\) has trivial rotation, hence lies in the Klein group there. The first commutator belongs to that normal abelian group and the second is trivial. On a pure coordinate \(r\) belongs to \(A_3\) and the same argument applies with \(A_3\) in place of the Klein group. On two-pair coordinates \(r\) is central, and all sign projections vanish on commutators. Conjugation now yields every nonzero translation of the chosen Klein group while preserving all the vanishing projections. The resulting subgroup lies in \(H'\) and fixes the three-letter quotients. Membership in \(H''\) is unnecessary.

\par\smallskip\noindent\textbf{A coincident label.} For example \([2a]=[s/3]\) can put the last-column inertia of a three-pair coordinate on the sign label of a pure one. For nonzero total the equations are \(2a=s/3\) or \(2a=2s/3\). The second gives the pure triple itself. In the first the weights are \((s/6,s/6,2s/3)\) and the rotation support is \([s/6]\ne[s/3]\). The element \(r\) of 4d therefore has trivial rotation on the pure coordinate. Since it belongs to the derived group, it acts there as the identity. The commutator with \(r\) kills this pure projection even when \(u\) acts there by a transposition.

\textbf{4f. Central flips.} A two-pair action is indexed by the directed edge \([a]\to[2a]\) at total zero. Take inertia at the two endpoints. On the indicated action one exchanges pairs and the other flips a single pair. Conjugating that flip by the exchange moves it to the second pair, so the commutator flips both. No other two-pair action uses both endpoints. A reversed edge would give \(4a=\pm a\) in the field, excluded by \(p>27\). Thus on every other such action at least one of the generators is trivial.

It remains to clear the projections of this commutator on three-letter quotients. Only total-zero quartics can have both of these labels in their signs. For each such quotient the two inertia images are transpositions. Conjugation by its three rotations is transitive on the three transpositions. Each of these quartics has a different support. By 4c choose one element of \(H'\) supplying all required rotations together and conjugate the second generator by it before taking the commutator. This preserves both generators on two-pair actions since \(H'\) acts centrally there. Where either three-letter image was trivial it stays trivial. The adjusted commutator thus has trivial three-letter projections everywhere and can have only Klein translations left on the four-letter coordinates. Multiply by their inverses supplied by 4d--e. This gives the required isolated central flip.

\begin{cosetlemma}
Let \(\varphi:L\to Q\) be a homomorphism of finite groups, let \(J\leq\ker\varphi\), and fix a right coset \(Lg\) in an ambient group. For \(xg\mapsto\varphi(x)\), every nonempty fiber contains exactly \([\ker\varphi:J]\) right cosets of \(J\). Under uniform sampling on \(Lg\), conditional on the image, these cosets are equiprobable and the law within each is uniform.
\end{cosetlemma}
\begin{proof}
Choose \(x_0g\) in the fiber. The entire fiber is \((\ker\varphi)x_0g\). If \(\ker\varphi=\bigsqcup_i Jk_i\), then
\[
  (\ker\varphi)x_0g=\bigsqcup_i Jk_ix_0g,
  \qquad |Jk_ix_0g|=|J|.
\]
The probability of a given element conditional on its fiber is therefore
\(1/([\ker\varphi:J]\,|J|)=1/|\ker\varphi|\).
\end{proof}

\par\smallskip\noindent\textbf{4g. Conditional uniformity.} Let \(J\) be the product of the isolated Klein groups and central flips. The preceding constructions give \(J\subset H'\) acting trivially on every rotation quotient and sign. A uniform element of \(Hg\) can be chosen by first choosing an \(H'\)-coset, then its rotation image, then a \(J\)-coset in that fiber, and finally a uniform element of the latter coset. As in 4c, we work here in the image after dropping the six-letter projections. The lemma applies successively to the quotient by \(H'\) and to the rotation map on \(H'\), whose kernel contains \(J\). This order ensures that the adjustments just proved are still available after conditioning. It does not impose independence on the signs.

\pdfbookmark[3]{Step 5. Nonzero totals.}{arbitrary5}
\par\medskip\noindent\textbf{Step 5. Nonzero totals.} We describe the order of averaging. First choose the coset of \(H'\), then the rotations just described, and finally the independent Klein groups and central flips. Any unobserved coordinates can be averaged out. A quartic action with odd sign has a transposition in the quotient \(S_3\) and succeeds with probability \(1/2\) under the Klein group, since two of its four lifts are four-cycles. With even sign it needs the identity rotation and then succeeds on three of the four lifts, giving \(1/4\) when the rotation is freely averaged. These statements apply to the natural quartic action.

\textbf{5a. Forced signs.} At a fixed nonzero \(s\) and offset there is only one possible quadratic description, namely \((s,s,-s)\), and only one possible exceptional opposite-pair description, \((s/2,-s/2,s)\). Require odd sign on each quadratic. Its support is \([-s]\). Whenever the exceptional quartic shares its singleton rotation support with \(t\ge1\) three-pair actions, also require odd sign on this quartic. This uses the distinct label \([-s/2]\). By 4a these constraints cost \(1/2\) each, even with the constant shifts of the arithmetic coset. The quadratic is now a derangement and the exceptional quartic omits with conditional probability \(1/2\).

\textbf{5b. Linked rotations.} For the \(t\) three-pair actions in that group, let \(j\) have even pair permutation. A sufficient condition for each even one is a nonidentity rotation. Each forbidden identity has probability \(1/3\) by 4c even when these rotations are linked. The union bound gives at least \(1-j/3\) for avoiding them all. For \(j=0,1,2\) the bounds \(1,2/3,1/3\) dominate \(1,1/2,1/4\). The \(t-j\) odd ones have a fixed pair each, flipped with independent conditional probability \(1/2\) by 4d--g. Their costs multiply even after imposing the rotation conditions. Including the probability of the forced quartic sign, the group gives at least \(2^{-t-2}\ge3^{-t-1}\) since \(t\ge1\).

\textbf{5c. The remaining supports.} A singleton group of pure or three-pair actions contains at most two. For the even signs use the same nonidentity condition and for odd signs use the flip test on the three-pair actions. Pure actions with odd sign automatically avoid the identity. These groups give at least \(2^{-t}\) for \(t\) actions regardless of the sign vector. Each remaining opposite-pair quartic has a uniform sign marginal after the forcing in 5a. A remaining singleton uses an unforced bit. For a two-label support to be fully forced, both \(r\) and \(-r\) would have to belong to \(\{-s,2s,-s/2,3s/2\}\), which contains no opposite pair for \(p>27\). Its sign is therefore a fixed shift of a sum containing a free fair bit.

Conditional on the signs, the rotations on these remaining quartic supports are separate from all other supports. For \(h_0\) of these quartics write \(p_i\) for \(1/2\) on odd sign and \(1/4\) on even sign. Jensen's inequality gives \[
 \mathbb E\prod_i p_i\ \ge\ \exp\Big(\sum_i\mathbb E\log p_i\Big)
          =(1/8)^{h_0/2}\ge 3^{-h_0}.
\] This uses only the fair marginals. All other group bounds hold uniformly under this conditioning. Restoring the six-letter actions using 4b costs a factor of at least \(13/36\) for each. This completes the nonzero-total estimate.

\pdfbookmark[3]{Step 6. Zero totals.}{arbitrary6}
\par\medskip\noindent\textbf{Step 6. Zero totals.} The label signs here are disjoint from those in Step 5. We spell out their arithmetic shifts, since conditioning on all pair exchanges without checking those shifts could force many quartics into the less favorable parity.

For fixed frame and offset put \[
 T_e=A(A^3-4e^2 C),\qquad \sigma_e=\text{sign on }\sqrt{3T_e},
 \qquad \epsilon=\chi_q(-1).
\] The sign is the multiplier of the indicated radical, with \(+1\) meaning fixed. The element acts on an extension of the generic field if necessary. For the two-pair action \((a,a,-2a)\) put \(u=U+A/(2a)\) in (7). The equation becomes \[
 48a^4 U^4-24A^2 a^2 U^2-T_{2a}=0.
\] The discriminant in \(U^2\) is \(768a^4 T_a\) and the product of the roots in \(U^2\) is \(-T_{2a}/(48a^4)\). Thus the sign on the two pairs is \(\sigma_a\), and the total parity of the flips is \(\epsilon\sigma_{2a}\). The two characters can be read from the action, even if the neighboring description is absent. For the three distinct weights \(a,b,c=-a-b\), the discriminant in \(u\) of the right side of (7) minus \(C\) is \[
       -\frac{27a^4(a+b)^4}{16 A^6 b^8}\,T_aT_bT_c.
\] \textbf{6a. Arithmetic shifts.} In the displayed discriminant the class of the prefactor is \(-27\) modulo squares and the product of the three radicals squared is \(27T_aT_bT_c\). Their quotient therefore has class \(-1\), which gives quartic sign \(\epsilon\sigma_a\sigma_b\sigma_c\). For the two-pair description \(768=3\cdot16^2\) and \(-1/48=-3/12^2\) give the two claimed characters. At the generic point of \(C=A^3/(4e^2)\) one has \(A\ne0\). The coefficient of \(C\) in \(T_e\) is a unit there and \(T_{e'}\) is nonzero there for \(e'\ne\pm e\). In the original coordinates \(T_e=A^4-4e^2AW+3e^2B^2\) has no extra divisor at \(A=0\), and its zero surface is the closure of that same graph. It is irreducible by primitivity as a linear polynomial in \(W\). Step 1 separates these divisors across frames and offsets.

Extend a representative of \(Hg\) to the field containing all indicated radicals and the algebraic closure of the constants, acting by \(q\)-power on constants. Over the geometric base a lift of inertia at one radical's label changes its sign and fixes every other radical with a different divisor. This follows by the simple zero and the strict henselian unit test of 3.2h. The observable products have the same values for all lifts of a given group element. Taking independent fair bits and forming these products gives the uniform sign law by 4a. The signs of the initial lift can be absorbed into the fair signs. The constants \(\epsilon\) in the relations remain.

\textbf{6b. The graph and the square case.} At fixed frame and offset draw an edge \([a]\to[2a]\) for each two-pair action. The vertex is the class modulo negation. Doubling is bijective, so every in-degree and out-degree is at most one and the components containing an edge are paths or cycles. A cycle of length \(j\le3\) requires \(2^j=\pm1\) in the field, impossible for \(p>27\). The same reasoning works over extensions because these equalities involve prime-field constants. Take the disjoint union over families. Call incident vertices active. Let \(k\) count the edges and \(h\) the total-zero quartics of distinct weights.

If \(\epsilon=1\), force all \(k\) distinct sources to have negative sign. This costs \(2^{-k}\) and exchanges all pairs. Any quartic with three forced signs has odd sign. Every other quartic contains a free bit occurring once and has a fair sign marginal. The independent rotations and Klein groups from Step 4 allow the calculation of 5c, giving a factor at least \(1/3\) per quartic and hence the claimed bound.

The remaining calculation uses two probability laws on the same signs. Let $P$ denote the fair law on signs and let $L$ denote the auxiliary law constructed below. For a nonnegative success function $f$, a pointwise bound $L(x)\le 2^bP(x)$ implies
\[
 \mathbb E_{P} f\ \ge\ 2^{-b}\mathbb E_{L} f .
\]
This follows by multiplying at each sign vector and summing. In the next three steps we specify the auxiliary law, bound the local costs under that law, and pay for changing the law. The original Frobenius signs are still counted with $P$.

\par\smallskip\noindent\textbf{6c. The nonsquare case.} Suppose \(\epsilon=-1\). For an edge with signs \((x,y)\) at source and target, the conditional success probabilities for \((--),(-+),(+-),(++)\) are \(1,1,1/2,0\). A negative source exchanges the pairs. A positive source fixes both pairs and requires both flips, which is impossible at odd parity. At even parity the independent central flip interchanges the patterns of no flips and both flips.

Leave inactive signs independent and fair. On each path choose independent fair bits at the vertices and one extra bit just past its end. On each cycle do this cyclically without an extra bit. Use independent choices for different components. Give a vertex sign \(+\) precisely when its bit and the next are \(1,0\). This has probability \(1/4\). Adjacent pluses are impossible because the shared bit would have to be both zero and one. Pairwise nonadjacent vertices depend on disjoint sets of bits, so their signs are jointly independent.

\textbf{6d. Checking all three-vertex configurations.} The quartic sign is odd exactly when an odd number of the three vertex signs are positive, since \(\epsilon=-1\). An inactive vertex gives probability \(1/2\) by conditioning on the others. With all three active, the following cases exhaust the possibilities because there is no triangle.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For no adjacencies, independence gives \(3(1/4)(3/4)^2+(1/4)^3=7/16\).
\item
  For one adjacency the adjacent pair contains precisely one plus with probability \(1/2\), and the isolated vertex uses disjoint bits. Thus the probability is \(1/2\).
\item
  For two adjacencies the endpoints are independent. The number of plus signs has expectation \(3/4\) and can equal two only if both endpoints are positive, an event of probability \(1/16\). Its probability of being odd is \(3/4-2/16=5/8\).
\end{enumerate}

Let \(P\) be the fair law on the signs and \(L\) the law just constructed, with the same independent fair signs at inactive vertices. We claim that for every sign pattern \(x\), \[
                         P(x)\ge 2^{-k}L(x).
\] \textbf{6e. Pointwise comparison of the two laws.} Consider a path with \(j\ge1\) edges. Its first two signs use three independent bits. The events \(+-\) and \(-+\) have probability \(1/4\) each, \(++\) has probability zero, and the remaining event \(--\) has probability \(1/2\). Any specified pattern on the path is contained in the event prescribing those first two signs. Its probability under \(L\) is therefore at most \(1/2\). Its fair mass is \(2^{-(j+1)}\), which is at least \(2^{-j}\) times its mass under \(L\). A cycle with \(j\) edges has \(j\) vertices, so its fair mass is \(2^{-j}\) and its mass under \(L\) is at most one. Inactive vertices have the same law under both measures. Multiplication over the independent components proves the comparison, including the empty graph.

\textbf{6f. The finite average.} For fixed signs let \(f(x)\) be the probability of simultaneous omission on these edges and quartics. Each distinct-weight quartic has a unique rotation support. By 4c--g, conditional on the signs its averaged factor is \(1/2\) for odd and \(1/4\) for even sign. The edge factors are given in 6c. All these factors multiply. This conclusion holds also if one first conditions on the finer \(H'\)-coset since the resulting formula uses only the displayed signs. Under \(L\) no edge has two pluses, hence \(f\) is positive on its support. A positive source has probability \(1/4\) and costs one bit, so the expected loss \(-\log_2 f\) from the edges is \(k/4\). Each quartic costs at most \(1(7/16)+2(9/16)=25/16\) in expectation. No independence between the events in 6d is needed to add their expectations. First multiply the pointwise comparison by \(f(x)\ge0\) and sum. Then apply Jensen's inequality to the convex exponential under \(L\) alone. This gives \[
 \begin{aligned}
  \mathbb E_P f &\ge 2^{-k}\mathbb E_L f\\
     &\ge 2^{-k+\mathbb E_L\log_2 f}\\
     &\ge 2^{-5k/4-25h/16}\ge 3^{-k-h}.
 \end{aligned}
\] The last inequality follows from \(5/4<25/16\) and \(2^{25}<3^{16}\).

\pdfbookmark[3]{Step 7. Reassembly.}{arbitrary7}
\par\medskip\noindent\textbf{Step 7. Reassembly.} The estimates used independent label bits on disjoint supports, independent rotations between different supports and the independently supported subgroups of Step 4. They hold in every \(Hg\), as claimed. Descriptions using at least two frames retain the separate transpositions constructed in the two-frame and three-frame parts of Theorem 6.3. Those parts use neither scale-set condition. They occupy three different frame-index pairs, so no one-frame description competes. Apply Lemma 5.1 and Jensen to the multiple-frame descriptions alone to get probability at least \(3^{-(m-l)}\) for their joint omission, taking the quotient there when indicated. Their outcome is constant on each \(Hg\). Averaging the one-frame bound on those cosets gives \(3^{-m}\), with duplicates restored if necessary. Section 7 gives (1), and the counting arguments of Corollary 1.1 and Section 8 apply verbatim. \qed

\par\smallskip\noindent\textbf{Range for one frame.} When every description uses only one frame, even if different descriptions use different frames, the range in (1) can be increased to \(m\le (120\log 6)^{-1}\log q\). This sufficient range admits a positive integer \(m\) only for \(q\ge 6^{120}\approx 2.39\times10^{93}\). This threshold comes from the uniform degree estimate and gives no lower bound on the field size at which a particular list obeys the omission estimate.

In Section 7 use scalar parameters for each labeled solution. Its three moment equations have degrees one, two and three after an invertible change in the target specific to that description. The degree of the common labeling component is at most \(6^{6m}\) by successive hypersurface sections, since at most six solutions occur per description. Use these same parameters in the deletion argument, with the Vandermonde determinant in place of the smoothness test. The twist is still linear on the lists. Now \(6^{6m}\le q^{1/20}\) as required there.

\section{A uniform passage to the finite field}\label{a-uniform-passage-to-the-finite-field}

We give details of the dependence on the list length. Mere existence of a derangement in a compositum for each fixed list would not by itself give (1) for logarithmically growing lists. All auxiliary varieties below use the \textbf{ordered} sums before the permutation quotients.

Let \(N=D^3\) and \(n_i\le N\) be the geometric degrees, after removing duplicates. Write \(m\) for the reduced list length in the proof. At the generic target, order all \(n_i\) geometric solutions for each \(i\) at once. The finite étale scheme of such orderings has geometric components indexed by the orbits of the geometric group on the choices of orderings. Take the orbit of one labeling and its closure \(W\) over \(k\) in the affine space of a target and all the lists of solution coordinates. It is geometrically integral of dimension three.

\textbf{7a. The field of a complete ordering.} Let \(K_0=\mathbb F_q(y_1,y_2,y_3)\) and let \(L_0/K_0\) be the joint splitting field of all ordered solution coordinates. The algebraic constants in \(L_0\) form a finite extension \(k_0\) of \(\mathbb F_q\). Finite extensions of \(k_0\) are Galois and intersect \(L_0\) in \(k_0\), so \(L_0\) and \(k\) are linearly disjoint over \(k_0\). After extending constants the splitting field is \(L_0 k\) over \(k(y_1,y_2,y_3)\). Its group is the kernel \(G_0\) of restriction to the constants. Restriction onto \(\operatorname{Gal}(k_0/\mathbb F_q)\) is surjective by normality. Fixing one complete ordering fixes all solution coordinates and hence the entire splitting field. The orbit of the ordering thus has size \(|G_0|\). This is the generic degree of \(W\) over the geometric target, even when the individual splitting fields intersect.

\par\smallskip\noindent\textbf{Degree bound.} For each \(i\) impose membership of the \(n_i\) triples in the product of its three curves, and equality of each sum to the common target. These are products followed by a linear section. The conditions that the entries of a list be distinct are open. Consequently \(W\) is a component of this linear section since over the generic target it is a component of the locus of distinct labelings and no larger component can contain it. In particular \[
                \deg W\le D^{3\sum_i n_i}\le D^{3Nm}.
\] The product degree calculation is the one in 3.2a. At each linear cut keep any component already contained in the hyperplane. All others contribute total degree at most their previous degree by Bézout on their projective closures. Removing components or passing to reduced supports cannot increase this sum. To check maximality of \(W\), a component containing it must dominate the target. Over the generic target the incidence has only finitely many points even when repetitions are allowed, so a dominating component has dimension three. It cannot strictly contain \(W\) of the same dimension.

\textbf{7b. Descent with a fixed permutation convention.} Let \(x\) be the generic coordinate column for the chosen ordering. For \(\sigma\in\mathcal F\) define \(P_\sigma\) by \(\sigma(x)=P_\sigma x\), fixing the target coordinates. By 7a the action of \(\sigma\) on \(L_0\) and \(q\)-power Frobenius \(F\) on \(k\) extend jointly to \(L_0 k\). Apply this automorphism to any polynomial relation on \(x\) over \(k\). Its coefficients become their \(q\)th powers and its variables are evaluated at \(P_\sigma x\). Applying the inverse gives the reverse inclusion of ideals. Consequently \(F(W)=P_\sigma W\) for coefficient Frobenius. No inverse permutation convention is needed below.

Write \(P=P_\sigma\). On each cycle of length \(b\) construct a matrix with rows the successive \(q\)-power conjugates of an \(\mathbb F_q\)-basis of \(\mathbb F_{q^b}\) written as a row, placing the rows so that \(F(L)=PL\). A linear dependence between the rows would give a nonzero polynomial \(\sum_{j=0}^{b-1}c_j X^{q^j}\) vanishing on the basis. Its roots form an \(\mathbb F_q\)-vector space, so its degree at most \(q^{b-1}\) would allow fewer roots than the \(q^b\) required. Taking these blocks and the identity on the target gives an invertible matrix. Then \[
          F(L^{-1}W)=(PL)^{-1}PW=L^{-1}W.
\] For explicit descent, intersect its defining ideal with the space of polynomials of degree at most \(d\). Each such finite-dimensional subspace is Frobenius stable. The unique reduced row-echelon basis in a fixed monomial order is Frobenius fixed and hence defined over \(\mathbb F_q\). Taking \(d\) large enough to contain generators gives equations over \(\mathbb F_q\). Thus the twist \(W'=L^{-1}W\) is geometrically integral of the same degree. For a geometric point \(y\), the condition \(F(y)=y\) is equivalent to \(F(Ly)=P Ly\). On a complete list with distinct entries a rational solution corresponds to a fixed entry.

\textbf{7c. Excluding extra solutions.} A target admitting \(n_i+1\) distinct geometric solutions might have rational solutions missing from a labeling. Impose the equations for \(n_i+1\) triples, all with this target, on the original curves. Retain only tuples with distinct entries and take the reduced closure. Deleting diagonals in this order retains only components meeting the open distinct locus. No such component dominates, by the definition of \(n_i\). The degree bound in 7a is at most \(D^{3(N+1)}\) for this construction on one description.

To see that projection does not enlarge the degree bound, consider one component of dimension \(a\) and image closure of dimension \(b\). A general section of the image by \(b\) affine hyperplanes consists of \(\deg(\text{image closure})\) distinct points in the dense open of actual images with fibers of dimension \(a-b\). This uses generic linear sections of a reduced variety over \(k\) and the fiber dimension theorem. Pull those hyperplanes back and add \(a-b\) general hyperplanes in the source. Each of the finitely many fibers contributes at least one isolated point by its projective degree and avoidance of its boundary. Bézout bounds their total by the degree of the component. For an image of dimension \(b<3\), project generally again to \(b+1\) coordinates. Its closure is a hypersurface there and its equation pulls back to a nonzero equation on the target. Multiply such equations across components. If the exceptional set is empty use the constant one.

Use the same extra-solution equations for all twists and pull them back from the target. In addition require the entries of each labeled list to be pairwise distinct. Both tests are invariant under reordering. For a degree bound alone, choose for each pair of entries one coordinate difference nonzero at the generic labeling, and pull it back by \(L\). A coincidence forces that difference to vanish. Its vanishing by itself does not cause rejection. This distinction keeps the actual deletion invariant under reordering. The deleted locus lies in the zero set on \(W'\) of the product of the chosen differences and the target equations. This product has degree \(O_D(m)\) and is nonzero at the generic point. Its zero set has dimension at most two and degree \(O_D(m)\deg W'\). An affine variety of dimension at most two and degree \(\delta\) has at most \(\delta q^2\) rational points, even for equations over \(k\). This follows componentwise by induction slicing a nonconstant coordinate by its \(q\) possible values, with the zero-dimensional case immediate.

\textbf{7d. Excluding nonsmooth and nonétale labelings.} On a dense open of a curve select two polynomial equations of degree at most \(D\) whose gradients are independent. For existence, first choose a general affine projection in a direction different from the generic tangent. Its image closure is an integral plane curve of degree at most \(D\) by the preceding projection bound. Its defining gradient is nonzero generically because \(k\) is perfect and the equation is reduced. Pullback of the tangent line gives the plane spanned by the source tangent and the projection direction. A second general direction avoids this plane at the generic point, so the two pulled-back gradients are independent there. The choices can be taken over \(k\), which is infinite.

At any point where these two gradients stay independent the tangent space to the actual curve has dimension at most one, since both equations vanish on it. Local dimension is one at a closed point of an integral curve, so the point is smooth and the cross product of the gradients generates the tangent line. This justifies using the two equations even if they also cut out other curves elsewhere.

For each description choose the same two equations per slot throughout its list and across all twists, in the original coordinates. For each solution take the determinant of its three cross products. This polynomial has degree at most \(6(D-1)\) and is generically nonzero by 3.2a. Require it to be nonzero on every entry. This excludes singular source points and makes each surviving differential invertible. All choices are made before substitution of the twist matrix. Its linear substitution preserves the degree bound. The product bounding the deletion has at most \(m\) extra-solution factors, \(m\binom N2\) coordinate differences and \(mN\) determinants. Each factor is nonzero on the generic labeling. The dimension and slicing estimate of 7c therefore still applies.

\textbf{7e. A bound at one geometric target.} Fix a surviving labeling and the target point \(y_0\). Each of its ordered solutions gives an étale sum map there by 7d. The fiber product is consequently étale at the labeling. Its local ring is regular and has only one component. That component is \(W\) for any labeling counted from a twist after undoing the linear change. Put \(R=\widehat{\mathcal O}_{\mathbb A^3_k,y_0}=k[[u_1,u_2,u_3]]\). The formal lifting property of an étale map gives a unique compatible lift of that point to every \(R/\mathfrak m^j\), starting with the residue point. Passing to the limit gives an \(R\)-point since polynomial equations hold in every quotient and \(R\) is complete and separated. This lift lies on \(W\) because near the given point there is just one component and the local scheme is reduced.

The map from the target polynomial ring into \(R\) given by Taylor coordinates is injective. Hence passing to \(\operatorname{Frac}(R)\) takes these sections into the generic fiber after field extension. Two sections agreeing there agree in \(R\) by injectivity and have the same reduction. There are at most \(|G_0|\) distinct sections by 7a. This is a bound on the union of the surviving labelings on \(W\) at this target.

\textbf{7f. Exact multiplicity across all twists.} Write \(T\) for the set of rational targets having a surviving geometric labeling on \(W\). Fix such a target and one such labeling \(x\).

\par\smallskip\noindent\textbf{First, count its orderings on the component.} Each \(h\in G_0\) fixes the coefficients over \(k\), so the relations argument of 7b gives \(P_hW=W\). The points \(P_hx\) all survive by the invariant tests of 7c--d.~They are distinct because the entries in each list are distinct and the joint action on the lists is faithful. There are \(|G_0|\) such points. By 7e these exhaust the surviving labelings on this component over this target.

\par\smallskip\noindent\textbf{Next, assign each ordering to a twist.} Fix \(\sigma_0\in\mathcal F\). Since \(F(W)=P_{\sigma_0}W\), the point \(P_{\sigma_0}^{-1}F(x)\) belongs to \(W\). The target is rational and all solutions on each list are present by 7c. Thus Frobenius only reorders the list. The new point passes the same tests even when their coefficients lie in \(k\), because every original entry occurs again. By the preceding paragraph \(P_{\sigma_0}^{-1}F(x)=P_hx\) for some \(h\in G_0\). The matrices \(P_{\sigma_0}P_h\) run through the matrices of \(\mathcal F\) since \(G_0\) is normal. Thus \(F(x)=P_\sigma x\) for some \(\sigma\in\mathcal F\). Distinctness and faithfulness give uniqueness of \(\sigma\). The matrix in 7b now gives exactly one rational point \(L_\sigma^{-1}x\) on that twist. Conversely every surviving rational point of a twist arises this way.

\par\smallskip\noindent\textbf{Finally, separate omitted targets.} Let \(N_\sigma\) count surviving rational points on the twist for \(\sigma\), let \(\mathcal D\subset\mathcal F\) denote simultaneous derangements and let \(U\) be the set of omitted rational targets. A fixed entry is equivalent to a rational ordered solution on the original curves. There is no need to lift a rational singular point to a rational point of the normalization. We have proved \[
 \begin{aligned}
  \sum_{\sigma\in\mathcal D}N_\sigma
       &= |G_0|\,|T\cap U|\le |G_0|\,|U|,\\
  \sum_{\sigma\in\mathcal F\setminus\mathcal D}N_\sigma
       &= |G_0|\,|T\setminus U|\le |G_0|\,(q^3-|U|).
 \end{aligned}
\] The equalities concern \(T\). A target lost in the deletion need not contribute at all. The upper bounds alone suffice in the estimate below.

\par\smallskip\noindent\textbf{Count.} Put \(\delta=\deg W'\). The bound of Cafure and Matera \cite[Theorem 7.1]{CM} for absolutely irreducible affine threefolds gives, for \(q>8\delta^2\), \[
 \big|\#W'(\mathbb F_q)-q^3\big|
 \le (\delta-1)(\delta-2)q^{5/2}+5\delta^{13/3}q^2 .
\] For a linear space the count is exact. To see the dependence on the length, the characteristic-free point estimate uses dimension three, absolute irreducibility and the degree of the affine embedding. These hypotheses hold for each twist by 7a--b. Its condition \(q>2(3+1)\delta^2\) does not depend on the number of ambient coordinates. Deletion removes at most \(O_D(m)\delta q^2\) rational points from any one twist, by 7c--d.

\par\smallskip\noindent\textbf{Uniform estimate.} Write \(c_D=(60N\log D)^{-1}\). For \(m\le c_D\log q\) we have \(\delta\le q^{1/20}\), so the displayed field-size condition holds for all sufficiently large \(q\). After division by \(q^3\) the two errors are at most \(q^{-2/5}\) and \(5q^{-47/60}\), and deletion costs \(O_D(mq^{-19/20})\). Thus every twist contributes at least \((1-\epsilon)q^3\) surviving points with \(\epsilon=O_D(q^{-2/5})\), the same bound for all twists. Sum first over the \(\rho|G_0|\) simultaneous derangements, then separately over their complement. Divide each sum by the multiplicity bound \(|G_0|\). For the omitted fraction \(\eta\) this gives \[
             (1-\epsilon)\rho\le\eta\le\rho+\epsilon(1-\rho).
                    \tag{3}
\] In particular (1) follows from Proposition 5.2, also after reintroducing duplicates. The error on the lower side is relative. The number of twists does not multiply this error. \qed

\par\smallskip\noindent\textbf{Fixed list length.} When \(m\) is fixed, the same argument gives \(\delta=O_{D,m}(1)\), so the relative error per twist is \(O_{D,m}(q^{-1/2})\). The two inequalities yield \(|U|=\rho q^3+O_{D,m}(q^{5/2})\). Alternatively, on a common dense open where all original ordered maps are finite étale, one can take their disjoint union. Such an open exists by generic separability, after shrinking the target to make the finitely many algebra generators integral and then removing the image of the nonétale locus under the finite map. The base is an open in affine three-space and hence geometrically integral. Apply \cite[Theorem 3]{E} to the conjugacy classes in the Frobenius coset acting without a fixed point on any list. For bounded complexity the complement of the open contributes \(O(q^2)\) and Chebotarev gives the same main term. The degree calculation above supplies the dependence on list length used here.

\subsection{Attaining the omission bound}\label{attaining-the-omission-bound}

Let \[
 X(x)=(x,x^2,x^3+x),\qquad Y(y)=-(y,y^2,y^3),\qquad
 Z(z)=(z,z^2,z^3+z^2).
\] The tangent conics are distinct, as is seen by writing their third coordinates in the chart with first coordinate one as \(3t^2+1,3t^2,3t^2+2t\) with second coordinate \(2t\). For an output \((a,b,w)\) put \(h=(a^2-b)/2\) and \(t=z-a\). On \(h\ne0\) the first two equations force \[
       x=a+h/t,\qquad y=a+t+h/t,\qquad z=a+t.
\] Substitution gives \[
       w=t^2+(2a-3h)t+a^3+a^2+a-6ah+h(1-3h)/t .
\] This has degree three on the generic line in \(w\). Take \(m\) distinct translates of this sum. Each ordered geometric action is transitive of degree three. Proposition 4.1 supplies a transposition supported only on that action. Its conjugates generate \(S_3\) there. Thus the joint geometric and arithmetic groups are both \(S_3^m\), and \(\rho=3^{-m}\). Equation (3) gives \(\eta=3^{-m}+O_D(q^{-2/5})\), asymptotic to \(3^{-m}\) throughout the stated range since \(c_D\log 3<2/5\). This proves optimality for lists of sums. It does not assert that every triple arising from one union can simultaneously realize the example.

\subsection{Sharpness of the orders for the class}\label{sharpness-of-the-orders-for-the-class}

For the standard moment curve \(X\), the orders below also follow from the signed-translate result \cite[Theorem 1]{D}. Here is a deduction within this paper. For a single sum the rational image of \(3X\) has size \(\binom{q+2}{3}\) by Newton's identities. With \(u\) independent uniform shifts its expected number of omissions is at most \(q^3(5/6)^u\), less than one for \(u>3\log q/\log(6/5)\).

For the number of input curves apply the upper half of \hyperlink{hitres40}{Theorem 13.2} with \(D=r=3\). Its proof in Sections 13.3--13.4 uses the point count at the start of Section 7, independently of this subsection. The tangent vectors \((1,2t,3t^2)\) span by the Vandermonde determinant, and \(p>27\) as required. Thus \(O((\log q)^{1/3})\) translates of \(X\) suffice. Every element has at most six representations from \(X\), so \(E_3(X)\le6q^3\). The union inequality in Section 12 gives energy \(O(q^3(\log q)^2)\). These translates have a common direction conic and satisfy \hyperlink{hitres1}{Theorem 1}. \hyperlink{hitres2}{Corollary 1.1} supplies the matching lower bounds.

\subsection{Many sums with a common cubic}\label{many-sums-with-a-common-cubic}

This example explains the exception in \hyperlink{hitres11}{Proposition 4.1}. The sums share an obstruction from irreducible cubics, although their full omitted sets can differ. The following exact calculation requires only characteristic greater than three. Write \[
 X(t)=(t,t^2,t^3),\quad Y_\lambda(t)=(t,t^2,t^3+\lambda t),\quad
 S_\lambda=X+Y_\lambda+Y_\lambda+(0,2\lambda/3,0).
\] Here the curves in a sum denote their rational point sets, and \(S_0=3X\).

\pdfbookmark[2]{Proposition 7.3}{res19}\hypertarget{hitres19}{}
\begin{statement242}

Let \(\Lambda\subset\mathbb F_q\) contain zero, \(k=|\Lambda|\), and let \(\chi\) be the quadratic character, with \(\chi(0)=0\). Define \[
 H_\Lambda=\#\{d\in\mathbb F_q:\ \chi(d-4\lambda/3)=-1
                         \text{ for every }\lambda\in\Lambda\}.
\] Then \[
  \#\left(\mathbb F_q^3\setminus\bigcup_{\lambda\in\Lambda}S_\lambda\right)
       =\frac{q^3-q}{3}+q^2 H_\Lambda,\qquad
 \left|H_\Lambda-q2^{-k}\right|\le (k-1)\sqrt q+k.
 \tag{4}
\] Thus even all \(q\) sums miss exactly \((q^3-q)/3\) points. The least number of these sums including \(S_0\) needed to reach this minimum lies between \((1/2-o(1))\log_2 q\) and \(\lceil\log_2 q\rceil+1\).

\end{statement242}

\noindent\emph{Proof.} Associate to \((a,b,w)\) the monic polynomial \[
 F(T)=T^3-aT^2+eT-(w-a^3+3ae)/3,\qquad e=(a^2-b)/2 .
\] This is a bijection onto monic cubics. If the target is generated by the parameters \(x,y,z\) in \(S_\lambda\), substitution gives \[
            F(T)=(T-x)\big((T-y)(T-z)-\lambda/3\big).
\] Conversely if \(x\) is a rational root, put \(Q=F/(T-x)\). We need exactly that \(Q+\lambda/3\) split over the field, allowing a double root. This is equivalent to \(\operatorname{disc} Q-4\lambda/3\) being a square, including zero.

The irreducible cubics all escape. There are \((q^3-q)/3\) by counting elements of degree three in the cubic extension. Split cubics are covered by \(S_0\). The remaining cubics have a unique linear factor and an irreducible quadratic. For each nonsquare discriminant there are \(q\) monic quadratics, one per linear coefficient, and \(q\) choices of the root. This proves the identity in (4).

Expand \(2^{-k}\prod_{\lambda\in\Lambda}(1-\chi(d-4\lambda/3))\) and sum over \(d\). At the \(k\) shifts we may incur total error at most \(k\). Every nonempty subset contributes a character sum of a squarefree polynomial, bounded by its degree minus one times \(\sqrt q\) by the Weil bound \cite[Theorem 5.41]{LN}. Averaging gives the estimate. In particular \(H_\Lambda>0\) for \(k\le(1/2-\varepsilon)\log_2 q\) and all sufficiently large \(q\) for fixed \(\varepsilon>0\). For the upper bound keep zero and sample \(\lceil\log_2 q\rceil\) independent uniform shifts. Each of the \((q-1)/2\) nonsquares survives each test with probability \((q-1)/(2q)\). The expected survivor count is below one. Remove repeated shifts. \qed

\par\smallskip\noindent\textbf{Comparison with the coset argument.} For \(r\) distinct nonzero shifts in the range \(r+1\le c_3\log q\), the mixed sums alone have omitted fraction \[
          \frac13+\frac{1}{2^{r+1}}+\frac{1}{6\cdot 8^r}
                 +O(q^{-2/5}).
\] Indeed include \(S_0\) in the joint action. The factorization identifies the three blocks of every mixed sum with the same roots of \(F\). The three-letter action is \(S_3\) by the pure moment map. Each mixed action has a separate transposition inside a pair by Proposition 4.1. Conjugation supplies independent flips of all pairs across the \(r\) actions. Conditional on \(j\) fixed roots the probability of no ordered solution in any mixed fiber is therefore \(2^{-rj}\). The values \(j=0,1,3\) have probabilities \(1/3,1/2,1/6\). Use the twist count of Section 7 with the event restricted to the mixed actions. Including \(S_0\) discards the last term, as (4) confirms independently.

For example, with \(\Lambda=\{0,1,2,3,4\}\) the exact omitted counts at \(q=31,61,101,211\) are respectively \(9{,}920\), \(83{,}082\), \(404{,}606\) and \(3{,}487{,}408\). The family consists of specified sums with specific offsets. Taking every cross-sum of a union would be a different operation.

\subsection{Omission factors for two dilations in one frame}\label{omission-factors-for-two-dilations-in-one-frame}

For the two-scale case of \hyperlink{hitres17}{Theorem 6.3} there is a more precise formula. Let \(X(t)=(t,t^2,t^3)\) and fix \(c\in\mathbb F_q^\times\) with \(c\ne1\). Take translates of any of the four sums \[
        3X,\qquad 3(cX),\qquad X+X+cX,\qquad cX+cX+X .
\] Here \(3X\) denotes a threefold sum and \(cX\) a scalar image. Equivalently we may apply a common invertible affine map to the input curve before taking its dilations and translates. After the linear change of target coordinates this only changes the offsets.

\pdfbookmark[2]{Theorem 7.4}{res20}\hypertarget{hitres20}{}
\begin{statement250}

Assume \(p>27\). Count each type and offset only once, and let \(r_0,r_1,r_2,r_3\) be the numbers of the four types in the displayed order. For \(m=\sum r_i\) define \[
 \mu(d)=
 \begin{cases}
  1/2 & d=-1,\\
  5/8 & d=-2,\\
  7/12 & d=2,\quad -2\text{ square in }\mathbb F_q,\\
  5/8 & d=2,\quad -2\text{ nonsquare in }\mathbb F_q,\\
  29/48 & \text{otherwise}.
 \end{cases}
\] The simultaneous derangement fraction for the ordered fibers is \[
       \rho=(5/6)^{r_0+r_1}\mu(c)^{r_2}\mu(c^{-1})^{r_3}.
\] The omitted fraction is \(\rho+O(q^{-2/5})\) in the range \(m\le c_3\log q\). For fixed \(m\) it is \(\rho+O_m(q^{-1/2})\) as \(q\) tends to infinity. The factors are uniform in the choice of \(c\) and offsets. For \(c=-1\), the four types correspond to \(k=3,0,2,1\) positive summands in \cite[Theorem 2]{D}, with \(F=T^4\). Its factor \(1-1/(k!(3-k)!)\) gives \(5/6\) for each pure type and \(1/2\) for each mixed type, as above.

\end{statement250}

\noindent\emph{Proof.} Work first with a single mixed type, denoting the repeated scale by one and the remaining ratio by \(d\). Divide the target by the repeated scale and remove the offset. Write \((a,b,w)\) for the resulting target. Given the parameter \(z\) of the singleton, the parameters \(x,y\) have sum \(a-dz\) and sum of squares \(b-dz^2\). Their squared difference and the singleton equation are \[
 \begin{aligned}
 D_d(z)&=2(b-dz^2)-(a-dz)^2,\\
 P_d(z)&=3(a-dz)(b-dz^2)-(a-dz)^3+2dz^3-2w=0 .
 \end{aligned}
\] The cubic coefficient is \(d(d+1)(d+2)\), the quadratic coefficient \(-3ad(1+d)\). Thus the generic degree \(n\) of \(P_d\) is one for \(d=-1\), two for \(d=-2\) and three otherwise. In the first case the linear coefficient is \(3(b-a^2)\). Each of the \(n\) roots gives a pair of orderings of \(x,y\) on the generic fiber. Geometric monodromy is transitive on these pairs by irreducibility of the source.

\par\smallskip\noindent\textbf{Disjoint branch choices.} In the original scale coordinates a contact on this one conic is recorded by two coefficients, one at each index. Equality of contact values forces equality of both coefficients, since the critical mean is nonlinear and Lemma 2.2 applies. The sum of these coefficients is one of \(3,3c,2+c,1+2c\), all distinct. Within a type fixed coefficients also force equality of offsets. Thus inertia at any selected nonsingular contact surface acts trivially on all other descriptions. Every grouping with two nonzero coefficients has nonsingular Hessian, since the two rank-one terms have distinct column lines. For the two pure types Proposition 4.1 gives a transposition on the three-letter quotient, hence an independent full \(S_3\) in the regular action on the six orderings.

\par\smallskip\noindent\textbf{Permuting the pairs.} On the normalized mixed type with \(d\ne-1\), put the singleton together with one repeated slot. The indexed weights are \(1+d,1\). Neither weight is zero. The two assignments differ by exchange of the repeated slots. There is no other assignment, since a singleton of weight \(d\) cannot give weight \(1\) unless \(d=1\). The exchange is free at the two contacts, so Lemma 3.2 gives a transposition on the quotient by this exchange. Transitivity for \(n=2,3\) implies that its conjugates generate \(S_n\) on the pairs. These lifts remain supported on the given description.

\par\smallskip\noindent\textbf{Flipping a pair.} Put the two repeated slots together, giving weights \(2,d\). For \(d\ne2\) the unique assignment with these indexed weights gives one fold. The two equal slots meet there, so inertia flips one pair. Its conjugates give all independent flips. This includes \(d=-1\), for which the block permutation group is trivial. Together with the previous paragraph we obtain the full group of permutations preserving the system of pairs on this factor alone.

\par\smallskip\noindent\textbf{The exceptional ratio two.} Now the weights \(2,2\) give two assignments, with the singleton at either contact. They give two distinct double points of the ordered fiber, hence simultaneous flips of two pairs. Conjugating by permutations on the three pairs yields all four even flip patterns. The parity constraint is exact. In the generic splitting field label the three roots \(z_i\) of \(P_2\) and choose the square roots of \(D_2(z_i)\) specifying the order within each pair. Polynomial division gives \[
       P_2\bmod D_2=R,\qquad R=-(a^3-6ab+8w)/4.
\] Since the leading coefficients of \(D_2,P_2\) are \(-8,24\), taking their resultant gives \[
             \prod_{i=1}^{3} D_2(z_i)=(-8)^3 R^2/24^2 .
\] The product of the chosen square roots is therefore a nonzero rational multiple of \(\sqrt{-2}\). Permuting pairs leaves this product unchanged, and a flip changes its sign. Geometric permutations have even parity of flips, while the arithmetic Frobenius coset has even parity precisely when \(-2\) is a square. The supported lifts already surject onto \(S_3\) and contain all even flips. They therefore give the entire group allowed by this geometric constraint.

\par\smallskip\noindent\textbf{Counting.} The supported subgroups just constructed achieve the maximum geometric image on each factor while fixing the others. The joint geometric group is their product. An arithmetic coset of this product is a product of the corresponding cosets, even when several factors have the same constant quadratic extension. For \(n\) pairs with unrestricted flips the derangement probability conditional on a block permutation with \(j\) fixed pairs is \(2^{-j}\). Averaging for \(n=1,2,3\) gives \(1/2,5/8,29/48\). With three pairs and a parity constraint, a three-cycle always succeeds, a transposition succeeds half the time, and the identity requires all three flips. That last event is impossible for even parity and has conditional probability \(1/4\) for odd parity. This proves the table. Apply (3), retaining the bounded degrees in the same count for fixed \(m\). \qed

For \(A=X\cup2X\) the main term for the fraction missed by \(3A\) is therefore \(5075/20736\) when \(-2\) is a square and \(3625/13824\) otherwise. This calculation concerns all four triples of the two curves. For example the observed fractions at \(q=211\) and \(251\) are \(0.245278\) and \(0.244115\), respectively, both in the square case. At \(q=151\) the nonsquare case gives an observed fraction of \(0.266799\).

\subsection{A pair sharing both branch surfaces}\label{a-pair-sharing-both-branch-surfaces}

Consider the two weighted moment sums with weights \((1,1,3)\) and \((2,2,1)\) and equal offsets. One cannot separate either by a private split. The parities can nevertheless be computed exactly. Write \(\chi\) for the quadratic character of the ground field.

\pdfbookmark[2]{Proposition 7.5}{res21}\hypertarget{hitres21}{}
\begin{statement260}

For \(p>27\) the fraction missed by both images is \(\rho+O(q^{-1/2})\), where \[
\begin{array}{c|c|c}
 \chi(5)&\chi(15)&\rho\\\hline
 +1&+1&13/36\\
 +1&-1&35/96\\
 -1&+1&35/96\\
 -1&-1&71/192
\end{array}
\] The product of the two individual main terms is \((29/48)^2=841/2304\). In units of \(1/2304\) the joint terms are \(832,840,840,852\). Thus the dependence can increase or decrease the proportion missed.

\end{statement260}

\noindent\emph{Proof.} Use \(P_d,D_d\) from Theorem 7.4, dividing the target by the repeated scalar separately. For the two descriptions in order let \(L_i\) be the discriminant of \(P_d\) and \(N_i\) the product of \(D_d\) over its roots. With \(d=3,1/2\) respectively, direct expansion gives \[
       N_1/L_2=16/405,\qquad N_2/L_1=1/699840 .
\] For the product formula, let \(A_d=d(d+1)(d+2)\) be the leading coefficient of \(P_d\). Then \(N_i=\operatorname{Res}_z(P_d,D_d)/A_d^2\) and \(L_i=-\operatorname{Res}_z(P_d,P_d')/A_d\). In the second computation the target coordinates are all divided by two before evaluating. The ratios displayed above are \(5(4/45)^2\) and \(15(1/3240)^2\), respectively. The Vandermonde in the singleton roots has sign \(s_i\) given by the action on \(\sqrt{L_i}\). The product of the three chosen square roots of \(D_d\) changes sign under precisely an odd number of pair flips. Thus its sign is read on \(\sqrt{N_i}\). Write \(\chi(5)=e_1,\chi(15)=e_2\). The two flip parities are \(e_1s_2,e_2s_1\). The pair signs are independent and fair because the supports \([1],[2]\) are different. Step 4 supplies independent rotations and even flips. At odd pair sign exactly one fixed pair needs a flip. At even pair sign two of the three possible permutations are three-cycles, and the identity additionally succeeds in one of the four patterns only when total parity is odd. Hence \[
     h(-1,t)=1/2,\qquad h(+1,t)=2/3+\mathbf 1_{t=-1}/12
\] by the count of Theorem 7.4. Average \(h(s_1,\chi(5)s_2)h(s_2,\chi(15)s_1)\) over the four equally likely sign pairs. This gives the table, and (3) with fixed list length gives the error. \qed

One can count this example in a plane. Translating all three parameters by the same amount changes the first coordinate by five times that amount. The same invertible affine transformation of the target works for both triples. Every first-coordinate slice therefore has the same number of omissions. Some exact counts and the main terms are as follows.

\begingroup\normalfont\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(q\) & Omitted & Observed fraction & Main term \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
101 & 363,600 & 0.352907 & 0.364583 \\
151 & 1,283,500 & 0.372791 & 0.364583 \\
211 & 3,264,170 & 0.347477 & 0.364583 \\
1009 & 376,147,128 & 0.366171 & 0.361111 \\
1033 & 407,766,420 & 0.369922 & 0.369792 \\
\end{longtable}\endgroup

The first three fields all give the same character pair. Variation among their observed values cannot by itself diagnose the sign of the limiting dependence.

\subsection{The main term for arbitrary zero-total lists}\label{the-main-term-for-arbitrary-zero-total-lists}

The probability estimate in Step 6 of \hyperlink{hitres18}{Theorem 6.4} bounds an explicit finite average. It can be evaluated directly for small lists, even in the presence of cycles. In the notation of that step let \(E\) be the edges of the doubling graph and \(\mathcal Q\) the triples of labels of the distinct-weight quartics, after removing repetitions and opposite descriptions with identical offset. Different frames and offsets have separate label sets. Let \(\epsilon=\chi_q(-1)\). Choose independent uniform signs \(x_i\) at all labels used, including all edge endpoints. Define \[
 g_{ij}=\begin{cases}
 1 & x_i=-1,\\
 1/2 & x_i=1,\ \epsilon x_j=1,\\
 0 & x_i=1,\ \epsilon x_j=-1,
 \end{cases}\qquad
 h_{ijk}=\begin{cases}
 1/2 & \epsilon x_ix_jx_k=-1,\\
 1/4 & \epsilon x_ix_jx_k=1 .
 \end{cases}
\]

\pdfbookmark[2]{Corollary 7.6}{res22}\hypertarget{hitres22}{}
\begin{statement267}

For lists consisting of zero-total sums under \hyperlink{hitres18}{Theorem 6.4} the simultaneous derangement fraction equals \[
              \mathbb E\left(\prod_{ij\in E}g_{ij}
                              \prod_{ijk\in\mathcal Q}h_{ijk}\right).
\] The omitted fraction satisfies (3) with this value of \(\rho\).

\end{statement267}

\noindent\emph{Proof.} The exchange of two pairs always succeeds. If both pairs are fixed, derangement requires two flips. Odd total flip parity makes that impossible, while even parity allows it in one of two equally likely ways. The conditional quartic fractions follow from Step 5 of Theorem 6.4. Each quartic has its own rotation support. Thus the conditional product is exact by the independent rotation, Klein group and central flip actions of Step 4. The sign computation in Step 6 now gives the stated expectation on every coset \(Hg\). \qed

For example take the weights \((1,1,-2),(2,2,-4),(1,2,-3)\) in one frame at a common offset. The two edges are \([1]\to[2]\to[4]\) and the quartic uses \([1],[2],[3]\). Averaging over the four signs gives \(33/256\) for \(\epsilon=1\) and \(21/128\) for \(\epsilon=-1\). This can also be checked on the slice \((1,0,C)\). For total zero the affine change of all parameters \(t\mapsto ut+v\) sends the first two moments to \(uA,u^2 B+2uvA\). For \(A\ne0\) choose \(u=1/A\) and \(v=-B/(2A^2)\). The change in the third moment is affine with nonzero slope, so the fraction on this slice equals the fraction on the entire open set \(A\ne0\). The excluded plane has relative size \(1/q\). Direct enumeration gives \(12885/100049\) and \(16447/100019\) on the slice at those two primes, respectively.

\subsection{A common cubic with fewer simultaneous omissions}\label{a-common-cubic-with-fewer-simultaneous-omissions}

In \hyperlink{hitres21}{Proposition 7.5} two maps share their branch surfaces but have different actions on the three pairs. A different effect occurs when the maps induce the same action on three letters. On one fiber a three-cycle can force a representation while on the other it precludes one.

\pdfbookmark[2]{Proposition 7.7}{res23}\hypertarget{hitres23}{}
\begin{statement272}

Let \(p>27\) and \(r\in\mathbb F_q^\times\). Take three weighted sums of a single moment curve with the same offset and respective weights \[
              (r,-r,2r),\qquad (-r,-r,4r),\qquad (3r,3r,-4r).
\] The first two sums together omit a fraction \(9/64+O(q^{-1/2})\) of the target space. All three together omit a fraction \(33/512+O(q^{-1/2})\). The product of the individual main terms for the first two sums is \(29/128\).

\end{statement272}

\noindent\emph{Proof.} Remove the common offset. Since the total weight is \(s=2r\) in each description, translating every parameter by \(-A/s\) centers the first moment \(A\) at zero. Write \(B,W\) for the new second and third moments and \(b=B/r\), \(w=W/r\). This centering is invertible on retaining \(A\).

\par\smallskip\noindent\textbf{The common three-letter action.} In the first sum write \(z\) for the parameter of weight \(2r\). The other two parameters satisfy \(x-y=-2z\) and \(x+y=(b-2z^2)/(-2z)\) at the generic target. The third moment therefore gives \[
               z^4-bz^2+(2w/3)z+b^2/4=0.
\] For a monic depressed quartic \(z^4+Pz^2+Qz+R\) the squared pair sums are roots of \(T^3+2PT^2+(P^2-4R)T-Q^2\). This follows by multiplying \((z^2+uz+v)(z^2-uz+v')\) and setting \(T=u^2\). Thus the action on the three partitions of the four letters has equation \[
                       T^3-2bT^2-4w^2/9=0 .
\] For either remaining sum write the weights as \((a,a,c)\) with \(2a+c=s\). By the singleton equation of Step 3 in Theorem 6.4, its singleton parameter \(z\) satisfies \[
           c(a+c)s z^3-3acBz-2a^2W=0.
\] Putting \(cz/a=2Y\) gives \(Y^3+2bY+2w/3=0\) for both choices of \(a,c\), since \(sa(s-a)/c^2=-3r/8\) in each case. The substitutions \[
             T=Y^2+2b,\qquad Y=-2w/(3T)
\] are inverse on the generic fibers. All three actions on three letters are consequently identified over the target field.

\par\smallskip\noindent\textbf{The lifts.} The common sign has support \([-r]\) in the notation of Section 6.5. The two total flip parities have supports \([-2r]\) and \([6r]\). These are different unbalanced labels, both different from \([-r]\). Each is odd on its own inertia and even on the others. Hence both flip parities are fair and independent of the common permutation, since the common rotations are available in the derived group. Step 4 of Theorem 6.4 supplies the three independent Klein groups. In the quartic action the Klein label is \([r]\).

Conditional on the common permutation, the probabilities of omission are therefore as follows.

\begingroup\normalfont\small\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Permutation & Probability & Quartic & Each three-pair action \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Identity & \(1/6\) & \(3/4\) & \(1/8\) \\
Transposition & \(1/2\) & \(1/2\) & \(1/2\) \\
Three-cycle & \(1/3\) & \(0\) & \(1\) \\
\end{longtable}\endgroup

For example, the identity lifts to the Klein group in the quartic action, where only the identity fixes a letter. For three pairs all three flips are then necessary. A transposition has two four-cycles among its four lifts on the quartic and leaves one pair requiring a flip in each of the other actions. A three-cycle lifts only to three-cycles on four letters. Multiplication within the rows and averaging give \[
   \frac16\frac34\frac18+\frac12\frac12\frac12=\frac9{64},
   \qquad
   \frac16\frac34\left(\frac18\right)^2+
       \frac12\frac12\left(\frac12\right)^2=\frac{33}{512}.
\] The separate probabilities multiply to \((3/8)(29/48)=29/128\). Apply (3) with fixed list length. \qed

For \(r=1\) the following counts use the same centering. Once the first moment is zero, simultaneous scaling of all parameters reduces the second moment to zero, one or a chosen nonsquare. Each nonzero class represents \((q-1)/2\) values.

\begingroup\normalfont\small\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fraction missed by the first two
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fraction missed by all three
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
151 & 0.155695 & 0.089908 \\
211 & 0.144651 & 0.064464 \\
100003 & 0.140921 & 0.065474 \\
100049 & 0.140395 & 0.064278 \\
\end{longtable}\endgroup

The first map has a positive-dimensional fiber at the origin before translation, since the opposite weights cancel on a diagonal. The example thus concerns generically finite actions and includes a map which is not finite.

\section{Almost covering and arbitrary added points}\label{almost-covering-and-arbitrary-added-points}

Let \(U\) be the union of the rational point sets of \(t\) admissible curves. Write \(M=\binom{t+2}{3}\). Choose \textbf{any} set \(A\subset\mathbb F_q^3\), and put \[
     n=|A|,\qquad s=|A\setminus U|,\qquad
     \eta_A=1-|3A|/q^3 .
\] Thus points of the curves may also be removed. The exceptional points can depend on the entire configuration.

\pdfbookmark[2]{Theorem 8.1}{res24}\hypertarget{hitres24}{}
\begin{statement284}[stability under arbitrary changes]

If \(M\le c_D\log q\), then \[
 \eta_A+\frac{\binom{n+2}{3}-\binom{n-s+2}{3}}{q^3}
               \ \ge\ (1-O_D(q^{-2/5}))\,3^{-M}.                \tag{5}
\] In particular if \(E_3(A)\le Kq^3\) with \(K>0\), then \[
 \eta_A+\frac{s}{2q}\left(K^{1/3}+\frac{K^{1/6}}q\right)
               \ \ge\ (1-O_D(q^{-2/5}))\,3^{-M}.                \tag{6}
\]

\end{statement284}

\noindent\emph{Proof.} Let \(H\) be the set of targets outside \(3U\). It is the disjoint union of \(H\setminus3A\) and \(H\cap3A\). The first has size at most \(\eta_A q^3\). Any representation of a point of the second part contains at least one element outside \(U\), since otherwise it is a representation in \(3U\). Map the unordered multisets of three elements of \(A\) containing at least one such element to their sums. Each point in \(H\cap3A\) lies in the image, even when a summand repeats. The number of such multisets is the number on \(n\) symbols minus the number on \(n-s\) symbols. This proves the upper bound on \(|H|\) on the left of (5) after division by \(q^3\). Theorem 1 on the at most \(M\) curve choices gives its lower bound. If there are no curves the same bound follows from \(|H|=q^3\).

Pascal's identity writes the difference as \(\sum_{j=n-s+1}^n\binom{j+1}{2}\le s n(n+1)/2\). Cauchy--Schwarz gives \(n^6\le q^3 E_3(A)\), hence \(n\le K^{1/6}q\). Divide the last multiset bound by \(q^3\) and substitute this inequality to obtain (6). \qed

\pdfbookmark[2]{Corollary 8.2}{res25}\hypertarget{hitres25}{}
\begin{statement287}[distance from a low-energy basis]

Fix \(D,t,K\). If \(E_3(A)\le Kq^3\) and \(|3A|=(1-o(1))q^3\), then uniformly over all such \(U\), \[
       |A\setminus U|\ \ge\ (2K^{-1/3}3^{-M}-o(1))q.
\] The same lower bound applies to the symmetric difference. Without any energy hypothesis, for fixed \(t\) and \(s=o(q)\) one has \(\eta_A\ge3^{-M}-o(1)\) since \(n\le tq+O_{D,t}(\sqrt q)+s\). In particular the patch threshold has order \(q\) for a bounded number of curves if the only requirement is coverage. Three coordinate axes give a patch of size at most \(3q\) that covers on its own. That upper example has large energy and says nothing about a low-energy completion. Indeed one coordinate axis alone contributes \(q^5\) to the energy. The estimates here give a lower bound on how many points must be added. They give no general superlinear energy penalty for a patch of order \(q\).

\end{statement287}

\pdfbookmark[2]{Corollary 8.3}{res26}\hypertarget{hitres26}{}
\begin{statement288}[tradeoff for a growing number of curves]

For fixed \(K\), let \(\tau=\eta_A+\tfrac{s}{2q}(K^{1/3}+K^{1/6}/q)\). For all sufficiently large \(q\), \[
       M\ \ge\ \min\left\{c_D\log q,\,
                 \frac{\log(1/(2\tau))}{\log 3}\right\},
\] with the second entry infinite at \(\tau=0\). Indeed either \(M>c_D\log q\) or (6) applies with coefficient at least \(1/2\). Hence if the missed fraction and \(s/q\) are both \(O(q^{-\alpha})\) for a fixed \(\alpha>0\), one needs \(t\gg_{D,K,\alpha}(\log q)^{1/3}\) even when only subsets of curves are used.

\end{statement288}

There is a corresponding energy statement for full curves with patches. Suppose \(A=U\cup P\) for \(t\) distinct curves, \(|P|=O(q^{1-\alpha})\) and \(\eta_A=O(q^{-\alpha})\). Then \(t\gg_{D,\alpha}(\log q)^{1/3}\) for sufficiently large \(q\) and \(E_3(A)\gg_{D,\alpha}q^3(\log q)^2\). To see this, it suffices to consider \(M\le c_D\log q\), since for larger \(M\) the curve count already follows. In this range \(n=O_D(q(1+t))\) and the left side of (5) is \(O(q^{-\alpha}(1+t)^2)=O(q^{-\alpha/2})\). Taking logarithms gives the count. The subcollection argument of \hyperlink{hitres2}{Corollary 1.1} gives the energy. No energy conclusion of this size is inferred for arbitrary sparse subsets.

\section{Scope, examples and remaining problems}\label{scope-examples-and-remaining-problems}

The theorem does not assume a generic matrix of placements. For instance all the curves \[
               X_c(t)=(t,t^2,t^3+c t),\qquad c\in\mathbb F_q,
\] have the same leading direction and the same quadratic plane. Their tangent conics \(4XZ=3Y^2+4cX^2\) in direction coordinates are distinct. Thus arbitrary translates of any subcollection satisfy the unsigned hypotheses, including every cross-sum of every addition degree.

Another example is \((t,t^2,t^8)\) for \(p>8^3\). Its direction curve has degree seven and the tangent map is birational since the first two derivative coordinates are \(1,2t\). All nonzero scalar multiples, translations and invertible linear images of this curve are allowed together. They need not have different direction curves. The threshold reflects the unused-index argument in \hyperlink{hitres6}{Lemma 2.2} and \hyperlink{hitres11}{Proposition 4.1}. Seven is a sufficient threshold. No optimality is claimed for it.

\par\smallskip\noindent\textbf{A finite example outside the effective range.} Let \(B=\{(t,t^2,t^3)\}\) and let \(R(x,y,z)=(y,z,x)\). Use \(A=B\cup(-B)\cup R(B)\cup(-R(B))\). Its two unsigned leading directions are distinct. The signed variant in Section 6.2 applies asymptotically. Finite results from enumerating all triple types are as follows.

\begingroup\normalfont\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(q\) & \(\#A\) & Omitted targets & Minimum representation count \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
31 & 119 & 2 & 0 \\
61 & 239 & 0 & 6 \\
101 & 399 & 18 & 0 \\
\end{longtable}\endgroup

The explicit constant \(c_3=1/(1620\log 3)\) is small. Even one test requires \(\log q\ge 1620\log 3\) to fall in the guaranteed range. At \(q=61\) direct integer accumulation over all \(239^3=13{,}651{,}919\) ordered triples agrees with a separate convolution computation at every target, giving \(E_3(A)=1{,}013{,}483{,}741\). At \(q=151\) convolution gives 30 holes. Such finite covers do not contradict (1), which only applies once the field is sufficiently large for the size of the list. These examples are not a proof of an asymptotic obstruction.

The finite checks also illustrate the sharpness example of Section 7.1. For offsets \((0,0,j)\) with \(0\le j<m\) at \(q=211\), direct enumeration gives the following fractions.

\begingroup\normalfont\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(m\) & Targets omitted & Observed fraction & Limiting fraction \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 3,138,480 & 0.334097 & 0.333333 \\
2 & 1,049,299 & 0.111700 & 0.111111 \\
3 & 350,663 & 0.037329 & 0.037037 \\
\end{longtable}\endgroup

The following limitations distinguish the different versions of the result.

\begin{itemize}
\tightlist
\item
  \hyperlink{hitres18}{Theorem 6.4} removes the additive conditions on the scale sets for omission. When distinct frames share a leading direction, the critical means may be dependent. Arbitrary dilations of such frames together are outside that argument. Recovery from branch support also fails in general, as \hyperlink{hitres21}{Proposition 7.5} illustrates for the two split surfaces of finite maps.
\item
  Section 11 treats several points over a generic tangent direction. For directions of degree at most six, mixtures of birational and higher-degree maps on one direction curve remain outside that result.
\item
  Small characteristic remains outside the proof. Singularities alone pose no exclusion under the hypotheses on directions. Sections 13 and 14 treat curves in higher dimensions with two different hypotheses on their directions. Section 16 treats higher-dimensional sets with a common moment projection. General higher-dimensional varieties and Erdős problem 1192 remain outside these results.
\end{itemize}

\section{Repeated summands and unordered decompositions}\label{repeated-summands-and-unordered-decompositions}

When the same curve occurs more than once, one can ask how much of the ordered omission probability comes from the possible orderings of a decomposition. We separate this question from the permutation of the decompositions themselves. Throughout this section a repetition means equality of shapes after moving the translations into the total offset.

\pdfbookmark[2]{Theorem 10.1}{res27}\hypertarget{hitres27}{}
\begin{statement302}[multiplicity of the summands]

Keep the degree, direction and characteristic assumptions of \hyperlink{hitres1}{Theorem 1}. Require that for \textbf{each} direction curve, of any degree, the distinct shapes have linearly independent position functions modulo constant vectors over \(k\), as in Section 4. After merging duplicate descriptions let \(u,v,w\) count respectively triples with three equal shapes, exactly two equal shapes and three distinct shapes. For \(m=u+v+w\le c_D\log q\), the omitted fraction is at least \[
 (1-O_D(q^{-2/5}))\,(5/6)^u(1/2)^v(1/3)^w .
\]

\end{statement302}

This includes every list made from translates of one curve satisfying the individual assumptions, and more generally one shape per direction curve. The additional hypothesis on directions of degree at least seven allows the argument to use a repeated contact there. It is unnecessary for (1).

\noindent\emph{Proof.} \textbf{1. Choosing contacts.} Apply the contact rule for small direction curves in Section 4 to every direction curve. For three distinct directions Lemma 3.3 still applies. In the other cases a repeated index carries two slots and the other index one slot. The noncancellation argument before 4.1a only uses the pole bound and independence, so the two terms at the repeated index add to a nonzero matrix of rank one. The singleton supplies a different column line. Thus the Hessian is nonsingular in each case.

For a description with at least two shapes, every shape has an unused index, since two copies of one shape were assigned to a single index. Apply 4.1b separately to each shape, now at every degree. A constant difference of the count vectors is nonnegative by evaluation at a vacant index. Summing the lower bounds gives three slots. Thus all differences vanish and no fixed contact occurs. The offset is recovered as in 4.1c. There is exactly one ordered ramifying tuple, since any two identical slots have equal entries. This yields a separately supported transposition on the ordered fiber.

For three equal shapes use the count vector \((2,1,0,\ldots)\). When the direction degree is at least three the same vacant-index argument applies. For degree two the only possible loss is \((2,1)\mapsto(1,0)\). The two missing slots must account for a nonzero trace modulo linear forms. Indeed the count vector of any other shape is constant, so it can contribute only through the two contacts of a conic. The argument of 4.1f and \hyperlink{hitres7}{Lemma 2.3} then gives exactly the exceptional configurations from \hyperlink{hitres14}{Proposition 5.2}. Protect every triple of three equal polynomial twisted cubics as there. Each protected description has a single unordered decomposition and a regular action on its six orderings.

\textbf{2. The orderings of one triple.} Consider an unprotected description of three equal shapes. At a generic target all three entries are distinct, since the images of the diagonals have dimension at most two. The slot group \(S_3\) acts freely, with orbits of size six. Both geometric and arithmetic monodromy commute with this group. At a generic point of the chosen divisor there are precisely three ordered ramifying tuples, the three placements of the singleton. Each is a fold by Lemma 3.2. A generator of inertia acts on the ordered generic fiber as three disjoint transpositions and fixes every other description.

Its six moved letters are invariant under the slot group because the two actions commute. They form exactly one slot orbit. Identify that orbit with \(S_3\) by one choice of ordering, so that the slots act by left multiplication. A commuting permutation is determined by its value at the identity and acts by right multiplication. The inertia element is therefore right multiplication by an element of order two, supported on this orbit alone.

\textbf{3. Independent actions within the orbits.} The geometric group acts transitively on ordered solutions by geometric irreducibility of the source. The setwise stabilizer of a six-element orbit acts transitively on that orbit. Indeed an element taking one letter of the orbit to another must preserve the entire orbit because it commutes with slots. Its induced group lies in the right regular group of order six, so transitivity forces equality. Conjugating the inertia element by this stabilizer gives all right transpositions on the chosen orbit. They generate its full right regular group. Conjugating to other orbits and repeating for each description gives a direct product of separately supported copies of \(S_3\).

For a description with two equal slots the separately supported transposition in step 1 commutes with the free slot exchange. Its support is one exchange pair. Transitivity gives every independent pair flip. For three distinct shapes use the symmetric groups on graph components from \hyperlink{hitres13}{Lemma 5.1}. All these products act on disjoint sets of letters, are contained in \(G_0\), and fix the protected descriptions. The partitions are preserved by \(G\), by commutation with slots or by the graph construction of \hyperlink{hitres13}{Lemma 5.1}.

\textbf{4. Averaging.} Let \(r\) be the number of protected descriptions and impose the event \(E\) of Proposition 5.2, of probability \((5/6)^r\). For the remaining descriptions let \(f_i\) count the fixed parts of the relevant partition. A part permuted away from itself cannot contain a fixed ordered letter. On a fixed six-element part, the arithmetic permutation commutes with slots and hence belongs to the right regular group. Averaging within that group avoids a fixed letter in five of the six cases. On a fixed pair the corresponding probability is \(1/2\). On a fixed symmetric component it is at least \(1/3\). Conditional on a coset of the product in step 3 these choices are independent.

For an unprotected description outside the exceptional configuration, all protected generators and their conjugates fix its letters. Thus conditioning on \(E\) does not affect its mean fixed-part count, equal to one by transitivity. In the exceptional configuration the description has two equal slots. The parts are exactly the three pairs of \hyperlink{hitres14}{Proposition 5.2}, where the conditional mean is either \(1\) or \(3/5\). Writing \(a_i\) for the corresponding probability bound, Jensen's inequality gives \[
 \begin{aligned}
 \rho &\ge (5/6)^r\,
   \mathbb E\left(\exp\left(\sum_i f_i\log a_i\right)\mid E\right)\\
 &\ge (5/6)^r\exp\left(\sum_i\mathbb E(f_i\mid E)\log a_i\right)
 \ge (5/6)^u(1/2)^v(1/3)^w .
 \end{aligned}
\] Here \(\log a_i<0\), and the sum runs only over the unprotected descriptions. The lower inequality of (3) completes the proof. \qed

\pdfbookmark[2]{Corollary 10.2}{res28}\hypertarget{hitres28}{}
\begin{statement313}[one shape]

Let \(X\) satisfy the individual assumptions of \hyperlink{hitres1}{Theorem 1}. For \(m\) distinct translates of \(X+X+X\) in the range of (1), let \(F_i\) count the fixed unordered decompositions of the generic target in the \(i\)th action under a uniform element of \(\mathcal F\). Then \[
 \rho=\mathbb E\left((5/6)^{\sum_i F_i}\right)\ge(5/6)^m .
\] If the generic unordered degree is one, equality holds for \(\rho\).

\end{statement313}

\noindent\emph{Proof.} There is no second shape to cause a trace collision. Steps 2 and 3 apply to all descriptions, including the polynomial twisted cubic. The average on each fixed orbit is exact, and the average number of fixed orbits is one per action. When there is just one such orbit it is fixed by every permutation. \qed

\subsection{Three examples beyond the twisted cubic}\label{three-examples-beyond-the-twisted-cubic}

For general background on reconstructing multisets from power sums see \cite{MSW}. Here the number of rational images also depends on the exceptional fibers. Write \(C_i\) for the rational points on the following parametrized curves. \[
 C_1(t)=(t,t^2,t^4),\qquad C_2(t)=(t,t^{-1},t^2),\qquad
 C_3(t)=(t^2,t^3,t^5).
\] Only \(C_2\) excludes \(t=0\). Each parametrization gives all rational points. For the cusp use the ratio of the second coordinate to the first away from the origin. In the direction chart \([1:Y:Z]\) the equations in order are \[
 Z=Y^3/2,\qquad YZ^2=-4,\qquad Z=20Y^3/27.
\] The parameter is recovered from \(Y\), \(Z\) and \(Y\), respectively, by a nonzero constant multiple. The projective degrees of the inputs are \(4,3,5\) by counting poles of a general linear function on the parameter line. In particular all three satisfy the individual hypotheses for \(p>125\).

\pdfbookmark[2]{Proposition 10.3}{res29}\hypertarget{hitres29}{}
\begin{statement317}[one unordered decomposition]

In characteristic greater than three the following are exact cardinalities: \[
 \begin{aligned}
 |3C_1|&=\binom{q+2}{3}-\frac{(q+1)(q+2)}6+q,\\
 |3C_2|&=\binom{q+1}{3}-\frac{q^2-1}6+(q-1)+\mathbf 1_{3\mid q-1}.
 \end{aligned}
\] Both omitted fractions tend to \(5/6\).

\end{statement317}

\noindent\emph{Proof.} Write \(e_j\) for elementary symmetric functions of the three parameters and \(p_j\) for the sum of their \(j\)th powers. In both examples \(p_1,p_2\) determine \(e_1,e_2\). For \(C_1\) Newton's identities give \[
 p_4=e_1^4-4e_1^2e_2+2e_2^2+4e_1e_3 .
\] Thus every multiset with \(e_1\ne0\) is recovered and contributes a different target. On \(e_1=0\) the multiset count by Burnside's lemma is \((q^2+3q+2)/6\). The identity fixes \(q^2\) ordered triples, each transposition fixes \(q\), and each three-cycle fixes just the zero triple. On this locus \(p_4=p_2^2/2\) and \(p_2=2(x^2+xy+y^2)\) with third parameter \(-x-y\). This nonsingular binary form represents every field element. Indeed it is a product of independent linear forms up to a constant in the split case and a scalar multiple of the surjective quadratic norm in the other case. Replace the exceptional multiset count by \(q\) images.

For \(C_2\), \(p_{-1}=e_2/e_3\) and \(e_3\ne0\). The exceptional locus \(e_2=0\) becomes the zero-sum locus of three nonzero reciprocals. The respective fixed counts are \((q-1)(q-2),q-1,0\) for the identity, a transposition and a three-cycle. This gives \((q^2-1)/6\) multisets. Here \(p_2=e_1^2\) and \(p_{-1}=0\). Every nonzero \(e_1\) occurs from a triple \((t,t,-t/2)\). For \(e_1=0\) the parameters would have to be the three roots of \(Z^3-e_3\) with \(e_3\ne0\). Such a split example exists exactly when the field contains a primitive cube root of unity. Replacing this exceptional count gives the second formula. \qed

\pdfbookmark[2]{Proposition 10.4}{res30}\hypertarget{hitres30}{}
\begin{statement320}[the cusp]

For \(p>125\) the geometric group on ordered decompositions for \(C_3\) is the full wreath product \(S_3^5\rtimes S_5\) acting on five sets of six orderings. In particular \[
 \frac{q^3-|3C_3|}{q^3}
   =\sum_{j=0}^{5}\frac{(-1)^j}{6^j j!}+O(q^{-1/2})
   =\frac{789869}{933120}+O(q^{-1/2}).
\]

\end{statement320}

\noindent\emph{Proof.} \textbf{The five unordered solutions.} Set \(A=p_2\), \(B=p_3\), \(W=p_5\) and \(t=e_1\). Newton's identities give \[
 e_2=(t^2-A)/2,\qquad e_3=(2B+t^3-3At)/6 .
\] Using \(p_4=tB-e_2A+te_3\) and \(p_5=tp_4-e_2B+Ae_3\) yields \[
 6W=t^5-5At^3+5Bt^2+5AB .
\] The elementary symmetric field is \(k(A,B,t)\). After adjoining an algebraic closure of \(k(A,B)\) the last equation gives a separable polynomial map of degree five on the projective line. Its source is connected, so the group on the five unordered solutions is transitive.

\par\smallskip\noindent\textbf{A simple exchange.} The derivative of the right side is \(5t(t^3-3At+2B)\). The root zero is simple since \(B\ne0\) generically. At its value \(6W=5AB\), a nonzero critical point would satisfy both \(t^3-5At+5B=0\) and \(t^3-3At+2B=0\). Subtraction would give \(2At=3B\). Substitution into the second equation gives \(B(27B^2-20A^3)=0\), impossible for the independent parameters. Thus only one point ramifies over this value and its index is two. Its inertia supplies a transposition in the group on five letters. The graph of its conjugates has equal component sizes by transitivity. These divide five and at least one edge exists, so the graph is connected. The group is \(S_5\), hence so is the original geometric projection, which contains this group.

\par\smallskip\noindent\textbf{Lifting to ordered solutions.} The independent right regular groups in the proof of Corollary 10.2 give \(S_3^5\) in the kernel. Every commuting permutation of the five slot orbits is determined by a permutation of the orbits and a right translation on each after choosing base orderings. This bounds even the arithmetic group by the displayed wreath product. The geometric group reaches this order, so both groups coincide. Finally if \(F\) is the number of fixed letters of a uniform permutation of five objects, then \(\mathbb E\binom Fj=1/j!\) for \(0\le j\le5\) by counting fixed subsets pointwise. Expand \((1-1/6)^F\), use Corollary 10.2 and apply the fixed-length estimate in Section 7. \qed

\section{Several points with the same tangent direction}\label{several-points-with-the-same-tangent-direction}

A generic tangent direction can occur at several points of one input curve. In that situation a permutation of the directions alone does not determine the permutation of the contacts. We work on a common Galois cover of the direction curve. The key fact is that an exchange of two direction indices can be made to match any two prescribed lifts, while fixing the other indices pointwise.

For a geometrically integral affine curve \(X\) let \(C_X\) be its smooth projective normalization, \(T_X\) its projective direction curve, and \(\widetilde T_X\) the normalization of \(T_X\). Write \[
  \delta_X=[k(C_X):k(\widetilde T_X)],\qquad d_X=\deg T_X .
\] Assume that \(d_X\ge2\). Thus the direction map is nonconstant and the tangent vectors span three-space. We say that a map has several sheets when \(\delta_X>1\). We keep the terminology of shapes and offsets from Section 4.

\pdfbookmark[2]{Theorem 11.1}{res31}\hypertarget{hitres31}{}
\begin{statement327}[several sheets]

Let the input curves have degree at most \(D\) and let \(p>D^3\). Suppose that for each direction curve \(T\) of degree \(d\) the applicable condition below holds.

\end{statement327}

\begin{itemize}
\tightlist
\item
  For \(d\ge7\) there is no further condition.
\item
  For \(3\le d\le6\) either all inputs above \(T\) have several sheets, or all are birational over \(T\) and their distinct shapes are linearly independent modulo constants as in Section 4.
\item
  For \(d=2\) allow the same birational option. Alternatively allow all translates of one shape of degree \(\delta_X>1\) over \(T\), with \(p>2^{\delta_X}\).
\end{itemize}

Then (1), \hyperlink{hitres2}{Corollary 1.1} and the bounds of Section 8 hold, with the same \(c_D\).

In particular, if the distinct direction curves of degree at most six each carry one shape, the birationality assumption in \hyperlink{hitres1}{Theorem 1} can be dropped for all sufficiently large characteristics in terms of \(D\). The only new characteristic condition concerns the several-sheeted conic case. No condition on a conic is needed in a list whose directions all have degree at least three. The result does not combine the two alternatives over a single direction curve of degree at most six.

\subsection{The lifted comparison}\label{the-lifted-comparison}

The degree calculation of \hyperlink{hitres5}{Lemma 2.1}, before using birationality, gives \[
   d_X\delta_X\le 2g(C_X)-2+2D\le D(D-1)<p.
\] Indeed the defining linear series now pulls back a general line to a divisor of degree \(d_X\delta_X\). Hence each morphism to \(\widetilde T_X\) is separable. For each \(T\) take a connected smooth projective curve \(Z_T\) whose field is the compositum over \(k(\widetilde T)\) of the normal closures of the input fields above \(T\), using one embedding of each. Its group \(A_T\) embeds into a product of the groups \(S_{\delta_X}\). In particular \(p\nmid |A_T|\), even when the list is long.

Remove finitely many points of \(T\) so that \(T\) is smooth there, all these maps are finite étale there, and all relevant position maps are regular and immersive on the remaining open subsets of the normalized inputs. This is possible by separability and by removing the images of the finitely many exceptional points in Section 2. The incidence cover of a general line now records all points of \(Z_T\) over each of the \(d\) intersections with \(T\). Work in the common splitting field of these finite étale incidence covers over the generic line. Every lift to any normalized input is obtained by projecting a point of \(Z_T\), and all possible projections over a fixed direction differ by deck transformations on \(Z_T\).

\pdfbookmark[2]{Lemma 11.2}{res32}\hypertarget{hitres32}{}
\begin{statement334}[prescribed exchange]

For two different intersection indices of \(T\) and specified points \(z,z'\) of \(Z_T\) over them, there is an element of geometric monodromy interchanging \(z,z'\) and fixing every lift over all other indices, including the indices on the other direction curves. It can act on the remaining lifts over the two exchanged indices.

\end{statement334}

\noindent\emph{Proof.} \textbf{One exchange.} As in Lemma 2.1 each component has generic contact two in odd characteristic. By the simple tangency criterion \cite[Proposition 2.1]{E}, a general tangent to \(T\) has one ordinary double contact and all remaining intersections with the reduced union are simple. It avoids the finite exceptional sets. Indeed the dual of a reflexive nonlinear plane curve is not a line by biduality, so it is not contained in any of the finitely many pencils through exceptional points.

Pass to the completed strict henselian local ring at this generic tangent in the dual plane. At the double contact, write the curve locally as a graph and the line with a varying slope and intercept. The derivative equation determines the contact parameter as a function of the slope, since the second derivative is a unit. Subtracting the resulting critical intercept, the incidence equation has the form \(v=w^2\) after a unit square root, by the same calculation as in 3.2g. Thus there is a quadratic exchange. All simple intersections give trivial factors by strict henselianity. The covers \(Z_T\to\widetilde T\) are étale at these points. After passage to the local factors they split, because each factor is henselian with separably closed residue field. Hence the exchange is an involution matching the two fibers bijectively, fixing all other fibers pointwise. This provides at least one matched pair.

\par\smallskip\noindent\textbf{Moving the matched pair.} Consider the open in \(Z_T\times Z_T\) where the two images in the plane are distinct and their joining line is in the allowed open. The join map is dominant since on the distinct-image locus every fiber is finite and the domain has dimension two. Its inverse image of the allowed open is therefore nonempty and irreducible. Over a general line its points are precisely the ordered pairs of lifts with distinct direction indices. The map is generically étale, being the corresponding open and closed part of the fiber product of two incidence covers over the transverse locus. The action on such pairs is transitive. Restriction from the joint splitting field to the splitting field of this incidence cover is surjective, since both are finite Galois over the same base. Thus the joint group still acts transitively on the pairs. Conjugate the first exchange by an element carrying its matched pair to the prescribed pair. \qed

\pdfbookmark[2]{Lemma 11.3}{res33}\hypertarget{hitres33}{}
\begin{statement338}[descent of differences]

Suppose two critical values, including their offsets, agree over the generic normal. Fix \(T\) and a lift \(z_i\) to \(Z_T\) for every direction index \(i\). At \(i\) express all positions in both tuples using projections of this lift, and denote the difference of their sums as a vector function on \(Z_T\) by \(F_i\). Modulo constant vectors all \(F_i\) are equal to the pullback of one function on \(\widetilde T\). If some index is unused on both sides, all these functions are constant.

\end{statement338}

\noindent\emph{Proof.} Separability lets us differentiate the equality of critical values as in Lemma 2.2. Including the terms from every direction curve, we get
\[
 \sum_{T'}\sum_l F_{T',l}(z_{T',l})=c
\]
for a constant vector \(c\) arising from the offsets. Fix \(T\) and suppress its subscript. All the positions at index \(i\) are evaluated using a single lift \(z_i\). The chosen projections and any deck transformations have already been incorporated into \(F_i\).

Take the exchange of Lemma 11.2 sending \(z_i\) to \(z_j\) and \(z_j\) to \(z_i\). The other terms are fixed. Since each projection and each deck transformation is defined over \(k\), the exchange acts on its argument. Subtracting the two identities gives
\[
 F_i(z_i)+F_j(z_j)=F_i(z_j)+F_j(z_i).
\]
Thus \(F_i-F_j\) has equal values at the two coordinates of a generic pair on \(Z_T\times Z_T\), by the join incidence. Each coordinate function is constant.

For \(\sigma\in A_T\) rewrite the \(j\)th term as
\((F_j\circ\sigma^{-1})(\sigma z_j)\). Now exchange \(z_i\) and \(\sigma z_j\).
Only the chosen lift at each index occurs in the rewritten identity. The new terms are \(F_i(\sigma z_j)\) and \((F_j\circ\sigma^{-1})(z_i)\), regardless of what happens to the remaining lifts over these indices. The preceding argument applied to this pair shows that \(F_i-F_j\circ\sigma^{-1}\) is constant. Subtracting from \(F_i-F_j\) gives a constant vector
\[
 c_\sigma=F_j\circ\sigma^{-1}-F_j,\qquad
 c_{\sigma\tau}=c_\sigma+c_\tau .
\]
The image of this homomorphism is killed by both \(p\) and \(|A_T|\). These integers are coprime, so \(c_\sigma=0\). Each coordinate of \(F_j\) belongs to the fixed field \(k(\widetilde T)\). The differences are constant as proved above, and an index unused on both sides has zero difference function. \qed

Two consequences will be used repeatedly. First, a position on a single sheet of a map of degree greater than one cannot descend. Otherwise the coordinate functions generating \(k(C_X)\) would belong to \(k(\widetilde T)\). Second, if two single positions differ by a constant vector on \(Z_T\), their input curves are translates. After identifying the shapes, their difference is zero by the triviality of the translation stabilizer proved in Section 4. The two projected points are then identical by generic injectivity of normalization. These statements concern the projected points, even if the lifts to the auxiliary Galois cover are different.

\subsection{Two local tests}\label{two-local-tests}

\pdfbookmark[2]{Lemma 11.4}{res34}\hypertarget{hitres34}{}
\begin{statement342}[variation on a sheet]

For two different contacts above one generic direction of the same input, the rank-one matrices in (2) have the same column line and are distinct.

\end{statement342}

\noindent\emph{Proof.} Work on the normalization of a component of \(C_X\times_{\widetilde T} C_X\) containing the given pair. Both projections are generically étale. With a common local parameter the two derivatives are proportional, say \(x_2'=a x_1'\). Differentiation and pairing with \(\ell\) remove the term \(a'x_1'\), so the two Hessians satisfy \(H_2=a H_1\). Equality would give \(a=1\), whence every coordinate of \(x_2-x_1\) has zero differential. Each projection has degree at most \(\delta_X\). Thus all pole orders of each such difference are at most \(D\delta_X<p\). A nonconstant function on a smooth projective curve has a pole, and a pole of order between one and \(p-1\) has nonzero leading derivative. The difference is constant, contrary to the last consequence of Lemma 11.3. \qed

For the conic case let \(x_1,\ldots,x_\delta\) be the distinct position functions of one input on \(Z_T\). Write \(V_i\) for the class of \(x_i\) in \[
     k(Z_T)^3\,/\,k(\widetilde T)^3 .
\] They are nonzero, distinct and permuted transitively. Indeed, if \(x_i-x_j\) descends, average over \(A_T\). The two orbit averages agree, so the difference is zero. Distinct generic points have distinct positions.

\pdfbookmark[2]{Lemma 11.5}{res35}\hypertarget{hitres35}{}
\begin{statement345}[double contact]

If \(p>2^\delta\), then \(2V_i\ne V_j\) for all \(i,j\), and \(2V_i=V_j+V_l\) implies \(j=l=i\).

\end{statement345}

\noindent\emph{Proof.} A relation \(2V_i=V_j\) propagates by transitivity. Doubling is injective, so it permutes the finite set. A cycle of length \(h\le\delta\) would give \((2^h-1)V_i=0\), impossible.

Suppose there is a nontrivial midpoint relation. Each index then has two distinct successors different from itself giving such a relation, by transitivity. Fix one such pair at each vertex. Choose a terminal strongly connected component of this finite directed graph. Every successor of a vertex of the component lies in it. Let its size be \(b\), and choose a root. Subtract the root value from all vectors and omit its equation. The resulting integer matrix has diagonal two and subtracts one for each successor other than the root. Its determinant lies between \(1\) and \(2^{b-1}\).

To see this, write every row as the sum of its two possible rows \(e_i-e_j\), taking the root vector to be zero. By multilinearity each choice of one successor per nonroot vertex contributes one or zero. A directed cycle gives a vanishing row sum on the cycle. Otherwise every path reaches the root, and ordering by distance to the root gives a triangular matrix with diagonal one. At least one such choice exists by shortest paths in the component. The determinant is therefore nonzero modulo \(p\). All vectors in the component must equal the root value, contradicting distinctness. \qed

\subsection{Proof of Theorem 11.1}\label{proof-of-theorem-11.1}

\par\medskip\noindent\textbf{Step 1. Contact choices and quotients.} Use the following rules on each direction curve separately.

\begin{itemize}
\tightlist
\item
  For \(d\ge7\) choose different indices for the slots on \(T\), even for repeated shapes. Do the same for \(3\le d\le6\) when all inputs over \(T\) have several sheets. In these cases divide by permutations of identical slots on this \(T\).
\item
  On a birational direction curve of degree at most six, use Section 4 unchanged.
\item
  On a conic with several sheets choose the very same point twice when there are two slots there. With three slots choose one point twice and a point over the other direction once. Keep the ordered pair in the two-slot case. With three slots take the quotient by exchange of the first two as in 4.1e.
\end{itemize}

For clarity, call the three-equal descriptions treated by the two-contact rule pure. All others are mixed. The quotients use only permutations of identical inputs after offsets have been collected, so the constructions descend over the finite field.

\par\medskip\noindent\textbf{Step 2. The Hessian.} A doubled point gives twice its rank-one term. When two different birational shapes occupy the same index, use the noncancellation argument preceding 4.1a. In these cases the remaining term has a different column line. For three different direction curves choose lifts once for each index, then apply Lemma 3.3. In its three-conic case with a several-sheeted input, one can instead fix the other two terms and vary the lift on that input. The same variation works whenever all three directions are distinct and a slot has several sheets. Indeed the sum \(R\) of the other two matrices is nonsingular. The determinant \(\det(R+aH)\) is affine in \(a\) with nonzero constant term for a rank-one matrix \(H\). Lemma 11.4 provides two distinct coefficients, so one works. This choice only requires a tuple of geometric contacts, with no assumption that sheet permutations are independent. For the remaining three-distinct-contact cases on repeated curves of degree at least seven the disjoint index sets in Section 4 apply.

The selected tuple therefore produces a surface with dominant normal map. The proofs of Lemmas 3.1 and 3.2 apply on the normalized inputs. In 3.2e use the lifted incidence fields of Section 11.1. The degree \(n\le D^3\) there bounds the addition extension independently of the auxiliary incidence cover. Once the direction and the sheet are specified the contact is a unique normalized point. Thus we may compare the selected tuple to every competing ramified tuple at the generic point of this surface.

\par\medskip\noindent\textbf{Step 3. Separating the indices where all sheets are allowed.} For \(d\ge7\) one index is unused among the six slots. Lemma 11.3 makes every difference constant. Each selected index therefore needs a competing moving slot. For \(4\le d\le6\) with several sheets the same conclusion holds. Otherwise the common descended class would be nonzero modulo constants. Every index would then occur. Some index would have at most one occurrence among the six slots since \(2d>6\). A lone occurrence cannot descend, a contradiction.

For \(d=3\) with several sheets the only outstanding case has exactly two occurrences per index and all six slots on this direction curve. The selected tuple uses one per index, so each competing index also has one. Denote the common descended vector function by \(F\). Its pole orders on \(\widetilde T\) are at most \(D\). Indeed, at a point of \(Z_T\) of index \(e\) over \(\widetilde T\), the pole order of either pullback position is at most \(eD\) by multiplicativity of ramification indices in the tower. Subtract and divide the resulting pole bound by \(e\).

If \(F\) were nonconstant it would have nonzero differential by this pole bound. Its derivative is in the direction represented by the generic point of \(T\), because it is a difference of position functions with that direction on a separable cover. The sum of \(\ell\cdot F(P_i)\) over the three indices is linear in \(\ell\) by the critical-value comparison, since there are no other slots and only constant discrepancies. Its Hessian must vanish. But (2) gives three nonzero rank-one matrices on three different column lines. They are linearly independent by the quadratic Veronese calculation in Section 3.1. This is impossible. Thus \(F\) is constant in this case as well.

\par\medskip\noindent\textbf{Step 4. The conic with several sheets.} By Lemma 11.3 the difference at each index is zero in the quotient space of Lemma 11.5. One selected occurrence needs at least one competing occurrence since \(V_i\ne0\). Two identical selected occurrences need at least two since \(2V_i\) is neither zero nor any \(V_j\). At equality the projected points coincide by distinctness and the midpoint assertion. This argument works one index at a time, including when the singleton and double use different sheets.

\par\medskip\noindent\textbf{Step 5. Combining the counts.} On the remaining birational curves apply 4.1b. For a mixed description these lower bounds, together with Steps 3 and 4, exhaust the three slots. Every bound is attained, so no fixed critical point can occur. At a selected index of Step 3 a single matching position is forced up to translation by Lemma 11.3. Step 4 gives the matching on its conic. The birational counts match by independence. Once the shapes coincide the critical-value equality determines the total offset. The ramifying ordered tuples differ precisely by the permutations of the identical slots placed at different indices. These permutations act freely. Step 4.1d therefore gives one transposition on the quotient fixing every other description.

A pure description on a several-sheeted conic has already used all three slots by Step 4. The quotient calculation following 4.1f applies without change. For a birational pure description the only possible loss is the conic trace of 4.1e. A replacement by at most two moving slots on any other direction curve with several sheets contributes only a linear term. In fact an unused index makes every difference constant, and if there are just two indices, using one slot on each would force a lone position to descend. The same vacant-index argument works in degree at least seven. Thus the only interference remains that of \hyperlink{hitres7}{Lemma 2.3}, exactly as in 4.1f.

\par\medskip\noindent\textbf{Step 6. Arithmetic.} The geometric inputs to Proposition 5.2 have now been established for this list. The protected actions and the three-pair exceptional actions in its proof are unchanged. That proposition gives \(\rho\ge3^{-m}\). The degree and deletion estimates of Section 7 concern the original ordered solutions and use no degree bound on the auxiliary Galois cover. Equation (3) proves (1). The proofs of Corollary 1.1 and Section 8 now use only (1), the curve point bounds and elementary counting. \qed

\paragraph{Why Step 4 needs a restriction on the characteristic.}
The prime \(p=2^{17}-1=131071\) exceeds \(36^3\). The curve
\(X(t)=(t^2,t^{19},t^{36})\) has degree \(36\), since the parametrization is birational by \(t=t^{19}/(t^2)^9\) and a general hyperplane cuts a polynomial of degree \(36\). Its direction is
\([2:19t^{17}:36t^{34}]\), a conic covered with degree \(17\). Put \(\zeta=2^9\) in \(\mathbb F_p\). Then \(\zeta^{17}=1\) and \(\zeta^2=2\), so all three coordinate monomials give
\[
           2X(t)+X(s)=X(\zeta t)+X(s)+X(0).
\]
The last point on the right is a singular branch with zero derivative. In fact the extra tuple is ramified on the product of normalizations. Write \(a=\zeta t\). For general \(t,s\),
\[
 \det[X'(a),X'(s),e_1]=19\cdot36\,a^{18}s^{18}(s^{17}-a^{17})\ne0.
\]
Use the second and third target coordinates as local parameters in place of the first two inputs, keeping the last input \(u\) near zero. At fixed values of those targets the first two inputs change only by \(O(u^{19})\), by formal inversion. The first target therefore changes by \(u^2+O(u^{19})\). This gives index two at the generic point of this extra branch. The example violates \(p>2^{\delta_X}\) and invalidates the slot count under \(p>D^3\) alone. It leaves open whether the omission bound itself needs this restriction.

\par\smallskip\noindent\textbf{Example.} Take \[
 X_{a,h}(t)=(t,t^{a+1},t^{ha+1}),\qquad a\ge2,\quad h\ge2 .
\] For \(p>(ha+1)^3\) its tangent directions are parametrized by \((1,(a+1)u,(ha+1)u^h)\) with \(u=t^a\). Thus \(d=h\) and \(\delta=a\). In particular on \(X_{2,3}=(t,t^3,t^7)\) the two points \(t,-t\) have the same generic direction. Arbitrary dilations and affine images of this example, jointly, satisfy the several-sheeted alternative for \(d=3\). For the conic \(X_{2,2}=(t,t^3,t^5)\) the condition \(p>2^2\) is automatic within the stipulated range. For general \(h=2\) one must also check \(p>2^a\).

\section{An obstruction for the digits of integer bases}\label{an-obstruction-for-the-digits-of-integer-bases}

The omission estimates have a consequence for an arbitrary integer basis, whether or not the basis was assembled from finite blocks. We first record the elementary reduction so as to distinguish the finite problem that would suffice for a solution from the restrictions on curves. The reduction in \cite[Section 1]{Transfer} already gives the equivalence at linear energy along any unbounded increasing sequence of moduli with bounded consecutive ratios. MacKenzie \cite[discussion following Theorem 2]{MacK} also explains the sufficient direction for all moduli. For related constructions see \cite{OA,D,WR}. MacKenzie \cite[Theorem 2]{MacK} obtains cyclic bases for every modulus \(m\ge2\) with \(E_r\ll_r m\log\log(10m)\). The criterion below requires a constant uniform in the scale. We prove both directions here, including the assembly of blocks and explicit bounds on the digit comparison. The new application here is the uniform distance assertion in \hyperlink{hitres38}{Theorem 12.3}.

\subsection{Two directions of the digit comparison}\label{two-directions-of-the-digit-comparison}

For an integer \(r\ge2\) and a prime \(p\), put \(P=p^r\) and let \[
 d_p:[0,P)\cap\mathbb Z\longrightarrow\mathbb F_p^r,\qquad
 \phi_p(u)=\sum_{i=0}^{r-1}u_i p^i
\] be inverse digit maps, with digits represented in \([0,p-1]\) and least significant digit first. Write \(E_r\) for the ordered equal-sum energy in the ambient group. Thus \(E_r(S)\) is the sum of squares of the coefficients of the \(r\)-fold convolution of the indicator of \(S\).

\pdfbookmark[2]{Lemma 12.1}{res36}\hypertarget{hitres36}{}
\begin{statement367}

If \(B\subset[0,P)\cap\mathbb Z\) and \(V=d_p(B)\), then \[
 E_r(B)\le r^{r-1} E_r(V),\qquad
 E_r(V)\le r^r E_r(B).
\]

\end{statement367}

\noindent\emph{Proof.} Classify the ordered tuples simultaneously by their integer sum \(n\) and their componentwise residue sum \(v\). Denote the resulting counts by \(b_{n,v}\). In column \(i\) let \(s_i\) be the unreduced sum of the digits. Its range is \(0\le s_i\le r(p-1)\). For fixed \(v\), each \(s_i\) is one of at most \(r\) integers congruent to \(v_i\) in this range. Thus at most \(r^r\) values of \(n\) occur.

For fixed \(n\), let \(c_0=0\) and \(c_{i+1}=\lfloor(s_i+c_i)/p\rfloor\). Induction gives \(0\le c_i\le r-1\). The \(i\)th digit of \(n\) is \(v_i+c_i\) modulo \(p\). Therefore \(c_1,\ldots,c_{r-1}\) suffice to recover \(v\), giving at most \(r^{r-1}\) values. Apply Cauchy--Schwarz to each row and each column, respectively. The sum \(\sum_{n,v}b_{n,v}^2\) is at most either energy because the counts are nonnegative. \qed

\pdfbookmark[2]{Proposition 12.2}{res37}\hypertarget{hitres37}{}
\begin{statement370}[finite criterion]

Fix \(r\). The following statements are equivalent. Each estimate asserts the existence of one finite energy constant uniform in the running scale \(x\) or \(p\). The constant may depend on the chosen basis or family. In passing from a sequence to an integer basis it may also depend on the fixed spacing bounds \(\lambda,\Lambda\).

\end{statement370}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
There is an asymptotic basis \(A\) of positive integers of order \(r\) with \(\sum_{n\le x}f_r(n)^2=O(x)\).
\item
For all sufficiently large primes \(p\) there is \(V_p\subset\mathbb F_p^r\) with \(rV_p=\mathbb F_p^r\) and \(E_r(V_p)=O(p^r)\), with a constant independent of \(p\).
\item
  The same finite assertion holds along primes \(p_j\) with \(1<\lambda\le p_{j+1}/p_j\le\Lambda<\infty\) for fixed constants.
\end{enumerate}

\noindent\emph{Proof.} \textbf{From integers to vectors.} Take \(B=A\cap[0,P)\). Then \(E_r(B)\le\sum_{n\le rP}f_r(n)^2=O_r(P)\). If necessary adjoin the finitely many nonnegative integers through the basis threshold, including zero. This costs only a bounded factor for large \(P\). In fact \(E_r^{1/(2r)}\) is the Fourier \(L^{2r}\) norm, using normalized measure on the dual group. For a union, indicator domination by the sum of the indicators bounds the energy by the energy of that sum of nonnegative functions, to which Minkowski applies. This argument works for the integers and finite groups.

The enlarged set represents every integer in \([0,P)\). For the original large targets the representation already uses terms below \(P\) by positivity. By \hyperlink{hitres36}{Lemma 12.1} the digit set \(V\) has energy \(O_r(P)\). The carry computation shows that \[
 \mathbb F_p^r=rV+\mathcal C_r,\qquad
 \mathcal C_r=\{0\}\times\{0,\ldots,r-1\}^{r-1}\pmod p .
\] Since \(0\in\mathcal C_r\), replacing \(V\) by \(V+\mathcal C_r\) covers the whole group by \(r\) summands. This union uses at most \(r^{r-1}\) translates, so the same energy order holds. This proves 2. To pass from 2 to 3 choose a prime between \(4^j\) and \(2\cdot4^j\) by Bertrand's postulate.

\par\smallskip\noindent\textbf{From vectors to integers.} Write \(P_j=p_j^r\) and \(B_j=\phi_{p_j}(V_{p_j})\). Its energy is \(O_r(P_j)\) by Lemma 12.1. Fix \(j\) and abbreviate \(p=p_j\), \(P=P_j\). For an integer \(n\) in \([3rP,3rP_{j+1})\), write \(n=hP+w\) with \(0\le w<P\). Choose \(r\) vectors with sum \(d_p(w)\). The sum of their integer lifts is \(w+L\) with \[
  L=\sum_{i=0}^{r-1}k_i p^{i+1},\qquad
  0\le k_i\le r-1,\qquad 0\le L\le 2(r-1)P.
\] Here \(k_i\) counts the multiples of \(p\) in the raw digit sum in column \(i\). Shift the last \(r-1\) lifts by \(P\) each, and the first by \((h-r+1)P-L\). The shifted sum is exactly \(n\). Every shift is at least \(P\), and there are boundedly many choices since \(3r\le h<3r\Lambda^r\) and at most \(r^r\) corrections occur. Let \(A_j\) be the union of all these shifted copies of \(B_j\). Its energy is \(O_{r,\Lambda}(P_j)\) by the union inequality.

The union \(A=\bigcup_j A_j\) covers all sufficiently large integers by the consecutive bands. Only \(P_j\le x\) can contribute to a sum at most \(x\). Hence \[
 \left(\sum_{n\le x}f_r(n)^2\right)^{1/(2r)}
 \le \sum_{P_j\le x} E_r(A_j)^{1/(2r)}
 \ll_{r,\lambda,\Lambda} x^{1/(2r)}
\] by geometric growth. This proves 1. The constants attached to a chosen sequence are fixed for that order. \qed

\subsection{A necessary condition at every prime scale}\label{a-necessary-condition-at-every-prime-scale}

We now specialize to order three. Let \(A\) be any set of positive integers, let \(B_p=A\cap[0,p^3)\) and \(n_p=|B_p|\). Let \(U_p\) be the union of the rational points of \(t\) curves satisfying \hyperlink{hitres31}{Theorem 11.1}. The following argument also applies to any of the classes in Sections 1 and 6 for which (1) was proved with arbitrary offsets. The curves may vary with \(p\). Put \[
 M=\binom{t+2}{3},\quad s_p=|d_p(B_p)\setminus U_p|,\quad
 H_p=\#\{0\le n<p^3:n\notin 3A\}.
\]

\pdfbookmark[2]{Theorem 12.3}{res38}\hypertarget{hitres38}{}
\begin{statement378}[digit obstruction]

For \(9M\le c_D\log p\) one has \[
 H_p+\binom{n_p+2}{3}-\binom{n_p-s_p+2}{3}
 \ \ge\ (1-O_D(p^{-2/5}))\,3^{-9M}p^3 .
\] In particular if \(A\) is an asymptotic basis with \(\sum_{n\le x} f_3(n)^2\le Kx\) for all sufficiently large \(x\), then for fixed \(D,t\), uniformly in the chosen configuration, \[
  s_p\ge\left(\frac{2\,3^{-9M}}{(9K)^{1/3}}-o(1)\right)p .
\]

\end{statement378}

\noindent\emph{Proof.} Every target represented entirely by terms whose digits belong to \(U_p\) has digit vector in \(3U_p+\mathcal C_3\). Every term in a representation of an integer below \(p^3\) belongs to \(B_p\) by positivity. There are at most nine possible carry shifts, and \(3U_p\) is a union over at most \(M\) unordered choices of three curves. Apply (1) to this list with the carry shifts added to the offsets. At least the stated number of digit vectors remain. Each represents either a missing integer or one requiring a term outside \(U_p\). Each exceptional unordered multiset gives just one integer, regardless of the order or the carries. The number of such multisets is exactly the binomial difference. This proves the first assertion.

For the second assertion, \(H_p=O_A(1)\) and \[
 n_p^6\le 3p^3 E_3(B_p)
 \le 3p^3 \sum_{n\le 3p^3}f_3(n)^2\le9Kp^6 .
\] The binomial difference is at most \(s_p n_p(n_p+1)/2\). Substitution proves the claim. \qed

\par\smallskip\noindent\textbf{Consequences.} One may also include any fixed number of arbitrary affine planes in \(U_p\) in the second conclusion. Indeed if \(S\) is the subset of digits in one plane, then \[
 |S|^6\le p^2E_3(S)\le 27p^2 E_3(B_p)\le81Kp^5
\] by Lemma 12.1 and containment of its threefold sum in a plane. The additional points thus cost only \(O_K(p^{5/6})\) per plane. In particular planar curves are harmless at this scale.

If instead the number of allowed curves varies and \(s_p=O(p^{1-\alpha})\) for a fixed \(\alpha>0\), then \(t\gg_{D,K,\alpha}(\log p)^{1/3}\) for an asymptotic basis obeying the same energy estimate. For \(9M>c_D\log p\) this is immediate. Otherwise divide the first inequality by \(p^3\) and use \(n_p=O_K(p)\) to get \(3^{-9M}\ll p^{-\min(\alpha,3)}\), then take logarithms.

For a fixed example, one can choose any bounded list of affine images and dilations of \((t,t^3,t^7)\) at each prime, even with repetitions of the direction curve. A square-mean basis must keep a positive proportion of its initial segment outside every such list at every sufficiently large prime. The same argument does not give a lower bound on the energy of arbitrary sets of digit vectors that evade the indicated configurations. Establishing or excluding the unrestricted finite sets in \hyperlink{hitres37}{Proposition 12.2} remains the missing step.

\section{Covering thresholds in every order}\label{covering-thresholds-in-every-order}

There is a range in which the same argument works for all orders without a classification of collisions. The relevant degree is that of the tangent image, counted without the degree of the map onto it. A section with more than twice as many directions as there are summands always has an unused index when two descriptions are compared. A separate determinant calculation produces a fold in every dimension.

Fix \(r\ge3\), \(D\ge r\) and \(p>D^r\). A curve in this section is a geometrically integral closed affine curve \(X\subset\mathbb A^r\) over \(\mathbb F_q\) of degree at most \(D\). Write \(T_X\subset\mathbb P^{r-1}\) for its tangent directions. For the lower bounds assume \[
     T_X\text{ spans }\mathbb P^{r-1},\qquad d_X=\deg T_X\ge 2r+1. \tag{13}
\] There is no hypothesis relating two inputs. The maps to the direction curves can have arbitrary degree subject to the degree bound on \(X\). For example take the \(r\) coordinates with exponents \(1+aj\) for \(j=0,1,\ldots,r-2,2r+1\), with \(a\) a positive integer and \(D\ge1+(2r+1)a\). The first coordinate is \(t\). The direction coordinates, after diagonal rescaling, are the monomials in \(u=t^a\) with exponents \(j\). The parameter \(u\) is recovered by a ratio, and homogenization gives a base-point-free system of degree \(2r+1\). Thus \(d_X=2r+1\) and \(\delta_X=a\). The usual moment curve has \(d_X=r-1\) and lies outside (13).

\pdfbookmark[2]{Theorem 13.1}{res39}\hypertarget{hitres39}{}
\begin{statement387}[arbitrary orders]

Write \(N=D^r\) and \(c=(20rN\log D)^{-1}\). For \(1\le m\le c\log q\) and inputs satisfying (13), take any list of sets \(S_i=b_i+\sum_{j=1}^r X_{ij}(\mathbb F_q)\), with arbitrary offsets and repetitions. Uniformly in the list, \[
 \#\left(\mathbb F_q^r\setminus\bigcup_{i=1}^m S_i\right)
    \ge (1-O_{D,r}(q^{-2/5}))\,3^{-m}q^r .
\]

\end{statement387}

\pdfbookmark[2]{Theorem 13.2}{res40}\hypertarget{hitres40}{}
\begin{statement388}[matching orders]

For any one curve with spanning tangent directions, \(O_{D,r}((\log q)^{1/r})\) translates of its rational points have union \(A\) with \(rA=\mathbb F_q^r\) and \(E_r(A)\ll_{D,r}q^r(\log q)^2\) for sufficiently large \(q\). Conversely any covering union of whole rational point sets satisfying (13) requires \(\gg_{D,r}(\log q)^{1/r}\) curves and has \(E_r(A)\gg_{D,r}q^r(\log q)^2\). In particular the two orders of growth are optimal for translates of each individual curve satisfying (13).

\end{statement388}

The assertion of optimality concerns the powers of the logarithm. We make no assertion here of optimality of the base \(3\) in higher dimensions. The proof of \hyperlink{hitres39}{Theorem 13.1} uses the local arguments of Section 3, \hyperlink{hitres13}{Lemma 5.1}, Section 7 and the exchange in Section 11.1. It is independent of the low-degree case analysis of Sections 4 and 6 and the conic analysis in Section 11.2.

\subsection{Sections and a matrix calculation}\label{sections-and-a-matrix-calculation}

Put \(n=r-1\) and work over the algebraic closure \(k\). The degree calculation of Section 11.1 remains valid. On the smooth projective normalization the coordinate differentials lie in the canonical series twisted by twice the divisor at infinity. Removing their common zeros gives \(d_X\delta_X\le 2g-2+2D\le D(D-1)\). For the genus bound one can project generally to a plane. Indeed centers of codimension three meeting a given line have codimension two in the Grassmannian, by choosing the meeting point on that line. The secant family has dimension at most two and the tangent family dimension at most one. Thus a general center avoids the curve and its general tangents and identifies at most finitely many pairs of distinct points. The projection is generically separable and birational, giving the plane genus bound. The same argument with the normalization defect as in \hyperlink{hitres2}{Corollary 1.1} gives \(q+O_D(\sqrt q)\) rational affine points.

\par\smallskip\noindent\textbf{Hyperplanes.} The direction map is separable since \(d_X\delta_X<p\). Each \(T_X\) is reflexive. In a smooth affine chart with separating coordinate \(x\), some second derivative of the other coordinates with respect to \(x\) is generically nonzero. Otherwise at a general point all expansions in the local parameter \(x-x_0\) have zero coefficients of orders \(2,\ldots,p-1\) by differentiating twice. A hyperplane through the tangent would then meet the curve to order at least \(p>d_X\), an impossibility. At a general smooth point the hyperplanes through its tangent line for which the quadratic term vanishes form a proper linear subspace of that family. Hence the generic tangent hyperplane at that point has intersection multiplicity exactly two. This is precisely the nonflex condition of \cite[Section 2, immediately before Proposition 2.1]{E} in arbitrary ambient dimension. Apply \cite[Proposition 2.1 and Theorem 2]{E} to the reduced union of the distinct direction curves. Each component has a general tangent hyperplane simple away from its one double intersection, and the generic section has full symmetric action on its indices. A general tangent hyperplane also avoids the finite exceptional sets of Section 11.1. Indeed if all tangent hyperplanes contained a fixed point, every general tangent line would contain that point. Projection from it would have zero differential, whereas for a nonlinear curve the projection is nonconstant of degree at most \(d_X<p\) onto its image. This follows by taking a hyperplane section after projection and removing any base point.

\par\smallskip\noindent\textbf{Lifted pairs.} For a generic hyperplane \(H\) in \(\mathbb P^n\), retain the curves \(Z_T\) of Section 11.1. The incidence of two lifts with distinct images and a hyperplane through both is a projective space bundle of fiber dimension \(n-2\) over the distinct-image open of \(Z_T\times Z_T\). Its dimension is \(n\) and its map to the dual projective space has finite fibers since \(T\) spans. Thus it is dominant and irreducible, and over the transverse open it is finite étale after the same deletions as before. It follows that ordered pairs of lifts at different indices form one orbit, and their projections to \(Z_T\times Z_T\) are generic. At the generic tangent hyperplane one can vary the constant term in an affine equation, keeping the other parameters as coefficients. The contact equation has a nonzero second derivative. The local quadratic calculation of Lemma 11.2 therefore gives an involution matching the two fibers and fixing all others. Conjugation gives the prescribed exchange. The proof of Lemma 11.3 applies word for word to vector functions of length \(r\), using this incidence in place of the join.

\par\smallskip\noindent\textbf{Linear position.} The \(d_X\) intersections span \(H\). Otherwise another hyperplane cuts out the same divisor on the normalization, since the \(d_X\) points are distinct. The ratio of its section to the section defining \(H\) would be constant on the complete curve, contradicting nondegeneracy. Some \(n\) intersections are therefore independent in the vector space underlying \(H\). The symmetric action makes every \(n\) of them independent. Distinct direction curves have disjoint sets of indices in the generic section since their intersections are finite.

\pdfbookmark[2]{Lemma 13.3}{res41}\hypertarget{hitres41}{}
\begin{statement395}[choice of contacts]

In an \(n\)-dimensional vector space over a field of characteristic different from two, let each of \(n+1\) slots use a set of at least \(2n+1\) projective directions, any \(n\) independent. The sets are identical or disjoint in pairs. In each slot assign to each of its directions a nonzero matrix \(a vv^{\mathsf T}\) with \(v\) representing that direction. The assignments may vary with the slot. One can select distinct directions, one per slot, with nonsingular sum of the selected matrices.

\end{statement395}

\noindent\emph{Proof.} Choose \(n-1\) independent columns from the first \(n-1\) slots successively. At each stage the span already chosen contains fewer than \(n\) of the next set. A change of basis by congruence makes the partial sum \(\operatorname{diag}(d_1,\ldots,d_{n-1},0)\) with each \(d_i\ne0\). Discard from each remaining set the directions in the first \(n-1\) coordinates. This discards all earlier choices and leaves at least \(n+2\) options per slot. Normalize the remaining vectors to \((x,1)\) and \((y,1)\) with weights \(a(x)\) and \(b(y)\). Choose two distinct \(x,x'\) in the first set, then \(n\) distinct \(y\) in the second avoiding both. Their affine differences span the first \(n-1\) coordinates by independence.

Cauchy--Binet gives the determinant divided by \(a(x)b(y)\prod_i d_i\) as \[
        a(x)^{-1}+b(y)^{-1}+\sum_{i=1}^{n-1}(x_i-y_i)^2/d_i .
\] Indeed a maximal minor uses either one new column and all old ones, or both new columns and all old ones except \(i\), in which case the minor is \(\pm(x_i-y_i)\). If all choices failed, subtract the rows \(x,x'\) and then the columns \(y,y'\) of this displayed expression. The result is \[
      -2\sum_i(x_i-x'_i)(y_i-y'_i)/d_i=0
\] for all the chosen \(y,y'\). Spanning forces \(x=x'\), a contradiction. \qed

\subsection{A branch divisor for each sum}\label{a-branch-divisor-for-each-sum}

\par\medskip\noindent\textbf{Step 1. Finding the divisor.} Use the chart \(\ell=(s_1,\ldots,s_n,1)\) for the normal and \(H=\mathbb P(\ker\ell)\). For each slot and each available index fix any one lift to the input. In a local parameter \(t_j\) write the position as \(x_j\), the first \(n\) components of \(x'_j\) as \(v_j\), and \(l_j=\ell x_j''\). The equation \(\ell x'_j=0\) has simple root since the direction map is étale at that contact and the section is transverse. Thus \(l_j\ne0\). For the scalar critical value \(h=\ell(b+\sum_j x_j)\) differentiating this equation and \(h\) gives \[
  \partial_{s_i}t_j=-(v_j)_i/l_j,\qquad
  Y=b+\sum_j x_j=(\nabla h,h-s\cdot\nabla h),\qquad
  \operatorname{Hess}(h)=-\sum_j v_j v_j^{\mathsf T}/l_j .
\] Projection to the first \(n\) coordinates identifies \(\ker\ell\) with \(k^n\) after scalar extension to the incidence field. Lemma 13.3 applies because \(d_X\ge2n+3\). The chosen contacts give an invertible Hessian. The image closure \(B\) of \(Y\) on their integral incidence component has dimension \(n\) and dominant normal map, since \(\ell\,dY=0\) and the first \(n\) components have independent differentials.

\par\medskip\noindent\textbf{Step 2. Finiteness and residue fields.} Each competing addition map is dominant and generically separable. One can choose its \(r\) tangent vectors successively outside the preceding span. The product degree argument of 3.2a gives degree at most \(N<p\). For its graph over the product of the \(r\) smooth complete normalizations the proper boundary has dimension at most \(r-1\). If entry \(i\) has pole of order \(b\) with leading vector \(v\), the substitution in 3.1d, leaving the other \(r-1\) entries unchanged, adds \(-bcv\) to the limit. The vector \(bv\) is nonzero since \(b\le D<p\). Each boundary image component of dimension \(r-1\) is invariant under this line by 3.1f. Its normals lie in \(\ell(v)=0\), so it cannot be \(B\). A positive-dimensional fiber above the generic point of \(B\) would have closure of dimension at least \(r\) inside a proper closed subset of the graph. This proves finiteness nearby as in 3.2b. The degree formula in 3.2c makes all residue extensions separable and all indices tame.

\par\medskip\noindent\textbf{Step 3. The local index.} Write \(V=(v_1,\ldots,v_r)\) and \(L=\operatorname{diag}(l_j)\). Invertibility of \(VL^{-1}V^{\mathsf T}\) implies that \(V\) has rank \(n\) and that the line \(\ker V\) is nondegenerate for \(L\). Indeed its orthogonal complement is \(L^{-1}\operatorname{im} V^{\mathsf T}\), which intersects the kernel trivially by invertibility. The full derivative has this same kernel. Choose the first \(n\) outputs and a transverse parameter as local coordinates on the source. The last output paired with the fixed normal has second derivative \(w^{\mathsf T}Lw\ne0\) in the transverse parameter, where \(w\) spans the kernel. As in 3.2g, solve for the critical section, subtract its value and absorb the square root of the unit. This gives a transverse square and index two.

\par\medskip\noindent\textbf{Step 4. Separation.} A ramifying place above \(B\) has differential image equal to the tangent hyperplane to \(B\). In fact separability along the reduced divisor gives rank at least \(n\), and the pullback of its local equation has order greater than one. Consequently each moving entry is a contact at the same normal. The remaining entries, if any, are fixed normalized points with zero derivative, a finite set since the tangent map is generically defined. The two tuples have equal vector sums over this general normal. Compare them in the common lifted incidence field. Fixed positions enter as constants. Over any one \(T\) there are at most \(2r\) occupied indices in total. Lemma 11.3 with the vacant index shows that the vector difference at every index is constant. Each of the \(r\) selected, distinct indices has a nonconstant position and needs at least one opposing slot. This exhausts all \(r\) slots. Matching one position at each index forces equality up to translation, and then equality of the projected points.

For the last assertion a curve cannot be invariant by a nonzero translation. A line in that direction through a point on the curve would contain at least \(p>D\) distinct points of the curve by iteration. Choose a hyperplane through that line missing some point of the curve, possible since the curve is nonlinear. This contradicts the hyperplane degree bound. Hence a translation identifying two inputs is unique and descends by Frobenius. Collect translations into the offset, choose one representative per shape and merge descriptions with identical shape multiset and total offset. Equality of the matched positions now forces equality of the offsets. The only ramification left above \(B\) is from permuting identical slots in the chosen description. These permutations act freely at the distinct contacts. The quotient by them is étale there, and all the ramified points form one orbit. Tame inertia on the quotient is thus a single transposition, trivial on every other quotient. This uses the action on geometric points over the generic divisor, so the residue degrees have already been accounted for.

\par\medskip\noindent\textbf{Step 5. Averaging.} Every quotient is geometrically transitive because the source product is geometrically integral. Apply Lemma 5.1 with no protected actions. The probability of a simultaneous derangement on the ordered solutions is at least the corresponding quotient probability, hence at least \(3^{-m}\). Merging duplicates can only strengthen this estimate.

\subsection{Counting in dimension r}\label{counting-in-dimension-r}

Here we retain the hypotheses on the field and input curves but use only spanning of the tangent directions. For any list in the range of \hyperlink{hitres39}{Theorem 13.1} let \(\rho\) be the simultaneous derangement fraction on the ordered solutions in the arithmetic Frobenius coset. We verify that the omitted fraction \(\eta\) satisfies \[
 (1-\epsilon)\rho\le\eta\le\rho+\epsilon(1-\rho),
 \qquad \epsilon=O_{D,r}(q^{-2/5}).                                      \tag{14}
\]

\par\smallskip\noindent\textbf{Ordering and descent.} The degree of each map is at most \(N\) by Step 2. The complete ordering component in 7a now has dimension \(r\) and degree \(\Delta\le D^{rNm}\le q^{1/20}\). There are \(r\) curve factors for every labeled solution. All other conditions used before taking components are linear sections and open deletions. The degree of the projection to the target is \(|G_0|\) for the geometric splitting group, because the list generates the splitting field. The cycle matrices in 7b act on the label coordinates, fixing the \(r\) target coordinates. They give one geometrically integral twist of degree \(\Delta\) for every element of the arithmetic coset.

\par\smallskip\noindent\textbf{Exceptional loci.} As in 7c the extra-solution test for one description has degree at most \(D^{r(N+1)}\) before projection. Its image is contained in a proper hypersurface of at most that degree, using projection to one more coordinate than the image dimension on each component. Distinctness costs at most \(\binom N2\) differences per description. To test smoothness choose affine coordinates \(u,v_1,\ldots,v_{r-1}\) on each input with \(u\) separating. Each projection \((u,v_j)\) has an irreducible equation of degree at most \(D\) with generically nonzero \(v_j\) derivative by separability. Where the product of these derivatives is nonzero the gradients have rank \(r-1\) and cut out the tangent line. Indeed they annihilate the Zariski tangent space, whose dimension is at least one, so it is exactly one and the curve is smooth there. Their signed maximal minors give a tangent vector of degree at most \((r-1)(D-1)\) after returning to the original coordinates. The determinant of the \(r\) such vectors has degree at most \(r(r-1)(D-1)\) and is generically nonzero. Apply these tests to all labels. The actual tests are invariant under reordering, even if an auxiliary bounding polynomial is not. The total deleted set on each twist has at most \(O_{D,r}(m)\Delta q^{r-1}\) rational points by the degree bound of 7c.

\par\smallskip\noindent\textbf{Multiplicity and estimate.} At a surviving labeling, the formal solution over \(k[[u_1,\ldots,u_r]]\) for each entry is unique by the invertible derivative. All relations on the ordering component persist since the incidence is étale there and has a unique local component. Passing to the fraction field bounds the number of surviving labelings by \(|G_0|\) as in 7e. The reordering argument of 7f gives exactly this multiplicity across the twists for every retained target. The estimate \cite[Theorem 7.1]{CM} for \(q>2(r+1)\Delta^2\) bounds the relative error on each twist before deletion by \[
 (\Delta-1)(\Delta-2)q^{-1/2}+5\Delta^{13/3}q^{-1}.
\] The first term is at most \(q^{-2/5}\) and the second at most \(5q^{-47/60}\). Deletion costs \(O_{D,r}(m q^{-19/20})\). Summing the surviving lower estimates over the derangements and separately over the complement gives (14) after division by the common multiplicity. With Step 5 this proves Theorem 13.1. \qed

\subsection{Constructing a cover from one curve}\label{constructing-a-cover-from-one-curve}

The two stages of choosing shifts follow the construction of \cite[Section 2]{D} for a moment curve. For a general curve we prove the requisite joint estimate by separating the ramification of translated addition fields. We give the construction in full. It needs neither an identification of the geometric permutation group nor the high direction degree in (13).

\pdfbookmark[2]{Lemma 13.4}{res42}\hypertarget{hitres42}{}
\begin{statement412}[unramified intersection]

Over algebraically closed \(k\) of characteristic \(p\), a finite Galois extension of \(k(y_1,\ldots,y_r)\) of order prime to \(p\), unramified at all prime divisors of affine space, is trivial.

\end{statement412}

\noindent\emph{Proof.} Induct on \(r\), with the case of zero variables immediate. Set \(F=k(y_1,\ldots,y_{r-1})\), \(z=y_r\) and let \(L\) be the extension. Every finite place of \(F(z)\) over \(F\) comes from a primitive irreducible polynomial after clearing denominators, by Gauss's lemma. Its valuation ring is the localization at this affine prime. Thus the normalization over the affine \(z\)-line is finite étale. Let \(E\) be the relative algebraic closure of \(F\) in \(L\). It is finite separable over \(F\) since \(L/F(z)\) is finite separable, and normal by extending embeddings fixing \(z\). Over \(E\) the field \(L\) is regular, since \(E\) is relatively algebraically closed and \(L/E(z)\) is separable. The normalization over \(E[z]\) is still étale, since the constant extension is étale and the local ramification indices and residue extensions factor in the tower.

After extending \(E\) to its algebraic closure the cover is therefore connected and étale over the affine line. Its degree \(b=[L:E(z)]\) is prime to \(p\) and it is Galois, so any ramification at infinity is tame. Complete the normalized curve. Riemann--Hurwitz gives \(2g-2\le-2b+(b-1)=-b-1\), whence \(b=1\). Thus \(L=E(z)\). A ramified affine divisor of \(E/F\) would stay ramified on adjoining \(z\) with transcendental residue, since the Gauss valuation leaves the value groups unchanged on both sides. Residue inseparability is also excluded by the prime-to-\(p\) Galois order. Induction gives \(E=F\). \qed

\par\medskip\noindent\textbf{Step 1. A bounded exceptional polynomial.} Let \(X\) have spanning tangent directions, and write \(S=rX(\mathbb F_q)\). For the ordered map \(X^r\to\mathbb A^r\) choose a linear form in the source coordinates distinguishing the geometric generic solutions. This is possible over \(k\) by avoiding finitely many proper linear subspaces. Its values generate the extension by separability. Project to the sum coordinates and this form. The image closure is an irreducible hypersurface \(f(y,z)=0\) of degree at most \(N\), by the linear projection estimate of 7c. The leading coefficient in \(z\) times the \(z\)-discriminant is a nonzero polynomial of degree bounded in terms of \(N\), by the resultant formula. Outside its zero set the splitting field is unramified, since the roots form a finite étale cover there. This also holds if the geometric splitting field is trivial, when the exceptional polynomial can be taken to be one.

\par\medskip\noindent\textbf{Step 2. Many offsets from few translates.} Let \(t=\lceil L(\log q)^{1/r}\rceil\), with \(L\) fixed below. Choose \(u_1,\ldots,u_t\) independently and uniformly in \(\mathbb F_q^r\). Consider all \[
         M=\binom{t+r-2}{r-1}
\] multisets of \(r-1\) indices, and form the sums \(h\) of their offsets. The difference for any two distinct multisets is uniform since some integer multiplicity difference is nonzero modulo \(p\). With probability \(1-O_{D,r}(M^2/q)\) all these offsets are distinct and no two translated exceptional hypersurfaces share a component.

To justify the latter statement, factor the exceptional polynomial over \(k\). For any two nonconstant irreducible factors the translations identifying them must make the translated polynomials proportional. Their highest homogeneous parts fix the scalar whenever it exists. Comparing all coefficients now places the translation in the zero set of at least one nonzero polynomial of bounded degree. Otherwise every translation would identify the two zero sets and a nonempty proper subset of affine space would be translation invariant under all vectors. The polynomial zero bound on the grid \(\mathbb F_q^r\) works also for coefficients in \(k\). Sum over the bounded number of factor pairs and all pairs of multisets. Fix a successful choice and write \(H\) for its \(M\) offsets.

\par\medskip\noindent\textbf{Step 3. Product of geometric groups.} Intersect one translated geometric splitting field with the compositum of any preceding ones. At a divisor in its exceptional support the preceding fields are unramified, hence their compositum is unramified there by closure of finite étale algebras under tensor products and factors over the valuation ring. Elsewhere the new field is itself unramified. The intersection is Galois of order prime to \(p\), since its group is a quotient of the geometric group on at most \(N<p\) letters. Lemma 13.4 makes the intersection trivial. Induction gives the direct product of the geometric groups. This statement is over \(k\). Over the finite field any one lift of Frobenius times that product is the full set of independent choices from the projected cosets, regardless of the common constants.

\par\medskip\noindent\textbf{Step 4. The final translates.} Fix a lift \(\sigma\) of Frobenius in one factor. On its \(b\) ordered solutions the geometric group acts transitively because the source is geometrically integral. For uniform geometric \(g\) each letter \(x\) has \(gx=\sigma^{-1}x\) with probability \(1/b\) by the orbit-stabilizer formula. Summing over \(x\) gives mean one fixed letter for \(\sigma g\). As \(b\le N\), a fixed letter occurs with probability at least \(1/N\). By Step 3 the probability of no fixed letter in any of the \(M\) tests is at most \((1-1/N)^M\). We have \(M\to\infty\) and \(M=o(\log q)\), so (14) applies and gives \[
  1-|S+H|/q^r\le (1-1/N)^M+O_{D,r}(q^{-2/5})
                   \le \exp(-M/(2N))
\] for large \(q\). Indeed \((1-1/N)^M\le e^{-M/N}\) and \(q^{-2/5}e^{M/N}\to0\), so the ratio of the upper bound to \(e^{-M/(2N)}\) tends to zero. Now choose \(t\) independent uniform offsets \(w_j\). The expected number of points outside all \(S+H+w_j\) is at most \(q^r\exp(-tM/(2N))\). Since \(tM\ge t^r/(r-1)!\), choose \(L^r>2Nr(r-1)!\). This expectation is below one. Some choice covers, using as \(A\) the union of the translates of \(X(\mathbb F_q)\) by the \(u_i\) and \(w_j\). Each displayed target uses \(r-1\) summands from the first group and one from the second.

\par\medskip\noindent\textbf{Step 5. Energy and necessity.} For \(\xi\ne0\), the function \(\xi\cdot x\) on the complete normalization is nonconstant by spanning, with pole divisor of degree at most \(D\). Any pole has order less than \(p\), excluding the Artin--Schreier form \(g^p-g\) over \(k\). The sum of pole orders and the number of geometric poles are each at most \(D\). On the smooth projective model, summing off the poles, Bombieri's additive character estimate \cite[Theorem 5]{Bo} gives \[
   \left|\sum_{x\in X(\mathbb F_q)}
          \exp(2\pi i\,\operatorname{Tr}_{q/p}(\xi\cdot x)/p)\right|
         \ll_D\sqrt q .
\] The genus is bounded as above. Removing points above infinity and correcting the finite singular fibers changes the sum by \(O_D(1)\). Character orthogonality expresses \(E_r(X(\mathbb F_q))\) as \(q^{-r}\) times the sum of the \(2r\)th powers of the absolute values of these sums, including the zero frequency. The zero term contributes \(O_{D,r}(q^r)\) after normalization and so do all remaining terms together. The union inequality from Proposition 12.2 therefore gives \(E_r(A)\ll_{D,r}t^{2r}q^r\).

Conversely, for a union of \(s\) whole curves satisfying (13), \hyperlink{hitres39}{Theorem 13.1} forces \(\binom{s+r-1}{r}>c\log q\) if it covers by \(r\) summands. This holds after discarding duplicate curves. Choose \(\asymp_{D,r}(\log q)^{1/r}\) distinct curves among them. The normalization estimate and pairwise intersection bound in \hyperlink{hitres2}{Corollary 1.1} apply by the same plane projection in \(\mathbb P^r\). Their union has size \(\gg_{D,r}q(\log q)^{1/r}\). Cauchy--Schwarz gives \(E_r(A)\ge |A|^{2r}/q^r\), completing \hyperlink{hitres40}{Theorem 13.2}. \qed

\par\smallskip\noindent\textbf{Subsets and perturbations.} For a union \(U\) of \(t\) curves satisfying (13), let \(A\) be arbitrary of size \(a\), with \(s=|A\setminus U|\). Write \(M=\binom{t+r-1}{r}\). If \(M\le c\log q\), Theorem 13.1 gives \[
 |\mathbb F_q^r\setminus rA|+s\binom{a+r-2}{r-1}
 \ \ge\ (1-O_{D,r}(q^{-2/5}))3^{-M}q^r .
\] Indeed each new target outside \(rU\) requires one exceptional point and a multiset of \(r-1\) other points. In particular, with \(E_r(A)\le Kq^r\) one has \(a\le K^{1/(2r)}q\). For fixed \(t\), covering all but \(o(q^r)\) targets then requires \(\gg_{D,r,t,K}q\) exceptional points.

\subsection{Consequence for the integer problem}\label{consequence-for-the-integer-problem}

\pdfbookmark[2]{Corollary 13.5}{res43}\hypertarget{hitres43}{}
\begin{statement424}

Suppose that \(A\) is a positive integer asymptotic basis of order \(r\ge3\) with \(\sum_{n\le x}f_r(n)^2\le Kx\) for all sufficiently large \(x\). At each prime \(p\) choose any union \(U_p\) of \(t\) curves satisfying (13) in \(\mathbb F_p^r\), with \(D,t,r\) fixed. With \(M=\binom{t+r-1}{r}\) one has \[
 |d_p(A\cap[0,p^r))\setminus U_p|
 \ge\left(\frac{(r-1)!\,3^{-r^{r-1}M}}{(r^2K)^{(r-1)/(2r)}}-o(1)\right)p.
\]

\end{statement424}

\noindent\emph{Proof.} Put \(B=A\cap[0,p^r)\), \(n=|B|\) and let \(s\) be the left side. There are at most \(r^{r-1}\) carry shifts. Apply Theorem 13.1 to the list of all \(M\) sums with those shifts, which is in range for sufficiently large \(p\). All but \(O_A(1)\) of the missed digits correspond to integers represented using at least one of the \(s\) exceptional terms. Choosing one such term and an unordered multiset of \(r-1\) remaining terms gives at most \(s\binom{n+r-2}{r-1}\) integers. Also \(n^{2r}\le rp^r E_r(B)\le r^2 Kp^{2r}\). Substitute this bound into the binomial coefficient to obtain the assertion. \qed

This necessary condition is uniform over the positions, scales and specified curves at each prime. It still allows digit sets far from every such collection. In particular the logarithmic loss proved for covering unions in \hyperlink{hitres40}{Theorem 13.2} gives no universal loss for the unrestricted finite sets of \hyperlink{hitres37}{Proposition 12.2}.

\section{All direction degrees with birational direction maps}\label{all-direction-degrees-with-birational-direction-maps}

The bound \(d_X>2r\) in Section 13 guarantees an index unused by both competing tuples. We now replace it by a condition on the shapes with a common direction curve. This includes the least possible degree \(r-1\). At that degree a complete section can disappear from a count vector. Sections 14.1--14.4 control its effect on the other actions without classifying equal traces. Sections 14.6--14.8 refine this estimate, classify the coincidences and determine the union over all normalized parameters. The proof of Theorem 14.1 is independent of these refinements. In particular one can read the classification in Theorem 14.6 directly after Lemmas 14.3 and 14.4.

\pdfbookmark[2]{Theorem 14.1}{res44}\hypertarget{hitres44}{}
\begin{statement429}[all direction degrees]

Retain \(r\ge3\), \(p>D^r\), the curve hypotheses at the start of Section 13 and \(c=(20rD^r\log D)^{-1}\). Assume the direction images span, the direction maps are birational, and on each direction curve the positions of distinct shapes are linearly independent modulo constant vectors over \(k\). Then the conclusion of \hyperlink{hitres39}{Theorem 13.1} holds, without (13). The lower bounds in \hyperlink{hitres40}{Theorem 13.2}, the perturbation estimate and \hyperlink{hitres43}{Corollary 13.5} hold with this alternative hypothesis.

\end{statement429}

Here a shape is a translation class, with position viewed as a vector function on the normalization of its direction image. Combine translations into the total offset. Distinct descriptions have different multisets of shapes or different total offsets. We discard duplicates throughout. Call a description pure if it uses one shape \(r\) times. Let \(J_i=\prod_X S_{k_X}\) be the slot group for the multiplicities \(k_X\) in description \(i\). A decomposition is an orbit of this group on the generic ordered solutions.

\par\smallskip\noindent\textbf{A more precise bound.} Let \(u\) count pure descriptions, \(w\) descriptions with all shapes distinct, and \(I\) the remaining descriptions. Put \(a=1-1/r!\) and \(a_i=1-1/|J_i|\) for \(i\in I\). We will obtain an omitted fraction of at least \[
   (1-O_{D,r}(q^{-2/5}))\, a^u 3^{-w}
          \prod_{i\in I} a_i^{\gamma_i},                             \tag{15}
\] where \(\gamma_i=1/a\) for multiplicities \((r-1,1)\) and \(\gamma_i=1\) otherwise. One may take \(\gamma_i=1\) also when no pure description of direction degree \(r-1\) occurs. For order three Section 10 gives a better exponent in the exceptional case. In (15) each factor is at least \(1/3\), since \(a_i\ge1/2\), \(1/a\le6/5\) and \(2^6<3^5\).

\subsection{Making the contact choices}\label{making-the-contact-choices}

Set \(n=r-1\). The intersections of any one direction curve with a general hyperplane span the hyperplane, by Section 13.1. In particular \(d_X\ge n\). In fact \textbf{any} \(n\) different indices taken across the reduced union give independent columns in the hyperplane. To see this, prescribe how many are to come from each direction curve. A choice with these numbers can be made independent by picking successively outside the span of the columns already chosen, since every individual section spans. By \cite[Theorem 2]{E} the full product of symmetric groups on the distinct components acts. This moves that choice to every other choice with the same numbers. It preserves nonvanishing of the determinant. All reflexivity and separability checks used in Section 13.1 preceded the use of (13).

\par\smallskip\noindent\textbf{Repeated direction curve.} If two slots use one direction curve, double a contact there and choose different indices for all the other slots, avoiding the doubled index. This uses \(n\) distinct indices, so there is room. Whenever a shape occurs repeatedly, choose two slots of that shape for doubling. Make a separate choice for each repeated shape in turn. If all shapes are different, any pair on a common direction curve suffices.

The two matrices at the doubled index add to a nonzero matrix of rank one. For identical slots this uses odd characteristic. For distinct shapes, in the common parameter their derivatives are proportional, \(x'_Y=b x'_X\). Pairing the second derivatives with the normal removes the term \(b'x'_X\). The rank-one matrix for \(Y\) is therefore \(b\) times that for \(X\). Cancellation would give \(d(x_X+x_Y)=0\). Each coordinate of this sum has only poles of orders at most \(D<p\), so it is constant, contradicting independence. With \(n\) independent column lines the resulting matrix is nonsingular by congruence to an invertible diagonal matrix.

\par\smallskip\noindent\textbf{All direction curves different.} Fix one index for each of the first \(n-1\) slots. No option in either remaining slot lies in the span of these columns, by the joint independence above. The last two sets are disjoint. Normalize as in Lemma 13.3. The first of these slots has two choices and the other has \(n\) choices whose normalized affine differences span. The rectangular subtraction of Lemma 13.3 applies without discarding any options. It yields a nonsingular Hessian even for \(d_X=n\) in every slot.

All choices now give a hypersurface with dominant normal map and an index-two fold by Steps 1--3 of Section 13.2. Those steps use the direction degree cutoff only to produce the nonsingular contact choice, which has just been supplied.

\subsection{Which other tuples can ramify?}\label{which-other-tuples-can-ramify}

Compare with any ramified tuple over the same generic divisor. The boundary and residue arguments of Section 13.2 place both at the same generic normal. For shape \(X\) let \(c_{X,j}\) count the selected slots at index \(j\) on its direction curve and \(c'_{X,j}\) the competing moving slots. Entries with zero derivative are fixed positions and contribute constant vectors. Here is the comparison directly in the birational case. Each section index \(P_j\) determines one moving point on each shape over its direction curve \(T\). Differentiating the equality of critical values in the homogeneous normal coefficients gives equality of the two position sums, offsets included. The moving derivatives are killed by the normal, and the contact fields are separable by Section 13.1. Put
\[
 F_j(P)=\sum_{X:\,T_X=T}(c'_{X,j}-c_{X,j})x_X(P).
\]
By the product action of Section 13.1 we can exchange \(P_i,P_j\) while fixing all other indices on every component. Subtracting the exchanged equality gives
\[
 (F_i-F_j)(P_i)=(F_i-F_j)(P_j).
\]
The pair is generic on \(T\times T\). Indeed the incidence of two distinct smooth points and a hyperplane through them has projective fibers of dimension \(n-2\) over that open product, and dominates the dual space with finite generic fiber. Transitivity on ordered pairs gives this genericity for the chosen indices. Hence each coordinate of \(F_i-F_j\) is constant. This is the single-sheet case of Lemmas 11.2--11.3. It follows that each difference \[
            c'_{X,j}-c_{X,j}=e_X
\] is independent of \(j\). Indeed on each direction curve the linear combination of position functions obtained by subtracting the two indices is constant. Independence modulo constants forces its coefficients to vanish. These are integer equalities since the differences of differences have absolute value at most \(2r<p\).

\par\smallskip\noindent\textbf{Nonpure choices.} A selected shape using at most \(r-2\) slots leaves an index vacant. A shape occurring \(r-1\) times also leaves one vacant, because it was the doubled shape. Hence every \(e_X\ge0\), including for shapes not selected. The total slot budget gives \(\sum_X d_X e_X\le0\). All \(e_X\) vanish, no fixed positions occur, and the offset agrees. The ramified tuples are precisely the reorderings by \(J_i\). This also proves privacy for all-distinct descriptions, for which there is one ramifying tuple.

\par\smallskip\noindent\textbf{Pure choices.} For \(d_X\ge r\) the vacancy argument still applies. For \(d_X=n\) the selected counts are \((2,1,\ldots,1)\). A loss requires \(e_X=-1\). This leaves just one \(X\) at the doubled index and frees \(n\) slots. The trace of positions over the full section of \(T_X\) is nonconstant. Indeed general ordered \(n\) points of \(T_X\) determine their hyperplane and are generic on the product. More explicitly, the variety of independent \(n\)-tuples is open dense in that product, and its map to the dual space has finite fibers since \(T_X\) spans. Thus it dominates, and the generic section of degree \(n\) gives precisely these points. Varying one of them varies their position sum.

Fixed points alone cannot replace this nonconstant trace. Any positive \(e_Y\) uses at least \(n\) slots. Hence the only possible competing description has one \(X\) and \(n\) copies of a different \(Y\) of direction degree \(n\), using each of its indices once. Necessarily \(T_Y\ne T_X\). Otherwise cancellation of the remaining \(X\) would make
\(\sum_{j=1}^n(x_Y-x_X)(P_j)\) constant on a full section. The genericity on the product just proved lets us vary \(P_1\) with the other points fixed, forcing \(x_Y-x_X\) to be constant. This contradicts independence modulo constants on that direction curve. There are no fixed positions. In particular no other pure description interferes. For each such competitor all its ramifying tuples form at most one orbit of its slot group. If the competitor occurs, its scalar critical value, including the offset, equals the chosen one over the generic normal. The two Hessians consequently agree, so these tuples also give folds. This conclusion uses the equality in the separable incidence field, and makes no inference about a divisor from a single numerical normal.

\subsection{Permutations on orderings and decompositions}\label{permutations-on-orderings-and-decompositions}

Use the arithmetic and geometric groups \(G,G_0\) of the ordered lists from Section 7. The slot action on the generic ordered fiber is free since every equal-entry diagonal has dimension less than \(r\). It commutes with \(G\) because translating equal shapes to one representative is defined over the ground field, by uniqueness of translation. Each decomposition therefore carries a regular left \(J_i\) action. Its setwise stabilizer in \(G_0\) induces the full right regular group. Indeed let \(D_0=J_i x\) be the decomposition. Given \(y\in D_0\), transitivity on the ordered fiber supplies \(g\in G_0\) with \(gx=y\). Then \(gD_0=J_i y=D_0\). The induced group is transitive and lies in the centralizer of the regular left action. That centralizer is the regular right action, whose only transitive subgroup is the entire group.

\par\smallskip\noindent\textbf{Counting after residue field extension.}
At the chosen fold the specialized tuple \(u\) has stabilizer of order two in \(J_i\), generated by the swap \(\sigma_0\) of the doubled slots. Pass to the strict henselization at the generic point of the branch divisor. The residue extensions are separable by the degree bound of Section 13.2. Every geometric ramified point has the same normal. By Section 14.2 the moving indices and their multiplicities are prescribed for this description, and birationality gives just one point at each such index on its normalized shape. Thus the geometric ramified points for this description form exactly the orbit \(J_i u\). If \(e_v,f_v\) denote ramification index and residue degree before splitting, then
\[
  \sum_{v:\ e_v>1} f_v=|J_i u|=|J_i|/2.
\]
This counts embeddings even when one divisor accounts for several geometric points.

Each geometric fold has index two and gives two letters of the geometric generic fiber. The swap \(\sigma_0\) exchanges the two above \(u\), since the slot action on those letters is free. Transitivity on the specialized orbit now places all \(|J_i|\) moved letters in one decomposition. Label one letter over \(u\) by the identity and the others by left translation. Inertia commutes with the left action and sends the identity to \(\sigma_0\), so it acts by right multiplication by \(\sigma_0\) on that decomposition and fixes the others in this description. For nonpure choices Section 14.2 also excludes ramification on every other description. Tameness in the joint closure follows from the embedding into a product of symmetric groups on at most \(D^r<p\) letters.

By conjugating with the stabilizer and then moving to other decompositions, each chosen double supplies all transpositions of its factor on each decomposition separately. For nonpure repeated descriptions, doing this for each repeated shape gives the full right \(J_i\) on each decomposition, independently and fixing every other ordered action. All-distinct descriptions have separately supported transpositions and give the symmetric groups on the blocks of \hyperlink{hitres13}{Lemma 5.1}. Let \(K\subset G_0\) be the normal subgroup generated by these two types of nonpure elements and their arithmetic conjugates. It acts trivially on pure fibers. Its image on the other actions is the full product just described.

Let \(P\subset G_0\) be generated by the selected pure inertia elements and all their arithmetic conjugates. On the pure actions its image is \[
                \prod_{B} S_r ,
\] where \(B\) runs over all pure decompositions. Each generator is supported on exactly one such factor there, acting by a transposition. It may simultaneously act on nonpure fibers. By Section 14.2 this can occur only for a description of type \((r-1,1)\). On its \textbf{decompositions} a generator acts either trivially or by one transposition. In fact the \(r-1\) entries of the competing shape have different indices, so the slot action is free also at the ramifying tuple. The quotient is étale there and there is one ramifying point of index two on the quotient. Conjugation preserves this description. This is where one must distinguish the two actions of the same inertia element.

\subsection{Conditioning on the pure descriptions}\label{conditioning-on-the-pure-descriptions}

We give the finite probability argument explicitly. Take \(g\) uniform on the arithmetic Frobenius coset, \(h\) uniform in \(P\), and \(k'\) uniform in \(K\), independently. The product \(k'hg\) is still uniform on the coset. For fixed \(g\), let \(F(g)\) count all pure decompositions fixed setwise by \(g\). On each such decomposition \(hg\) is a uniform right permutation, independently. An ordering is fixed exactly when this permutation is the identity. Thus the event \(E\) that all pure actions are deranged has probability \(a^{F(g)}\) for fixed \(g\). Conditional on \(E,g\), the pure coordinates of \(h\) remain independent. Each coordinate is uniform either on \(S_r\) or on \(S_r\) with one value deleted.

\par\smallskip\noindent\textbf{Effect on one nonpure description.} For \(i\in I\) let \(f_i(hg)\) count its decompositions fixed by \(hg\). Partition the set of its decompositions into \(P\)-orbits and let \(b_i(g)\) count the orbits fixed setwise by \(g\). The partition is \(G\)-invariant since \(P\) is normal. We claim \[
                \mathbb E_h[f_i(hg)\mid E,g]\le \gamma_i b_i(g).
\] Only fixed orbits matter. A singleton contributes one. For a nonsingleton fixed orbit \(C\), the image of \(P\) on \(C\) is \(S_C\) because it is transitive and generated by transpositions. Let \(P_0\) be the kernel of the action on all pure orderings. Its image on \(C\) is normal in \(S_C\). If nontrivial it is transitive, since the natural symmetric action admits no nontrivial invariant partition. Conditional on any pure coordinates, \(h\) ranges uniformly over a coset of \(P_0\). Each letter then has probability \(1/|C|\) to be fixed by \(hg\), giving mean one.

Otherwise the action factors through the displayed product of pure groups. Some single factor maps onto \(S_C\). Indeed a generator projecting to a transposition on \(C\) has only one nonidentity pure coordinate. The image of that factor is normal in \(S_C\) and contains a transposition, hence is all of \(S_C\). Hold the other coordinates fixed. Before the deletion, the chosen factor makes the permutation on \(C\) uniform, with expected fixed count one. Removing at most one value of \(S_r\) raises any nonnegative mean by a factor at most \(1/a\). This proves the claim, including two-letter orbits and nonfaithful quotients. Nonsingleton orbits arise only in the exceptional multiplicity case.

\par\smallskip\noindent\textbf{Two applications of convexity.} For each all-distinct description \(j\) let \(f_j(g)\) count fixed blocks of Lemma 5.1. The group \(P\) is trivial on that action. Conditional on \(h,g\), averaging over \(k'\) gives a lower bound \[
       {\bf1}_E\,3^{-\sum_j f_j(g)}\prod_{i\in I} a_i^{f_i(hg)}
\] by the independent actions of \(K\). Average over \(h\) conditional on \(E,g\) and multiply by the conditional probability of \(E\). Convexity of the exponential and \(\log a_i<0\) give the lower bound \[
        a^{F(g)}\,3^{-\sum_j f_j(g)}\prod_{i\in I} a_i^{\gamma_i b_i(g)} .
\] Finally average over \(g\). For every description each of its indicated partitions is geometrically transitive, so its mean number of fixed parts is one by the coset calculation of Lemma 5.1. In particular \(\mathbb E F=u\). A second application of convexity gives (15) after (14). The remaining conclusions follow from the counting arguments of Sections 13.4 and 13.5, which only use the omission estimate after that point. \qed

\subsection{The moment curve and changes of frame}\label{the-moment-curve-and-changes-of-frame}

\pdfbookmark[2]{Corollary 14.2}{res45}\hypertarget{hitres45}{}
\begin{statement454}

Let \(X(t)=(t,t^2,\ldots,t^r)\) with \(p>r^r\). Take arbitrary invertible affine images of \(X\) such that whenever two are translates of scalar multiples of one another they are already translates. \hyperlink{hitres44}{Theorem 14.1} applies to all their mixed sums with repetitions and offsets. For a single frame the least number of translates for a covering union has order \((\log q)^{1/r}\) and the least energy of such a union has order \(q^r(\log q)^2\).

\end{statement454}

\noindent\emph{Proof.} The direction image is a rational normal curve of degree \(r-1\). The parameter is recovered by a ratio in standard coordinates. On a common direction normalization \(\mathbb P^1\), each position function has a single pole, corresponding to its parameter infinity. If two poles coincide the parameters differ by an affine change. Using the same parameter the two vector derivatives are proportional, have maximum degree \(r-1\), and have no common zero within either vector of polynomials. Their proportionality factor is therefore constant, since its numerator and denominator can have no finite root. Integration in degrees less than \(p\) gives a scalar multiple plus translation. The hypothesis identifies the shapes. Thus distinct shapes have distinct poles, and comparison at each pole gives independence modulo constants. Apply Theorems 14.1 and 13.2. \qed

In particular for \(r\ge4\) take any nonzero coefficients \(a\) and the family \((t,at^2,t^3,\ldots,t^r)\). A scalar relation with parameter translation first forces the parameter shift to vanish by comparing the linear term in the quadratic coordinate. Comparing the cubic and quartic then forces the scalar to have both square and cube one. Thus it is one and the coefficients agree. At order three the two signs of \(a\) can give homothetic curves. The restriction in \hyperlink{hitres45}{Corollary 14.2} is substantive. For translates of a single standard moment curve the logarithmic orders were already obtained in \cite{D}. The role of this corollary is to allow different affine frames in a single deterministic list.

\subsection{The omission factor from marking one entry}\label{matching}
For an integral curve \(X\) with birational direction map, say that \(X\) is \emph{minimal} if its direction curve spans \(\mathbb P^n\) and has degree \(n=r-1\). Work first over the algebraic closure. Write \(S_X\) for the closure of the sums of \(n\) points of \(X\). We use the symmetric power of a dense smooth open in \(X\) to parametrize unordered tuples. In this subsection all isomorphisms of covers are over the generic point of the target.

\pdfbookmark[2]{Lemma 14.3}{tracelemma-book}
\begin{tracelemma}[The trace of a minimal section]
Let $X\subset\mathbb A^r$ be geometrically integral, with a birational tangent-direction map onto a nondegenerate curve of degree $n=r-1$. Assume the general hyperplane section of that curve is transverse. The unordered addition map $\operatorname{Sym}^n X\dashrightarrow S_X$ is birational. The Gauss map of $S_X$ to the dual projective space of directions has rational inverse
\[
  \tau_X(\ell)=\sum_{i=1}^n x_i(\ell),
\]
where the summands are the positions corresponding to the section $\ell=0$.
\end{tracelemma}
\begin{proof}
Restrict to a smooth open of the normalization on which the direction map is an isomorphism onto its image open. Independent ordered $n$-tuples of directions form a nonempty dense open. Sending a tuple to its span has finite fibers since the direction curve spans all of projective space. Both spaces have dimension $n$, so this map is dominant. A generic hyperplane has precisely $n$ distinct contacts, and their unordered set is determined over its function field by the finite separable incidence algebra. Taking the unordered tuple descends because all its entries are permuted under the Galois action. Its position sum is the coordinatewise field trace.

The ordered sum has differential of rank $n$ on this open. Its image is therefore an integral hypersurface. At a general smooth image point its tangent space is exactly the span of the tangent columns. Recover the normal from that space. The section by this normal is the entire original set of $n$ directions, so its inverse positions recover the unordered tuple. The two compositions are identities as rational maps. In particular there is no purely inseparable ambiguity. The same construction inverts the Gauss map. The maps descend to the ground field whenever the input is defined there.
\end{proof}

\pdfbookmark[2]{Lemma 14.4}{marklemma-book}
\begin{marklemma}[Marking]
Suppose two distinct minimal shapes $X,Y$ satisfy
$\ell\tau_X(\ell)-\ell\tau_Y(\ell)=\ell v$ identically for a constant vector $v$. Then $S_X=S_Y+v$. For any offset $b$, the cover of decompositions of the sum $X+nY+b+v$ is generically isomorphic over the target to the pure $rX+b$ decomposition cover with one entry marked.
\end{marklemma}
\begin{proof}
Use all $r$ homogeneous coefficients of the normal, on the open cone over the dual space. The derivations extend uniquely to the separable contact field. For each moving position $x_i$, its derivative is tangent to $X$, so $\ell\,dx_i=0$. Differentiating gives $\tau_X-\tau_Y=v$. Take closures and apply Lemma 14.3.

An element of the mixed decomposition consists of $x\in X$ and an unordered $n$-tuple on $Y$. Replace the latter by the unique unordered tuple on $X$ whose sum is its sum plus $v$. Keep $x$ as the marked entry. Subtract $v$ to invert the operation. The total target is unchanged. All constructions are over the ground field for rational representatives and offsets. This is a statement about unordered tuples. A rational unordered tuple can have nonrational entries.
\end{proof}

\paragraph{Which descriptions are matched?}
We match a pure description \(rX+b\) to a mixed description \(X+nY+c\) when \(X,Y\) are distinct minimal shapes and
\[
       \ell\cdot \tau_X(\ell)+\ell\cdot b
        =\ell\cdot \tau_Y(\ell)+\ell\cdot c
\]
identically. Representatives and offsets are fixed as at the start of this section. A mixed description has at most one pure partner. Its singleton identifies \(X\) and the identity determines \(b\). Section 14.2 shows that pure inertia can act on a nonpure description only in such a match. In fact the pure tuple contains a full section and one additional \(X\) at the doubled index. The competitor retains precisely that additional position. Cancel it from the two sums to get the identity above. In the opposite direction the marking construction works for every match, whether or not a specific inertia generator was chosen for it.

\pdfbookmark[2]{Proposition 14.5}{markedbound}
\begin{markprop}[Matched descriptions]
Under the hypotheses of Theorem 14.1, index pure descriptions by \(j\). Write \(I_j\) for the set of nonpure descriptions matched to \(j\), and \(I_0\) for the unmatched nonpure descriptions with a repeated shape. Let \(w\) count descriptions with all shapes distinct. For a permutation \(\sigma\), write \(\operatorname{fix}(\sigma)\) for its number of fixed letters. Put
\[
 a_i=1-|J_i|^{-1},\quad t_j=\prod_{i\in I_j}a_i,\qquad
 \Psi_r(t)=\frac1{r!}\sum_{\substack{\sigma\in S_r\\\sigma\ne1}}
 t^{\operatorname{fix}(\sigma)} ,
\]
where $J_i$ permutes equal slots. The simultaneous derangement proportion in the arithmetic Frobenius coset is at least
\[
             3^{-w}\prod_{i\in I_0}a_i\ \prod_j\Psi_r(t_j).
 \tag{16}
\]
The omitted fraction is at least (16) times \(1-O_{D,r}(q^{-2/5})\).
\end{markprop}
\begin{proof}
Choose $g$ uniformly in the coset, $h$ in the subgroup generated by pure inertia and its conjugates, and $k$ in the corresponding nonpure subgroup, independently. The product $khg$ is uniform. The projection from Section 14.3 of the pure subgroup gives independent uniform right permutations $\sigma_B$ on the pure decompositions $B$ fixed setwise by $g$. On a pure decomposition that is moved there is no fixed ordering. Identify a pure decomposition with the orderings of its $r$ entries. An ordering is fixed precisely for $\sigma_B=1$, because the right action is regular. On the set of marks the corresponding permutation acts on just the $r$ entries. To see this, identify an ordering with a bijection from the slot indices to the entries and forget the order of slots $2,\ldots,r$. Only the entry of slot one remains, and transporting the ordering transports this entry. This gives the natural action on $r$ letters, up to the choice of inverse in the convention for right actions.

The independence needed here is conditional on the pure action. For every nonpure choice, Section 14.2 uses linear independence modulo constants on \emph{each} direction curve to force \(e_X=0\) for every shape. Thus, even for two matches to the same pure description, the inertia at the chosen nonpure divisor acts on just one description. Within it, Section 14.3 places a transposition on one decomposition alone. Conjugating by its stabilizer supplies the corresponding factor of the right regular group there, and conjugating by elements moving that decomposition supplies separately supported copies elsewhere. Repeating for every repeated shape generates the direct product. Uniform measure on \(K\) projects to uniform measure on this product because all fibers of the group homomorphism have equal size.

The isomorphism in Lemma 14.4 uses rational representatives and offsets, so it commutes with the arithmetic group \(G\), including Frobenius. On a matched description every generator of \(K\) acts within decompositions or acts trivially. Hence \(khg\) and \(hg\) induce the same permutation of its decompositions. In particular all matches to the same pure description see the same fixed marks above \(B\). What varies independently is the permutation of the orderings inside each such marked decomposition.

By marking, the number of fixed mixed decompositions above $B$ for each matched description is exactly $\operatorname{fix}(\sigma_B)$. For a moved $B$ it is zero. Conditional on $hg$, the independent right actions of $k$ on each fixed mixed decomposition avoid a fixed ordering with probability $a_i$. Thus averaging the indicator of $\sigma_B\ne1$ times $t_j^{\operatorname{fix}(\sigma_B)}$ gives $\Psi_r(t_j)$ for that $B$. The nonpure subgroup fixes the pure actions, so this calculation multiplies over the fixed $B$.

On unmatched repeated descriptions the pure subgroup acts trivially on decompositions. Each fixed decomposition contributes $a_i$. For distinct shapes the private symmetric groups in Lemma 5.1 contribute at least $1/3$ per fixed block. Indeed the derangement probabilities on sizes $b\ge2$ start with $1/2,1/3$ and their usual recurrence forms convex combinations of the preceding two. Their independent support follows from the construction of the subgroup \(K\) in Section 14.3.

Finally the expected number of setwise fixed decompositions or blocks in each transitive geometric action is one, also in an arithmetic coset. For each letter the fraction of elements returning its prescribed image is the reciprocal of the orbit size. Sum over letters. Apply Jensen to the exponential of the sum of the logarithms of the factors times these counts. No independence of these counts across descriptions is required. Apply (14) to obtain the assertion over the finite field.
\end{proof}
Put $a=1-1/r!$. Each of the $r$ letters is fixed by $(r-1)!$ permutations, giving $r!$ fixed letters in total. Removing the identity deletes $r$ of them. Conditional on a nonidentity permutation the expected number of fixed letters is therefore $(r!-r)/(r!-1)$. Jensen's inequality for $x\mapsto t^x$ gives
\[
 \Psi_r(t)\ge a\, t^{(r!-r)/(r!-1)}\quad(0<t\le1).
\]
For a matched description this improves the exponent \(1/a\) in (15). At \(r=3\), the two nonidentity rotations have no fixed letters and each of the three transpositions fixes one. Consequently \(\Psi_3(t)=(2+3t)/6\) and a single match gives \(\Psi_3(1/2)=7/12\). This agrees with the common cubic calculation in Section 7.

\paragraph{Checking the sign of the offset.}
Take $X=(t,t^2,\ldots,t^r)$ and change the last entry to $t^r+\lambda t$ for $Y$. In the sum of $n$ copies let $m_i$ be the power sums and $m_r=F(m_1,\ldots,m_n)$. Truncate all formal series modulo $z^{r+1}$. The coefficient of degree $r$ in $\exp(\sum_{j=1}^r(-1)^{j-1}m_j z^j/j)$ vanishes since there are only $n$ variables. The terms involving $m_n,m_r$ are $(-1)^{n-1}m_1m_n/n+(-1)^{r-1}m_r/r$. Thus $F$ is affine in $m_n$ with slope $rm_1/n$. The graph for $Y$ is the graph for $X$ translated by $-(n\lambda/r)e_n$, so the compensating mixed offset is $b+(n\lambda/r)e_n$. The two hypersurfaces have the same Gauss map after this translation. Lemma 14.3 identifies the inverse Gauss maps, so the resulting traces give a match in every order.

\subsection{Classification of coincident minimal traces}\label{traceclass}
For background on traces over moving linear sections in the classical complex setting, see Griffiths \cite{Griffiths}. Here we sum the coordinate functions of the position vector over a hyperplane section of the direction curve. Our argument uses pole orders on the dual projective space and also applies in the stated positive characteristics.

The preceding estimate needs only the existence of an identification by marking. We now determine which curves yield such an identification through a trace coincidence. The argument extends Lemma 2.3 from plane conics to rational normal curves in any dimension.

Work over an algebraically closed field of characteristic zero or $p>D^r$, for integral affine curves of degree at most $D$, $r\ge3$. Require that each map to its tangent-direction curve is birational and each image is nondegenerate of minimal degree $n=r-1$ in $\mathbb P^n$. Write $[\,\,]_{>0}$ for the strictly positive powers in a Laurent expansion at infinity.

\hypertarget{minimal-poles}{}\paragraph{Polar divisor of a minimal trace.}
For a position function \(x\) on the smooth model of a minimal shape \(X\), let \(b_P\) be the maximum of zero and the pole orders of its coordinates at the point corresponding to direction \(P\). Write \(P^\vee\) for the hyperplane of normals through \(P\). The polar divisor of the vector trace, using the maximum order among its coordinates, satisfies
\[
 \operatorname{Pol}(\tau_X)=\sum_{b_P>0} b_P P^\vee,
 \qquad \deg X=\sum_{b_P>0} b_P .
\]
Consequently two minimal shapes with traces differing by a constant vector have the same degree. If they also have the same direction curve, they are translates.

\begin{proof}
A nondegenerate degree-\(n\) curve in \(\mathbb P^n\) is a rational normal curve. On its normalization the hyperplane bundle of degree \(n\) has at least \(n+1\) independent sections. Subtracting \(n-1\) points leaves a degree-one bundle with at least two sections. Their nonconstant ratio has degree one. Hence the model is \(\mathbb P^1\), and the complete system of degree \(n\) gives the embedding. The birational direction map identifies the smooth projective model of \(X\) with this curve.

The incidence of section points over the dual space is proper with finite fibers, hence finite \cite{Fin}. Away from the finitely many \(P^\vee\) in the formula, every position coordinate is regular on the incidence. Its field trace is integral over each local ring of the base there and belongs to that ring by normality. This includes sections with multiple roots.

At the generic point of \(P^\vee\), a binary form of degree \(n\) has a simple zero at \(P\), with its other roots simple and away from all position poles. In a local parameter \(z\) centered at \(P\) the equation is \(a_0+a_1z+\cdots+a_nz^n=0\), with \(a_0\) a uniformizer and \(a_1\) a unit. After completion the root reducing to zero has order one since \(a_0=-z(a_1+\cdots+a_nz^{n-1})\). A coordinate with pole order \(b_P\) therefore contributes a pole of precisely that order. The other roots contribute integral terms and cannot cancel it.

A general affine linear combination of the coordinates has pole divisor \(\sum b_P[P]\), since at each pole only a proper linear condition cancels the leading term. Its zeros count the degree of the projective closure by a general hyperplane section, using birationality. This proves both formulas. Finally, if the directions agree, any general \(n\) points form a full section. Fix \(n-1\) points in the constant trace difference and vary the last. The two positions then differ by a constant.
\end{proof}

\pdfbookmark[2]{Theorem 14.6}{traceform}
\begin{tracethm}[Normal form for a trace coincidence]
Suppose $\ell\cdot(\tau_X-\tau_Y)$ is linear in the homogeneous normal coefficients. Either $X$ and $Y$ are translates or, up to a common invertible linear transformation and individual translations, their parametrizations can be written as follows.
\[
 X(t)=(t,t^2,\ldots,t^r),\qquad Y_j(s)=[g(s)^j]_{>0}\quad (1\le j\le r),
 \qquad g(s)=s+\sum_{i=1}^{r-2}c_i s^{-i}.
 \tag{17}
\]
Conversely every pair in (17) has constant vector trace difference. Uniqueness with the first curve fixed and the second taken up to translation is treated in Theorem 14.8.
\end{tracethm}

\begin{proof}
\textbf{1. The direction curves.}
Lemma 14.4 turns the scalar identity into a constant vector trace difference by differentiation. The \hyperlink{minimal-poles}{polar divisor argument} shows that the direction curves are rational normal and that equality of those curves gives translates. Assume henceforth that the direction curves are distinct.

\textbf{2. Each pole has order at least $n+1$.}
At a pole of the position vector take a projective parameter $z$ vanishing there. In a suitable vector basis the differential is
\[
 dx=(1,z,\ldots,z^n)f(z)\,dz .
\]
If the vector pole order is $b$, then $b\le D$ because a general linear coordinate has this pole and total pole degree at most $D$. Hence $f$ has pole order $b+1$. Vanishing of residues of all exact differentials eliminates its coefficients of $z^{-1},\ldots,z^{-n-1}$. Therefore $b\ge n+1$.

\textbf{3. Poles identify common marked directions.}
Equality of the two trace polar divisors identifies their supporting hyperplanes and multiplicities. Duality recovers \(P\) from \(P^\vee\), so the two direction curves pass through exactly the same marked pole directions with matching orders \(b\).

\textbf{4. Contact length.}
Near a marked direction choose an affine chart and one coordinate separating both branches. Write the two directions as $(1,z,G(z))$ and $(1,w,H(w))$, where the last entries are vectors of length $n-1$ with zero constant term. Write a general nearby hyperplane as $(a,1,u)$, using independent indeterminates $u_i$. Set $a=-z-u\cdot G(z)$. The corresponding second parameter satisfies
\[
       w+u\cdot H(w)=z+u\cdot G(z).
\]
It is a series of order one over $k(u)$ since both linear coefficients are units. In the transverse parameter \(a\) the remaining roots give integral traces. Substitution of \(a=-z-u\cdot G(z)\) preserves integrality because this series has order one. Thus $X_1(z)-Y_1(w)$ is integral in $z$. Its coefficients can be differentiated in $u_i$ while holding $z$ fixed. As $Y_1'$ has pole order $b+1$ (the first direction coordinate is a unit), one obtains $w_{u_i}=O(z^{b+1})$. Differentiating the equation yields
\[
 G_i(z)-H_i(w)=(1+u\cdot H'(w))w_{u_i}=O(z^{b+1}).
\]
Substitution first gives $w-z=O(z^{b+1})$ and then $G_i(z)-H_i(z)=O(z^{b+1})$ for each $i$. The branches share a length-$b+1$ subscheme, by reducing their graph ideals modulo $z^{b+1}$.

\textbf{5. Only one pole is possible.}
We need the uniqueness part of the scheme-theoretic Castelnuovo theorem of Eisenbud and Harris \cite{EH}. We give the argument for this case using the Gale pairing of Eisenbud and Popescu \cite[Section 4]{EP}. Suppose two rational normal curves contain a common scheme \(Z\) of length \(n+3\), possibly concentrated at one point. Choose parameters \(t,s\) on the two lines with infinity off \(Z\). Its coordinate algebra is
\[
 A=k[t]/(F)=k[s]/(G),\qquad \deg F=\deg G=n+3 .
\]
Write \(U_t^j=\langle 1,t,\ldots,t^j\rangle\subset A\), and likewise for \(s\). Trivialize \(\mathcal O_Z(1)\) once. Both embeddings use complete linear series, so the subspace of restrictions of ambient linear forms is
\(V=u U_t^n=v U_s^n\) for units \(u,v\in A\).

Let \(L_t\) extract the coefficient of \(t^{n+2}\) in the reduced representative. The pairing \(L_t(ab)\) is perfect, since multiplying a nonzero polynomial of degree \(j\) by \(t^{n+2-j}\) detects its leading coefficient. The annihilator of \(U_t^n\) is \(U_t^1\) by degree and dimension. The analogous functional \(L_s\) is \(L_t(w\,\cdot)\) for some \(w\in A\). Multiplication by a nonunit on a finite-dimensional algebra has nonzero kernel. Any element of that kernel pairs to zero with all of \(A\) under \(L_s\), so perfection forces \(w\) to be a unit. Computing the annihilator of \(V\) under \(L_t\) twice gives
\[
                  u^{-1} U_t^1=w v^{-1} U_s^1 .
\]
Write \(1=q_0(a+bt)\) and \(s=q_0(c+dt)\) with \(q_0=u^{-1}vw^{-1}\). The two linear polynomials are independent and \(a+bt\) is a unit. Thus \(s=(c+dt)/(a+bt)\) is a fractional linear change on all of \(Z\). Under this change \(U_s^n=(a+bt)^{-n}U_t^n\), since substitution acts invertibly on binary forms of degree \(n\).

After reparametrizing, the two embeddings agree on the same subscheme of the parameter line. Their homogeneous coordinate lists on it differ by a unit \(h\) with \(hU_t^n=U_t^n\). In particular \(h\in U_t^n\). If its degree were \(j\ge1\), the product \(ht^{n+1-j}\) would have degree \(n+1\) without reduction, a contradiction. Hence \(h\) is constant. Restriction of polynomials of degree at most \(n\) to \(Z\) is injective, so the two curves coincide.

Each marked point gives length \(b+1\ge n+2\) by Steps 2 and 4. Two such points, or one with \(b\ge n+2\), give a common scheme of length \(n+3\) by truncation. This contradicts distinctness. Nonconstancy gives at least one pole, so there is exactly one and \(b=n+1=r\).

\textbf{6. Polynomial parts.}
With those poles at infinity both maps are vector polynomials of degree $r$. Their nonconstant coefficient vectors form bases because the derivatives span and the integers through $r$ are units. Normalize $X$ to the moment curve. Along the common polar hyperplane let $T,S$ denote the escaping parameters on $X,Y$, respectively. Both have simple poles. Work over the generic residue field, extending it if necessary to split the regular contacts. Since the other positions are integral,
\[
                        T^j-Y_j(S)=O(1)\qquad(1\le j\le r).
\]
Expand in $1/S$. Choose the Laurent root $g_0(S)=Y_r(S)^{1/r}$ whose leading term agrees with $T$. Such a root exists by the formal implicit function theorem. Its coefficients are in $k$, since its leading coefficient is a root in $k$ and all successive equations have unit derivative. The quotient $(T^r-g_0^r)/(T-g_0)$, interpreted as a polynomial, has pole order $r-1$ since its leading coefficient is $r$ times a nonzero $(r-1)$st power. The bounded difference of the $r$th powers therefore shows $T-g_0=O(S^{1-r})$. Multiplication by the analogous quotient for $j\le r$ gives $T^j-g_0^j=O(S^{j-r})$. Thus $Y_j(S)$ and $g_0(S)^j$ have identical positive parts for every $j$. An affine change of $S$ normalizes the linear and constant terms of $g_0$ to $S$ and zero. Terms of degree $\le1-r$ cannot affect a positive part through power $r$. Translating the positions separately gives (17).

\textbf{7. Converse.}
The derivative of an omitted constant vanishes, so $Y'(S)=g'(S)X'(g(S))+O(S^{-2})$. The $j$th positive part is monic of degree $j$, so the coefficient change from the moment curve is triangular and invertible. Both direction maps are rational normal embeddings, with only the common position pole at infinity. Along its dual hyperplane choose a generic normal $\ell$ with $\ell Y'(S)=0$ for the escaping parameter $S$. Its last coefficient has order one in $1/S$ and its penultimate coefficient is a unit. Write $F(t)=\ell X'(t)$. We have $F(g(S))=O(S^{-2})$. Of the $r-1$ roots of $F$ exactly one, $T$, escapes. Indeed reduction of the section gives a simple point at infinity and $r-2$ finite simple points. In the factorization of $F(g(S))$ the leading coefficient has order one and the $r-2$ factors from finite roots each have order $-1$. With $\operatorname{ord}(1/S)=1$ this gives
\[
          2\le 1-(r-2)+\operatorname{ord}(g(S)-T),
\]
where an identically zero difference has infinite order. Therefore $g(S)-T=O(S^{1-r})$. It follows that $X_j(T)-Y_j(S)=O(1)$ for every $j$. The difference of vector traces has no divisorial poles, and hence is constant on the normal projective dual space.
\end{proof}

\paragraph{Example in order four.}
For \(g(s)=s+c_1/s+c_2/s^2\), formula (17) gives
\[
 \begin{aligned}
 Y(s)&=(s,s^2,s^3+3c_1s,s^4+4c_1s^2+4c_2s),\\
 \tau_X-\tau_Y&=(0,4c_1,3c_2,8c_1^2).
 \end{aligned}
\]
To compute the constant it suffices to take the normal selecting the fourth coordinate. The derivative polynomial for \(X\) has the triple root zero. For \(Y\) its monic form is \(s^3+2c_1s+c_2\). Write \(p_i\) for the Newton sums of these roots. Then
\[
 (p_1,p_2,p_3,p_4)=(0,-4c_1,-3c_2,8c_1^2).
\]
The fourth coordinate changes on substituting the parametrization. In fact
\[
 \tau_Y=(p_1,p_2,p_3+3c_1p_1,p_4+4c_1p_2+4c_2p_1)
       =(0,-4c_1,-3c_2,-8c_1^2).
\]
Subtracting from \(\tau_X=0\) gives the displayed difference. The specialization is valid with multiplicities since these sums are polynomial in the coefficients of a monic polynomial. The classification takes place over the algebraic closure. A simultaneous change of frame over the finite ground field is not required.

\pdfbookmark[2]{Corollary 14.7}{markedexact}
\begin{markcor}[One pure sum and all its matches]
Retain \(r\ge3\), the input degree bound \(D\) and \(p>D^r\) of Section 13. Take a pure sum \(rX+b\) with \(X\) an affine image of the moment curve. Add \(m\) distinct descriptions matched to it in the sense of Section 14.6, and no others. No additional independence assumption is needed. With the original degree bound the formula below holds for \(m+1\le \log q/(20rD^r\log D)\). In fact it holds throughout the larger or equal range
\[
 m+1\le \frac{\log q}{20r^{r+1}\log r}.
\] The omitted fraction is
\[
 \Psi_r(t)+O_{D,r}(q^{-2/5}),\qquad
 t=\left(1-\frac{1}{(r-1)!}\right)^m,\qquad
 \Psi_r(t)=\sum_{i=0}^r\frac{(t-1)^i}{i!}-\frac{t^r}{r!}.
\]
For \(r=4\) the limiting fractions for \(m=0,1,2\) are \(23/24\), \(119/144\) and \(3769/5184\), respectively.
\end{markcor}
\begin{proof}
First use only the direction curves. Each partner is minimal with birational direction map. Lemma 14.4 gives a constant vector trace difference with \(X\), hence also between any two partners by subtraction. On a common direction curve any general \(r-1\) points are a full section. Varying one point while fixing the others would make the two shapes translates. With fixed representatives the matching identity then forces equal offsets. This contradicts distinctness, and the definition of a match already excludes translates of \(X\).

Each direction curve thus carries just one nonconstant position function. This proves the independence required in Theorem 14.1. Applying its counting argument and (14) with bound \(D\) gives the first range. For the sharper range use the \hyperlink{minimal-poles}{polar divisor formula}. The moment curve has one position pole of order \(r\). The same is true of every partner because their trace polar divisors agree. Each therefore has degree \(r\), and we may apply (14) with \(D\) replaced by \(r\). Neither range requires the normal form in Theorem 14.6. For pairs supplied directly by (17), its converse verifies the match with the corresponding offset and \(p>r^r\) suffices.

Newton's identities recover one unordered geometric tuple from the \(r\) power sums of the pure description, since \(p>r\). Thus there is exactly one pure decomposition and it is always fixed setwise. In the proof of Proposition 14.5 there are no unmatched factors and no need for convexity. The geometric subgroup on that decomposition produces a uniform permutation in \(S_r\). Each fixed letter gives a marked decomposition in every mixed description. The independent right actions have order \((r-1)!\) on each such decomposition. Hence the coset proportion is exactly \(\Psi_r(t)\).

Expand \(t^{\operatorname{fix}(\sigma)}\) in powers of \(t-1\). The mean of \(\binom{\operatorname{fix}(\sigma)}i\) is \(\binom ri(r-i)!/r!=1/i!\), by specifying a fixed subset pointwise. Removing the identity gives the last term in the formula. Both inequalities of (14) now apply.
\end{proof}

In particular, if \(m\) tends to infinity within the stated range, the omitted fraction tends to \(\sum_{i=0}^r(-1)^i/i!\), the derangement proportion on \(r\) letters. A target whose pure decomposition has no rational entry has no rational mark. No number of these matched descriptions can supply such a mark on the common open set.

The supplementary file \texttt{trace.py} computes the two traces by Newton sums using independent formal coefficients through order eight. The file \texttt{marked.py} independently enumerates the fixed-letter distribution through order nine and checks the polynomial expression for \(0\le m\le5\).

\paragraph{Direct counts in dimension four.}
Take the pure sum \(4X\). For \(j=1,\ldots,m\), change the last coordinate of the moment curve to \(s^4+4js\), obtaining \(Y_j\). Add the sums \(X+3Y_j+3je_3\). The offset follows from Section 14.6. The table reports the fraction of all targets missed by the list, rounded to six places.
\[
\begin{array}{rccc}
\toprule
p & m=0 & m=1 & m=2\\
\midrule
257&0.957354&0.823675&0.723094\\
263&0.957376&0.823735&0.723265\\
307&0.957514&0.824093&0.723606\\
401&0.957707&0.824652&0.724502\\
\midrule
\text{Limit} & 23/24&119/144&3769/5184\\
\bottomrule
\end{array}
\]
The computation in \texttt{matched\_four.cpp} uses the equations of the curves directly. Translating all four parameters by \(u\) sends a moment vector \(v\), with \(v_0=4\), to the vector with entries
\(\sum_{i=0}^k\binom ki u^{k-i}v_i\) for \(1\le k\le4\). This is also the transformation of every mixed target including its offset. The three extra linear terms contribute \(12ju\) to the last coordinate, exactly \(4u\) times the offset \(3j\) in the third. Hence every orbit meets \(v_1=0\) once. Enumerate \(a\le b\le c\) using integer representatives in \([0,p-1]\), set the singleton parameter equal to \(-a-b-c\), and mark the resulting three-coordinate targets. Multiplication of the number of unmarked targets by \(p\) gives the full count. For instance the entry \(p=401,m=1\) comes from \(21\,322\,998\,159\) missed targets. For \(p=5,7,11,13,17\) a separate enumeration without centering gives the same counts. These finite examples illustrate the formulas at field sizes far below the uniform asymptotic range.

\paragraph{Changing the offset.}
To test a match with \(c_1\ne0\), take the pure sum with zero offset and one mixed sum from (17). Use \(c=(1,0)\) in order four and \(c=(1,2,3)\) in order five. Compare the matching offset \(v=\tau_X-\tau_Y\) with \(v+e_r\), where \(e_r\) is the last coordinate vector. In order five the fourth and fifth coordinates of \(Y\) give, by the same Newton calculation,
\[
 v=(0,6c_1,6c_2,14c_1^2+4c_3,30c_1c_2).
\]
The entries below count targets missed by both sums. Each row uses the same curves in both columns.
\[
\begin{array}{rrr@{\quad}r}
\toprule
 r&p&v&v+e_r\\
\midrule
4&61&11\,313\,923&11\,083\,314\\
4&101&85\,416\,711&83\,744\,459\\
5&31&26\,972\,303&26\,913\,100\\
5&43&138\,943\,086&138\,677\,953\\
\bottomrule
\end{array}
\]
The program \texttt{matches.cpp} enumerates the \(r-1\) partner entries as multisets and varies the singleton freely, without centering. The changed offset breaks the matching identity for this pure sum. The finite counts give no limiting law for that case.

\subsection{The exact union of matched sums}\label{fullpartners}

Fix \(r\ge3\), \(n=r-1\), \(p>r\) and \(X(t)=(t,\ldots,t^r)\). For \(\mathbf c=(c_1,\ldots,c_{r-2})\in\mathbb F_q^{r-2}\) use \(g\) and \(Y=Y_{\mathbf c}\) from (17), and put
\[
  v(\mathbf c)=\tau_X-\tau_Y,\qquad
  U_{\mathbf c}=X(\mathbb F_q)+nY_{\mathbf c}(\mathbb F_q)+v(\mathbf c).
\]
Here \(nY_{\mathbf c}(\mathbb F_q)\) is an \(n\)-fold sumset. We fix the pure offset at zero, so the offset of the mixed description is \(v(\mathbf c)\). The vector is constant by Step 7 of Theorem 14.6, which for these explicit polynomials uses only \(p>r\). Indeed their directional sections are complete binary forms of degree \(n\), and their leading derivative coefficients use only the units \(1,\ldots,r\). The zero parameter gives \(U_{\mathbf 0}=rX(\mathbb F_q)\). When \(r=3\) this is the family of Proposition 7.3 with \(\lambda=3c_1\).

In the polynomial-part convention for Faber polynomials \cite[Section 1]{Faber}, write \(F_j=[g^j]_{\ge0}\). Then \(Y_j=F_j-F_j(0)\). This is a formal Laurent calculation. No analytic continuation or univalence is required.

For a target \(z=(z_1,\ldots,z_r)\), let \(P_z\) be the unique monic polynomial of degree \(r\) whose roots, counted with multiplicities, have power sums \(z_1,\ldots,z_r\). Newton's identities define a bijection over \(\mathbb F_q\) since \(p>r\).

\pdfbookmark[2]{Theorem 14.8}{allmarks-book}
\begin{allmarks}[Exact coverage and multiplicity]
We have \(v_1=0\), and \(\mathbf c\mapsto (v_2,\ldots,v_{r-1})\) is a polynomial automorphism. In the fixed coordinates the \(q^{r-2}\) parameter vectors give distinct shapes up to translation. Moreover
\[
 \bigcup_{\mathbf c} U_{\mathbf c}
 =\{z\in\mathbb F_q^r:P_z\text{ has a root in }\mathbb F_q\}.
\]
For each rational root \(x\) of \(P_z\), exactly \(q^{-1}\binom{q+n-1}{n}\) parameter vectors admit a representation with singleton \(X(x)\). This counts parameters once for that root, irrespective of its multiplicity. The number of omitted targets is
\[
                 \sum_{i=0}^{r}(-1)^i\binom qi q^{r-i}.
\]
For the fixed moment curve and \(p>r\), the parameters exhaust the pure description and all its matches in the sense of Section 14.6, after collecting translations into offsets. Here the partner is geometrically integral with birational direction map onto a nondegenerate curve of degree \(n\). No separate degree bound on the partner is needed. Distinct descriptions need not have distinct rational images.
\end{allmarks}

\begin{proof}
\textbf{Recovering the parameters.}
Specialize the normal to the last coordinate. The contacts are the roots of the monic polynomial \(Y_r'(s)/r\). Trace sums specialize with multiplicities by Newton's identities since the leading coefficient stays nonzero. For \(X\) all these roots are zero. Write \(a_j\) for the coefficient of \(s^{n-j}\) in \(Y_r'/r\). In \(g^r\) a factor \(c_i s^{-i}\) lowers the degree by \(i+1\) relative to a leading factor. Hence \(a_1=0\) and, for \(2\le j\le n\),
\[
 a_j=(r-j)c_{j-1}+\text{a polynomial in }c_1,\ldots,c_{j-2}.
\]
Indeed there are \(r\) choices for one drop of size \(j\), and differentiation multiplies by \((r-j)/r\). The \(j\)th power sum of the roots is \(-ja_j\) plus a polynomial in the earlier coefficients. All lower terms of \(Y_j\) use only \(c_1,\ldots,c_{j-2}\), because the term of degree zero was deleted. Subtracting the trace of \(Y\) yields
\[
 v_1=0,\qquad v_j=j(r-j)c_{j-1}+B_j(c_1,\ldots,c_{j-2})
 \quad(2\le j\le n).
\]
Each diagonal coefficient is invertible. Successive substitution proves the automorphism assertion. If two curves differ by a translation, their first coordinates force the parameters on the two lines to differ by an additive constant. The second coordinates are both the square of the parameter, so comparison of linear terms forces this constant to vanish. Evaluation at zero then kills the whole translation, and equal traces recover equal parameters.

\medskip\noindent\textbf{From generic traces to every target.}
Let \(S_X\) be the geometric sum of \(n\) copies of \(X\), and likewise for \(Y\). For \(X\) the first \(n\) coordinates determine the unique unordered geometric multiset of parameters by Newton's identities. The last coordinate is polynomial in the first \(n\). Thus the image is already a closed graph, including at repeated roots. The same holds for \(Y\) since its coordinates form a unit lower triangular linear change of the moment coordinates. The trace images are dense in these graphs by Lemma 14.3, or directly because a general \(n\)-tuple on the direction curve is a complete hyperplane section. Consequently
\[
                         S_Y+v(\mathbf c)=S_X
\]
as closed graphs. A representation with singleton \(X(x)\) therefore implies \(P_z(x)=0\), even at exceptional targets.

\medskip\noindent\textbf{Lifting a prescribed root.}
Conversely fix \(x\in\mathbb F_q\) with \(P_z(x)=0\). The vector \(w=z-X(x)\) lies on \(S_X\) by removing this one root. Choose any rational multiset \(y_1,\ldots,y_n\) of field elements with sum \(w_1\). Solve
\[
                 w_j=\sum_{i=1}^{n} Y_{\mathbf c,j}(y_i)+v_j(\mathbf c),
                  \qquad 2\le j\le n.
\]
At each step the sum uses only earlier coefficients, and the offset supplies the nonzero diagonal coefficient \(j(r-j)\). There is exactly one solution \(\mathbf c\) over \(\mathbb F_q\). The last equation follows from the closed graph identity. Two distinct multisets cannot give the same parameter, since for fixed \(\mathbf c\) the first \(n\) coordinates determine the multiset. Translating every element by \(a\) shifts its sum by \(na\), so all \(q\) sums occur equally often. This proves the multiplicity. Inclusion--exclusion over possible roots gives the omission formula because vanishing at \(i\) specified distinct field elements leaves \(q^{r-i}\) monic choices for \(i\le r\).

\medskip\noindent\textbf{Exhaustion with the first curve fixed.}
For \(p>r^r\), the polar divisor calculation below gives degree \(r\) for every partner, so Theorem 14.6 applies with \(D=r\). We give a direct proof for \(p>r\) that avoids the comparison between two unknown curves.

Work over \(k=\overline{\mathbb F}_q\). Let \(Y\) be a partner in the stated class. Its smooth projective model is the direction curve, a rational normal curve by the first paragraph of the \hyperlink{minimal-poles}{polar divisor proof}. Its hyperplanes cut out the complete system of binary forms of degree \(n\). The general section therefore has simple roots. Over the resulting separable contact field the differentiation in Lemma 14.4 gives \(\tau_X-\tau_Y\) constant: the normal kills each differential of a moving position. This argument requires no degree bound on \(Y\).

The polar divisor formula of Section 14.7 also applies here. Indeed, at the generic hyperplane through a position pole \(P\), exactly one section point approaches \(P\), with local parameter of order one. All other positions are regular there. A coordinate with maximal pole order thus retains that order in the trace, even if the order is divisible by \(p\). Away from these hyperplanes the finite incidence gives integral traces. Since \(X\) has just one pole of order \(r\), at the direction of the last coordinate axis, \(Y\) has just one pole of order \(r\) at that same direction. In particular \(\deg Y=r\).

Choose a parameter on the model of \(Y\) with this pole at infinity. Its coordinates are polynomials of degrees at most \(r\). At the generic point of the common polar hyperplane, let \(T,S\) denote the parameters of the two escaping section points. Both have simple poles. All other contacts contribute integral terms, so
\[
                   T^j-Y_j(S)=O(1) \qquad (1\le j\le r),
\]
where \(O(1)\) denotes integrality in the transverse valuation. The first equation forces \(Y_1\) to have degree one. Using it as parameter gives \(T=S+O(1)\). Hence \(Y_r\) is monic of degree \(r\). Translate the parameter to kill its coefficient of degree \(r-1\), possible since \(p>r\). This preserves \(T=S+O(1)\).

There is a unique formal root \(g_0(S)=Y_r(S)^{1/r}=S+O(S^{-1})\) with leading coefficient one, obtained by solving for the unit part at infinity with derivative \(r\). The polynomial
\(\sum_{i=0}^{r-1}T^{r-1-i}g_0^i\)
has leading term \(rS^{r-1}\). Factoring \(T^r-g_0^r=O(1)\) gives \(T-g_0=O(S^{1-r})\). Thus \(T^j-g_0^j=O(S^{j-r})\) for \(j\le r\), so \(Y_j\) and \(g_0^j\) have the same strictly positive powers of \(S\). Truncation of \(g_0\) after \(S^{2-r}\) leaves these powers unchanged. This is precisely (17) up to a translation of \(Y\).

\medskip\noindent\textbf{Descent of the normalized representative.}
Write the resulting partner as \(Y=Y_{\tilde{\mathbf c}}+w\). If \(Y\) is defined over \(\mathbb F_q\), applying Frobenius gives another such expression. Uniqueness of the normalized parameter and triviality of the translation stabilizer force both \(\tilde{\mathbf c}\) and \(w\) to be Frobenius fixed. Projection onto the first coordinate inverts the parametrization of \(Y_{\tilde{\mathbf c}}\) over \(\mathbb F_q\). Thus
\[
 Y(\mathbb F_q)=\{Y_{\tilde{\mathbf c}}(s)+w:s\in\mathbb F_q\}.
\]
For pure offset zero, the matching identity gives the mixed offset \(v(\tilde{\mathbf c})-nw\), cancelling the \(n\) translations in the sum. The resulting rational sumset is exactly \(U_{\tilde{\mathbf c}}\). A common pure offset just translates the whole union.
\end{proof}

\pdfbookmark[2]{Corollary 14.9}{fewmarks-book}
\begin{fewmarks}[How many partners attain the full union?]
Include the pure sum and let \(M_r(q)\) be the least number of additional descriptions from the preceding family giving its full union. For \(p>r\) put
\[
 B=\binom{q+n-1}{n},\quad d=B/q,\quad N=q^{n-1}-1,\quad u_0=q^n-B.
\]
While \(u_j>0\), set
\[
 u_{j+1}=\left\lfloor u_j\left(1-\frac{d}{N-j}\right)\right\rfloor,
 \qquad L=\min\{j:u_j=0\}.
\]
Then
\[
 M_r(q)\le L\le \lfloor n!\,n\log q\rfloor+1\quad(p>r),\qquad
 M_r(q)\asymp_r\log q\quad(p>r^r,\ q\text{ sufficiently large}).
\]
Moreover for \(p>r^r\), set \(c_r=(20r^{r+1}\log r)^{-1}\) and \(\eta_r=-c_r\log(1-1/n!)\). For any \(m\) distinct nonzero parameters, with no logarithmic restriction, the fraction omitted by their descriptions together with the pure sum is
\[
                 \Psi_r\bigl((1-1/n!)^m\bigr)+O_r(q^{-\eta_r}).
\]
The shorter range of Corollary 14.7 has the stronger error term.
\end{fewmarks}
\begin{proof}
\textbf{A finite greedy bound.}
Call \(w\in S_X(\mathbb F_q)\) covered by \(\mathbf c\) if \(w\in nY_{\mathbf c}(\mathbb F_q)+v(\mathbf c)\). There are \(q^n\) such graph points. The zero parameter covers exactly \(B\) of them, one per multiset by Newton's identities. Every graph point is covered by exactly \(d\) parameters, by the lifting argument of Theorem 14.8 applied to \(z=w+X(0)\) with prescribed root zero. Thus the \(u_0\) remaining points have all their \(d\) choices among the \(N\) nonzero parameters.

After \(j\) distinct nonzero choices, let \(a_j\) graph points remain uncovered. Each still has all \(d\) choices available. Among the \(N-j\) unused parameters some parameter therefore covers at least \(\lceil a_j d/(N-j)\rceil\) remaining points. Choose it. Since the recurrence is monotone in the number of uncovered points, \(a_j\le u_j\) by induction until coverage. It stops no later than step \(N-d+1\), since then the last multiplier is zero. Also \(d/N\ge B/q^n\ge 1/n!\), whence \(u_j\le q^n e^{-j/n!}\) up to termination. This proves the stated bound on \(L\).

For any target \(z\) in the full union, take a rational root \(x\) of \(P_z\). The residual \(z-X(x)\) is one of the covered graph points. Restoring \(X(x)\) represents \(z\) in the corresponding selected description. Covering the whole graph is sufficient even when different roots could cover the same target.

\medskip\noindent\textbf{Necessity for large fields.}
For the lower bound, the omitted fraction for the full family is \(\Psi_r(0)+O_r(q^{-1})\) by Theorem 14.8. For \(m+1\le c_r\log q\), Corollary 14.7 gives \(\Psi_r(t)+O_r(q^{-2/5})\), with \(t=(1-1/n!)^m\). In the permutation average for \(\Psi_r(t)-\Psi_r(0)\), retain just the permutations with one fixed letter and one cycle on the remaining letters. Choose the fixed letter in \(r\) ways. Starting the cycle at the least remaining letter leaves \((r-2)!\) orders for the others. Each such permutation contributes \(t\) before division by \(r!\). Since \(1-1/n!\ge 1/2\), we obtain
\[
 \Psi_r(t)-\Psi_r(0)
 \ \ge\ \frac{r(r-2)!}{r!}\,t
 \ =\ \frac{t}{r-1}
 \ \ge\ \frac{q^{-c_r\log 2}}{r-1}.
\]
Since \(c_r\log 2<2/5\), this exceeds the combined errors for large \(q\). Such a list cannot attain the full union.

\medskip\noindent\textbf{Arbitrary list lengths.} For the last assertion, first take \(m=0\). Newton's identities distinguish all multisets of \(r\) field elements, so the pure sum omits a fraction
\[
 1-q^{-r}\binom{q+r-1}{r}=1-\frac1{r!}+O_r(q^{-1})
 =\Psi_r(1)+O_r(q^{-1}).
\]
Choose \(Q_0(r)\) large enough that Corollary 14.7 applies in its stated range and \(c_r\log q\ge2\) whenever \(q\ge Q_0(r)\). For \(q<Q_0(r)\) both fractions under comparison lie in \([0,1]\), so their difference in absolute value is at most \(1\le Q_0(r)^{\eta_r}q^{-\eta_r}\), uniformly in \(m\).

Now let \(q\ge Q_0(r)\) and \(m\ge1\). Set \(m_0=\lfloor c_r\log q\rfloor-1\ge1\). If \(m\le m_0\), use Corollary 14.7 directly. Otherwise the omitted fraction lies between that for the full family and that for any \(m_0\) of the chosen partners together with the pure sum. For \(0\le z\le1\), the permutation expression gives \(0\le\Psi_r(z)-\Psi_r(0)\le z\). Now
\[
       (1-1/n!)^{m}\le (1-1/n!)^{m_0}\ll_r q^{-\eta_r},
       \qquad 0<\eta_r\le c_r\log2<2/5 .
\]
Both endpoints and the asserted main term are within \(O_r(q^{-\eta_r})\) of \(\Psi_r(0)\).
\end{proof}

\paragraph{Size of the asymptotic range.}
The proof excludes \(m+1\le c_r\log q\) for sufficiently large \(q\). The range can include even \(m=0\) only when
\[
 \log_{10}q\ge 20r^{r+1}\log_{10}r.
\]
The right side is about \(772.94\) at \(r=3\) and \(12\,330.19\) at \(r=4\). This condition alone does not ensure that the asymptotic errors are small. In the unrestricted estimate \(\eta_3\approx3.89\times10^{-4}\) and \(\eta_4\approx6.42\times10^{-6}\), so the error bound gives little numerical precision at small field sizes. For \(r=3\), Proposition 7.3 and \(\lambda=3c_1\) give the sharper result for \(p>3\),
\[
 (1/2-o(1))\log_2 q\le M_3(q)+1\le \lceil\log_2 q\rceil+1.
\]

\paragraph{Finite checks.}
The file \texttt{partners.py} checks the trace recurrence and compares every target with the rational-root criterion at orders three through five. The independent check \texttt{extension\_field.py} uses \(\mathbb F_{25}=\mathbb F_5[u]/(u^2-2)\). For \(r=3,4\) it enumerates the translated sums of \(r-1\) partners and tests every monic polynomial and every possible singleton by direct evaluation, including at repeated roots. The program \texttt{finite\_partners.py} checks the prime-field cases including \(p=r+1\) at orders four and six. The multiplicity column counts parameters for a specified rational root, including the zero parameter when admissible. These checks use only \(p>r\) and do not test the large-characteristic asymptotic.
\[
\begin{array}{rrrrrr}
\toprule
 r&q&\text{Parameters}&\text{Multiplicity}&\text{Covered}&\text{Missed}\\
\midrule
 3&25&25&13&10\,425&5\,200\\
 3&31&31&16&19\,871&9\,920\\
 4&5&25&7&420&205\\
 4&7&49&12&1\,582&819\\
 4&11&121&26&9\,471&5\,170\\
 4&25&625&117&247\,975&142\,650\\
 5&7&343&30&11\,095&5\,712\\
 6&7&2\,401&66&77\,658&39\,991\\
\bottomrule
\end{array}
\]
For comparison, the following bounds count additional descriptions beyond the pure sum. The program tests the minimum by taking unions of target sets in increasing order of the number of partners. A dash means that the minimum was not computed.
\[
\begin{array}{rrrrr}
\toprule
 r&q&\lfloor n!\,n\log q\rfloor+1&L&M_r(q)\\
\midrule
 3&31&14&7&3\\
 4&5&29&10&4\\
 4&7&36&15&6\\
 4&11&44&22&\text{--}\\
 5&7&187&59&\text{--}\\
 6&7&1\,168&231&\text{--}\\
\bottomrule
\end{array}
\]

In order three the full-family count reduces to \((q^3-q)/3\) as in Proposition 7.3. At higher orders polynomials without a rational root can be reducible. These statements concern the specified descriptions. Additional sums formed by mixing different partners need not obey the root criterion.

\section{Cyclic bases, carries and the size of the exceptional set}\label{cyclic-bases-carries-and-the-size-of-the-exceptional-set}

Let \(r\ge2\) and \(s\ge1\) be fixed integers. Put \(b=sp\), \(m=b^r\) and \(C=\mathbb Z/m\mathbb Z\). Map a residue \(u\) to \(\pi(u)\) by taking its \(r\) base-\(b\) digits in increasing order of significance and reducing each modulo \(p\). Each digit residue has \(s\) lifts in \([0,b)\), so every vector has \(s^r\) preimages. Use nonnegative integral multiplicities, so a tuple of entries is counted with the product of their multiplicities. For a multiset \(A\) in \(C\) write \(B=\pi_* A\) for its pushforward, retaining multiplicities. Let \(L=r^{r-1}\).

\pdfbookmark[2]{Proposition 15.1}{res46}\hypertarget{hitres46}{}
\begin{statement459}[cyclic energy comparison]

One has \[
 E_r(A)\le L E_r(B),\qquad E_r(B)\le Ls^r E_r(A).
\] If \(rA=C\) in support, then \(r\,\operatorname{supp}(B)+\mathcal C_r=\mathbb F_p^r\), with the carry shifts of Section 12.

\end{statement459}

\noindent\emph{Proof.} Write \(u\) for the cyclic sum of a tuple and \(v\) for its vector sum. Adding digits with \(c_0=0\) gives \(0\le c_i\le r-1\) since \(r(b-1)+r-1=rb-1\). Discard the last carry modulo \(b^r\). As \(p\) divides \(b\), \[
             \pi(u)=v+(0,c_1,\ldots,c_{r-1})\pmod p.
\] This gives coverage by lifting a target to \(C\). Form the matrix \(M_{u,v}\) counting the tuples jointly by both sums. Each row has support at most \(L\), each column at most \(Ls^r\). The energies are the sums of squares of row sums and column sums respectively. The sum of squares of the entries is bounded by either energy. Cauchy--Schwarz within each row or column proves both inequalities. No second factor for the number of possible carries is needed. \qed

\pdfbookmark[2]{Corollary 15.2}{res47}\hypertarget{hitres47}{}
\noindent The equivalence below is a special case of \cite[Section 1]{Transfer}. We include the proof to show precisely how the carry set of Proposition 15.1 enters the passage to vector spaces.

\begin{statement461}[unrestricted finite criteria]

At a fixed order \(r\), existence of the integer basis of \hyperlink{hitres37}{Proposition 12.2} is equivalent to existence for every sufficiently large modulus \(m\) of a cyclic basis of order \(r\) with \(E_r=O(m)\). It is also equivalent to the latter property just for \(m=(sp)^r\) for a fixed \(s\) along primes of bounded geometric spacing as in \hyperlink{hitres37}{Proposition 12.2}. The energy constant is uniform in the modulus within the chosen family. The conversion may depend on \(r,s\), the input energy bound and the fixed spacing bounds.

\end{statement461}

\noindent\emph{Proof.} For an integer basis with the mean-square bound \(Kx\), project its elements below \(2m\) to residues with multiplicity. All residues are covered by the represented interval \([m,2m)\) for large \(m\). Each cyclic sum collects at most \(2r\) possible integer sums below \(2rm\), so Cauchy--Schwarz gives energy at most \(4r^2Km\). Dropping multiplicities can only decrease the energy. The all-moduli condition implies the subsequence condition. Conversely apply Proposition 15.1 on the indicated subsequence. The energy of the pushforward is \(O_{r,s}(p^r)\), with the given uniform constant understood. Drop multiplicities and take the union of the at most \(L\) translates by \(\mathcal C_r\). It covers in order \(r\) since the zero shift is allowed and one summand can absorb the entire carry. The energy remains \(O_{r,s}(p^r)\) by the union inequality. Proposition 12.2 finishes the proof. \qed

\pdfbookmark[2]{Corollary 15.3}{res48}\hypertarget{hitres48}{}
\begin{statement463}[exceptional digits]

Let \(r\ge3\), \(rA=C\), \(E_r(A)\le Km\), \(U\) a union of \(t\) curves as in \hyperlink{hitres39}{Theorem 13.1} or 14.1 over \(\mathbb F_p\), and \(M=\binom{t+r-1}{r}\). Put \(e=|\operatorname{supp}(B)\setminus U|\). Assume the characteristic and largeness conditions of the applicable omission theorem throughout, including when \(t=0\). For \(LM\le c\log p\) one has \[
       (1-O_{D,r}(p^{-2/5}))3^{-LM}p^r
       \ \le\ L e\binom{|\operatorname{supp}(B)|+r-2}{r-1}.
\] The same assertion holds with the three-dimensional alternatives of Theorem 11.1 at order three.

\end{statement463}

\noindent\emph{Proof.} If \(t=0\), every target requires an exceptional vector and the initial count is \(p^r\). Otherwise apply the omission estimate with \(L\) carry shifts to every unordered curve choice. A remaining target needs at least one exceptional vector, at most \(r-1\) further slots after choosing it, and one carry shift. Counting the remaining \(r-1\) slots as a multiset gives the bound. Also \(|\operatorname{supp}(B)|\le |A|\le K^{1/(2r)}sp\) by Cauchy--Schwarz on the cyclic group. \qed

In particular, for fixed \(D,r,s,K\), \[
 \binom{t+r-1}{r}
 \ \ge\ \min\left\{\frac{c\log p}{L},\
       \frac{\log(p/e)-O_{D,r,s,K}(1)}{L\log 3}\right\},
\] with the second term infinite for \(e=0\). This applies to the reductions of the integer basis in Corollary 15.2. For fixed \(t\) it forces \(e\gg p\). For \(e=O(p^{1-\alpha})\) with \(\alpha>0\) it forces \(t\gg(\log p)^{1/r}\). The assumption \(e=o(p)\) alone forces \(t\to\infty\) but this estimate need not give the full logarithmic rate. For instance, at the scale \(e\asymp p/\log p\) the second term has order \(\log\log p\). This is a limitation of the inequality, not an example of a basis attaining it.

An unbounded lower bound for the ratio \(E_r(V)/p^r\) minimized over all covering sets \(V\) in \(\mathbb F_p^r\) along arbitrarily large primes would exclude the integer basis at that order by \hyperlink{hitres37}{Proposition 12.2}. The present lower bounds have geometric hypotheses and therefore leave this unrestricted minimum unresolved.

\section{Quadratic moment projections and sums of surfaces}\label{quadratic-moment-projections-and-sums-of-surfaces}

Davis and Codex \cite{Graph} determine the number of arbitrary coordinates needed to attain the energy scale in a polynomial graph over a prime field. For \(r\) summands and input dimension \(r-1\) their threshold is \(\binom{r-1}{2}\), hence one coordinate in order three. Lemma 16.6 supplies the energy input in this case over \(\mathbb F_q\). Our question is how much of the target space the sums of several pieces cover once that threshold is met.

There is a different obstruction for surfaces which uses only a linear projection of the summands. At order three it applies to arbitrary mixtures of the graphs \((x,y,x^2,xy,y^2,f(x,y))\) with unrelated functions \(f\), and even when the sixth coordinate is entirely free. Section 16.6 gives the projection theorem directly in every order. Sections 16.7--16.10 establish covering thresholds, address polynomial completions in dimension six, and test a pair of complementary dilations. Section 16.11 classifies the joint laws for translates of any one binary cubic graph. These arguments do not require the curve contact method.

We start with a graph for which we can count the additional omissions caused by the last coordinate. Its exact joint law in \hyperlink{hitres51}{Theorem 16.3} distinguishes two translates with the same projection from two with different projections.

Let \(p>3\) and write \[
  V=\{(x,y,x^2,xy,y^2,x^2y):x,y\in\mathbb F_q\},
       \qquad S=V+V+V .
\]

\pdfbookmark[2]{Theorem 16.1}{res49}\hypertarget{hitres49}{}
\begin{statement471}

For \(m\) distinct vectors \(b_i\in\mathbb F_q^6\), the fraction missed by all \(S+b_i\) is at least \[
      2^{-m}-O(mq^{-1/2}+m^2/q).
\] The least number of translates of \(V\) whose union \(A\) satisfies \(3A=\mathbb F_q^6\) is of order \((\log q)^{1/3}\). The minimum \(E_3(A)\) over these covering unions is of order \(q^6(\log q)^2\), whereas \(E_3(V)\asymp q^6\).

\end{statement471}

The first estimate is one-sided. Its main term counts targets certified missing by a quadratic character. A target passing that test can still fail a cubic test.

\subsection{A necessary square and the generic fiber}\label{a-necessary-square-and-the-generic-fiber}

Use raw target coordinates \((l,m_1,n,o,k,h)\) and put \(\mu=l/3\), \(\nu=m_1/3\). Define \[
 \begin{aligned}
 A_0&=(n-l^2/3)/6,& B_0&=(o-lm_1/3)/3,& C_0&=(k-m_1^2/3)/6,\\
 H_0&=(h-\nu n-2\mu o+6\mu^2\nu)/3 .
 \end{aligned}
\] For a representation put \(X_i=x_i-\mu\), \(Y_i=y_i-\nu\), indexed by \(i=0,1,2\). Then \(6A_0=\sum X_i^2\), \(3B_0=\sum X_iY_i\), \(6C_0=\sum Y_i^2\), \(3H_0=\sum X_i^2Y_i\). The change of target coordinates to \((\mu,\nu,A_0,B_0,C_0,H_0)\) is triangular and invertible.

Choose a primitive cube root \(\zeta\) over the algebraic closure. Since both centered triples have sum zero there are unique \(u,v,w,z\) with \[
    X_i=u\zeta^i+v\zeta^{-i},\qquad Y_i=w\zeta^i+z\zeta^{-i}.
\] Summing the powers of \(\zeta\) gives \[
 A_0=uv,\quad B_0=uz+vw,\quad C_0=wz,\quad H_0=u^2w+v^2z .
\] Consequently \[
 \begin{aligned}
 G&=B_0^2-4A_0 C_0=(uz-vw)^2,\\
 F&=H_0^2-4A_0^2 C_0=(u^2w-v^2z)^2 .
 \end{aligned}
\] For a rational ordered representation Frobenius either fixes the four coefficients or swaps both \(u,v\) and \(w,z\). In the latter case both displayed square roots change sign. Their product always belongs to \(\mathbb F_q\). Hence \(GF\) must be a square, including zero. This test also holds at degenerate targets, since no division by a moment was used.

\par\smallskip\noindent\textbf{The degree.} Over the geometric generic target, take \(M,N\) to be the two ordered roots with sum \(B_0\) and product \(A_0 C_0\), and \(D_1,D_2\) the two ordered roots with sum \(H_0\) and product \(A_0^2 C_0\). Set \(M=uz\), \(N=vw\), \(D_1=u^2w\). Then \[
 u^3=A_0D_1/N,\qquad v=A_0/u,\qquad w=N/v,\qquad z=M/u .
\] These relations give \(v^2z=D_2\) as well. There are two orderings for each pair and three cube roots. All twelve solutions are distinct since their coefficients recover the choices. On \(A_0 C_0 GF\ne0\) this is a tower of étale equations, so the degree is twelve and the ordered map is separable. The geometric splitting field is contained in the field obtained by adjoining the two square roots and then the cube roots of the four possible ratios, since \(\zeta\) is a geometric constant. Its Galois group has order divisible only by two and three. In particular this order is prime to \(p\) even when \(p\le 12\).

\subsection{Many translates at once}\label{many-translates-at-once}

Fix the first five raw coordinates, leaving \(h\) free. Write \(F_i,G_i\) for \(F,G\) evaluated after subtracting \(b_i\). As polynomials in \(h\), the \(9F_i\) are monic quadratics. Over the rational function field in the first five coordinates with algebraically closed constants, each is irreducible. Its form is \[
        (h-R_i)^2-36 A_{0,i}^2 C_{0,i}.
\] Here \(C_{0,i}\) is linear in \(k\) with nonzero constant leading coefficient and hence is not a square, and \(A_{0,i}\) is nonzero.

\par\smallskip\noindent\textbf{Distinct offsets.} Write an offset as \((a,b,c,d,e,f)\). The center of this monic quadratic is \[
 R_i=f+(m_1-b)(n-c)/3+2(l-a)(o-d)/3-2(l-a)^2(m_1-b)/9.
\] The coefficients of \(n\) and \(o\) recover \(b,a\). After subtracting all known terms, the remaining coefficients of \(m_1\) and \(l\) recover \(c,d\), then the constant recovers \(f\). Equality of the squared radii now forces equality of \(e\) by the formula for \(C_{0,i}\). Thus the quadratics are pairwise coprime over the function field.

The \(G_i\), the discriminants and the pairwise resultants are nonzero polynomials of bounded degree in the five coordinates. The polynomial zero bound discards \(O(m^2 q^4)\) slices, after which all \(G_i\) are nonzero and the quadratics are separable and mutually coprime. Write \(\chi\) for the quadratic character extended by zero. On any surviving slice count the values of \(h\) with all \(\chi(G_i F_i)=-1\). Away from the at most \(2m\) roots of the quadratics the indicator is \[
       2^{-m}\prod_i(1-\chi(G_iF_i)).
\] At the roots the product divided by \(2^m\) is between zero and one. In the expansion each nonempty subset \(J\) gives a nonzero constant times a squarefree polynomial of degree \(2|J|\). The Weil character bound \cite[Theorem 5.41]{LN} bounds its sum by \((2|J|-1)\sqrt q\). After the factor \(2^{-m}\) the total error is at most \(m\sqrt q+2m\). Sum over the retained slices and divide by \(q^6\) to get Theorem 16.1's first assertion.

\subsection{The exact test on the regular locus}\label{the-exact-test-on-the-regular-locus}

The two factors from Section 16.1 can be tested separately. For this subsection abbreviate \((A_0,B_0,C_0,H_0)\) to \((A,B,C,H)\). Call a target regular if \(ABCHGF\ne0\). Define \[
   g(Z)=Z^3-3Z+2-B^2/(AC),\qquad
   f(Z)=Z^3-3Z+2-H^2/(A^2 C).
\] For a separable cubic \(P\) let \(n(P)\) count its distinct roots in \(\mathbb F_q\).

\pdfbookmark[2]{Proposition 16.2}{res50}\hypertarget{hitres50}{}
\begin{statement483}[ordered multiplicities]

At every regular target the number of ordered representations by three points of \(V\) is twelve if \(n(g)=n(f)=3\), six if \(n(g)=n(f)=0\), and zero otherwise.

\end{statement483}

\noindent\emph{Proof.} Write \(\epsilon=1\) if \(q\equiv1\bmod 3\) and \(\epsilon=-1\) otherwise. Set \[
    T=\{t\in\overline{\mathbb F}_q^\times:t^q=t^\epsilon\}.
\] This is cyclic of order \(q-\epsilon\), divisible by three. Use the two root pairs \((M,N)\) and \((D_1,D_2)\) of Section 16.1. Rational ordered triples require Frobenius to fix both pairs termwise if \(\epsilon=1\) and exchange both pairs if \(\epsilon=-1\). Call a pair compatible if it has the required behavior.

\par\smallskip\noindent\textbf{Detecting compatibility.} The discriminants of \(g,f\) are \(-27 B^2G/(AC)^2\) and \(-27 H^2F/(A^2C)^2\). The quadratic character of \(-3\) equals \(\epsilon\) by the equation for the cube roots of unity. A separable cubic has nonsquare discriminant exactly when Frobenius transposes two roots, or equivalently it has just one rational root. Thus both pairs are compatible precisely when neither cubic has just one rational root.

\par\smallskip\noindent\textbf{Detecting cubes.} For compatible pairs put \(R=M/N\) and \(U=D_1/D_2\). Both lie in \(T\). For example \(B^2/(AC)=R+R^{-1}+2\). The three roots of \(g\) are \(y+y^{-1}\) for \(y^3=R\). They are distinct since \(R\ne\pm1\). If this sum is rational then \(y^q\) is \(y\) or \(y^{-1}\). Cubing shows that the sign has to be \(\epsilon\) since \(R\ne R^{-1}\). Thus \(n(g)=3\) precisely for \(R\in T^3\) and otherwise it is zero. The same assertion holds for \(f\) and \(U\).

\par\smallskip\noindent\textbf{Reconstruction.} For fixed orderings of both pairs, a rational representation requires \(t=u^2/A=u/v\in T\) and \(t^3=RU\). Conversely for any such \(t\) put \[
      u=D_1/(Nt),\quad v=A/u,\quad w=N/v,\quad z=M/u.
\] Using \(D_1 D_2=A^2 C\) and \(MN=AC\) gives \(u^2=At\) and \(u^3=AD_1/N\). If \(\epsilon=1\) the coefficients are rational. If \(\epsilon=-1\), then \(u^q=D_2 t/M=v\) and \(w^q=z\). In either case the inverse Fourier formulas in 16.1 give rational points. Distinct choices give distinct ordered solutions. In the order-three group \(T/T^3\), reversing either ordering inverts the corresponding class. All four choices work if both classes are trivial, exactly two if both are nontrivial, and none otherwise. Each working choice gives three values of \(t\). \qed

\subsection{The joint omission law}\label{the-joint-omission-law}

A translate affects both cubics, but changing only the sixth offset preserves \(g\). This is the only dependence among the two families of tests.

\pdfbookmark[2]{Theorem 16.3}{res51}\hypertarget{hitres51}{}
\begin{statement490}[projection classes]

Group the \(m\) distinct offsets by their first five entries, and write \(j_1,\ldots,j_b\) for the group sizes. Uniformly over their positions the fraction missed by all \(S+b_i\) is \[
  \prod_{\alpha=1}^b L(j_\alpha)
        +O\left(m6^m q^{-1/2}+m^2/q\right),\qquad
  L(j)=\frac12+\frac16(5/6)^j+\frac13(2/3)^j .
\] In particular the one-sum omission density tends to \(31/36\). For two translates the limits are \(55/72\) with equal first five entries and \(961/1296\) otherwise. The bound of Theorem 16.1 remains useful for longer lists.

\end{statement490}

\noindent\emph{Proof.} \par\medskip\noindent\textbf{Step 1. Slice in the fifth coordinate.} Fix \(l,m_1,n,o,h\) and let \(k\) vary. Denote the translated data by subscripts. Keep one \(g\) per projection class and one \(f\) per offset. For each retained cubic the equation is \[
        (Z-1)^2(Z+2)=d/(k-e)
\] for some nonzero \(d\) and some \(e\) depending on the fixed coordinates, away from a proper exceptional set. We show that the finite discriminant zeros \(k=e+d/4\) are distinct on all but \(O(m^2 q^4)\) slices.

Over the algebraic closure the polynomials \(G\) and \(F\) are irreducible in the raw coordinates. This follows by the invertible coordinate change of 16.1 and primitivity as linear polynomials in \(C\). The translates of \(F\) are distinct by Section 16.2, and none is proportional to a translate of \(G\) by its dependence on \(h\). For \(G\) the polynomial \(-27G\) is \[
      3(nk-o^2)-k l^2+2l m_1 o-nm_1^2 .
\] Its leading form is fixed by translation. A translational period must annihilate the directional derivative of that leading form, by comparing degree two. The five partial derivatives are linearly independent, seen first in the terms involving \(k l\) and \(nm_1\) and then in \(l^2,lm_1,m_1^2\). Thus two \(G\) polynomials agree only within a projection class.

All retained polynomials are linear in \(k\) with nonzero leading coefficients over the field of the five fixed variables. They are primitive and nonassociate, so their pairwise resultants are nonzero. Discard the zeros of those resultants, the leading coefficients and all \(A_i B_i H_i\). There are \(O(m^2)\) polynomials of bounded degree. This proves the asserted slice bound. On each surviving line delete the poles, the discriminant zeros and infinity. At most \(s=4m+1\) points are deleted. All translated targets on the remaining open line are regular.

\par\medskip\noindent\textbf{Step 2. Product of the cubic groups.} Over \(\overline{\mathbb F}_q(k)\) a rational root would have a pole above \(k=e\) whose order multiplied by three equals one. Thus each cubic is irreducible. Its discriminant has a simple zero at \(e+d/4\) and an even pole at \(e\), so its group is \(S_3\). The distinct simple zeros give independent discriminant square classes, even if a zero of one is a pole of another.

For completeness, adjoining the splitting fields one at a time gives the full product. An intersection with the preceding compositum is Galois over the base. Any nontrivial quotient of \(S_3\) contains a quadratic quotient, so a nontrivial intersection would put the new discriminant field in the previous compositum. Every map from the preceding product to a group of order two is a product of sign characters. This contradicts independence. The arithmetic group is contained in the same product and contains the full geometric group, so they agree.

\par\medskip\noindent\textbf{Step 3. The mean.} Write \(I\) for the identity indicator and \(J\) for the three-cycle indicator in \(S_3\). Proposition 16.2 makes the individual omission indicator \[
                 1-I(g)I(f)-J(g)J(f)
\] where the arguments denote Frobenius permutations. Conditional on the shared \(g\), one projection class is missed automatically for a transposition, with probability \((5/6)^j\) for the identity and with probability \((2/3)^j\) for a three-cycle under the uniform group measure. Distinct projection classes use disjoint group coordinates. This gives the product of the displayed \(L(j)\).

\par\medskip\noindent\textbf{Step 4. Uniform error without counting all orderings.} A permutation character is the number of fixed letters in a finite group action. The indicator \(I\) is the regular permutation character divided by six. The indicator \(J\) is the permutation character on the two signs divided by two, minus \(I\). In a linear combination of permutation characters charge each term its absolute coefficient times its degree. These expressions cost at most one and two respectively. Products are permutation characters on Cartesian products, even for a repeated coordinate. Expanding the \(m\) omission indicators thus costs at most \((1+1+4)^m=6^m\).

Split each such action into transitive orbits. An orbit of size \(d'\) gives a geometrically connected finite étale cover of the open line by taking the corresponding subgroup quotient of the common splitting cover. This quotient is defined over the ground field since the arithmetic and geometric groups agree. Its rational point count equals the sum of the fixed-point character on the open line. Its completion has genus \(g'\) with \(2g'\le 2+(s-2)d'\) by tame Riemann--Hurwitz \cite{RH}, since \(p>3\) and the group order has only prime factors two and three. At most \(sd'\) geometric points have been removed. The Hasse--Weil bound \cite{W} gives \(q+O(sd'\sqrt q)\) rational points on the open cover. The mean of a transitive permutation character is one by orbit counting. Summing the errors with the indicated costs and allowing for the discarded slices proves the result. \qed

\subsection{Covering and energy for the first example}\label{covering-and-energy-for-the-first-example}

\par\smallskip\noindent\textbf{Lower bounds.} For any fixed \(\epsilon>0\) with \(\epsilon<1/2\), the first estimate is positive for \(m\le(1/2-\epsilon)\log_2 q\) and sufficiently large \(q\). If \(A\) is a union of \(t\) translates of \(V\), then \(3A\) uses at most \(\binom{t+2}{3}\) distinct translates of \(S\). Thus covering requires \(t\gg(\log q)^{1/3}\) after duplicates are removed.

Distinct translates of \(V\) meet in at most \(q\) points. A translation preserving the first two coordinates and changing a later one gives disjoint graphs. Otherwise comparison of the shifted \(x^2\) or \(y^2\) coordinate fixes \(x\) or \(y\), since two is invertible. Taking \(\asymp(\log q)^{1/3}\) distinct members and subtracting pair intersections gives \(|A|\gg q^2(\log q)^{1/3}\). Now \(E_3(A)\ge |A|^6/q^6\).

\par\smallskip\noindent\textbf{Energy of one surface.} Fix a nontrivial additive character \(\psi\) and write the Fourier sums as \[
  \sum_{x,y}\psi(a x+b y+c x^2+d xy+e y^2+f x^2 y).
\] If \(e\ne0\), summing over \(y\) by completing the square gives a Gauss factor of absolute value \(\sqrt q\) times the sum with phase \[
      ax+cx^2-(b+dx+fx^2)^2/(4e).
\] For \(f\ne0\) this polynomial has degree four, so the additive Weil bound \cite[Theorem 5.38]{LN} gives an overall bound \(3q\). For \(f=0\) this is a quadratic or linear phase unless both nonconstant coefficients vanish. There are at most \(q^3\) exceptional frequencies, since \(b,d,e\) determine \(a,c\). At those frequencies the bound is \(q^{3/2}\). If \(e=0\) and \(b+dx+fx^2\) is nonzero as a polynomial, at most two values of \(x\) contribute, giving a bound \(2q\). Otherwise the phase depends only on \(x\), with bound \(q^{3/2}\) at all nonzero frequencies and \(q^2\) at zero. Summing sixth powers and dividing by \(q^6\) gives \(E_3(V)\ll q^6\), with the matching lower bound from zero frequency.

\par\smallskip\noindent\textbf{Upper construction.} Choose \(t=\lceil L_0(\log q)^{1/3}\rceil\) offsets in \(\mathbb F_q^6\) whose \(M=\binom{t+1}2\) unordered pair sums have distinct projections onto the first five coordinates. Independent uniform offsets work with probability at least \(1-O(M^2/q^5)\) since each difference of distinct pair labels has a nonzero coefficient in characteristic greater than three. By Theorem 16.3 these \(M\) translates of \(S\) miss a fraction at most \[
      (31/36)^M+O(M6^M/\sqrt q+M^2/q)\le \exp(-M/8)
\] for sufficiently large \(q\). Indeed \(M=o(\log q)\), so the error is \(q^{-1/2+o(1)}\) whereas \(\log(36/31)>1/8\). A final \(t\) independent translates leave expected count at most \(q^6\exp(-tM/8)<1\) if \(L_0^3>96\). The two groups of offsets give a covering union using at most \(2t\) translates of \(V\). Its energy is \(O(t^6 q^6)\) by the union inequality. \qed

\par\smallskip\noindent\textbf{Checks.} For \(q=5,7,11,13\), enumeration of every ordered triple agrees with Proposition 16.2 on every regular target. The number of targets of each multiplicity is shown below. Zeros in the last column at the two smallest primes are finite-field effects.

\begingroup\normalfont\small\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(q\) & No representation & Six & Twelve \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
5 & 2,000 & 1,600 & 0 \\
7 & 37,044 & 7,056 & 0 \\
11 & 774,400 & 193,600 & 12,100 \\
13 & 2,530,944 & 389,376 & 24,336 \\
\end{longtable}\endgroup

The three columns refer only to the regular locus. The error estimate in \hyperlink{hitres51}{Theorem 16.3} uses all targets. The next argument dispenses with the cubic tests entirely and keeps only a common projection.

\subsection{Arbitrary final coordinates and a determinant in every order}\label{arbitrary-final-coordinates-and-a-determinant-in-every-order}

The condition on \(G\) alone survives a much larger change of the summands. The last coordinate can be an arbitrary function, different on every input. More generally an arbitrary set can be tested through a common linear projection.

Fix \(r\ge3\), \(k=r-1\), and odd characteristic. Put \[
 W=\mathbb F_q^k\oplus\operatorname{Sym}_k(\mathbb F_q),\qquad
 Q(x)=(x,xx^{\mathsf T}),\qquad \mathcal Q=Q(\mathbb F_q^k).
\] Here the second summand is the space of symmetric matrices. Fix a surjective linear map \(\pi:\mathbb F_q^N\to W\). For each input \(X\) require only \(\pi(X)\subseteq v+\lambda\mathcal Q\), with \(\lambda\ne0\). There is no constraint on the fibers. For one sum \(b+X_1+\cdots+X_r\) write \[
 (a,B)=\pi(b)+\sum_i v_i,\quad s=\sum_i\lambda_i,\quad d=\prod_i\lambda_i,\quad
 P_{s,a,B}(l,M)=\det\begin{pmatrix}s&(l-a)^{\mathsf T}\\ l-a&M-B\end{pmatrix}.
\] Call \((s,a,B)\) its label and \(\chi(d)\) its sign. Unweighted inputs have \(s=r\) in the field and positive sign.

\pdfbookmark[2]{Theorem 16.4}{res52}\hypertarget{hitres52}{}
\begin{statement510}[projection test]

Suppose the same label never occurs with opposite signs in a list of sums. If \(b_0\) is the number of different labels, the fraction omitted by the list is at least \[
       2^{-b_0}-O_r(b_0 q^{-1/2}+b_0^2/q).
\] For the full projected sums \((a,B)+\sum_i\lambda_i\mathcal Q\) the same expression with a two-sided error gives their joint omitted fraction. If a label occurs with both signs, the corresponding two full projected sums together cover all of \(W\) off \(P_{s,a,B}=0\), and all of \(W\) when \(s\ne0\).

\end{statement510}

\noindent\emph{Proof.} \textbf{The identity.} Put \(D=\operatorname{diag}(\lambda_i)\) and form \(R\) with columns obtained by putting a one above each vector \(x_i\). For a represented target \((l,M)\) the displayed matrix is \(RDR^{\mathsf T}\). Hence \(P_{s,a,B}=d\det(R)^2\). A nonzero determinant of the wrong sign precludes every lift.

\par\smallskip\noindent\textbf{Converse on the projection.} Over a finite field of odd order, nonsingular symmetric forms are classified by dimension and determinant square class. Indeed diagonalize by taking orthogonal complements of nonisotropic vectors. Every binary diagonal form with nonzero coefficients \(u,v\) represents one since the sets of values \(ux^2\) and \(1-vy^2\) have size \((q+1)/2\) and intersect. Split off a vector of norm one repeatedly and the last coefficient is determined up to a square.

View the rows of \(R\) as vectors with form \(D\), the first row prescribed as \(\mathbf1\). If \(s\ne0\) the remaining rows have forced components \((l-a)_j\mathbf1/s\) and their components in \(\mathbf1^\perp\) must have Gram matrix \[
              M-B-(l-a)(l-a)^{\mathsf T}/s .
\] The determinant class of \(\mathbf1^\perp\) is \(d/s\). In full rank the sign condition is exactly the isometry criterion. In smaller rank diagonalize the prescribed matrix by congruence. Embed its nonsingular part by adjoining a complementary form of the required dimension and determinant. Send radical basis vectors to zero and undo the basis change.

When \(s=0\) and \(P_{s,a,B}\ne0\), the sign condition gives an isometry of the full nonsingular forms. Its first vector is nonzero isotropic. To prescribe its image as \(\mathbf1\), complete both vectors to hyperbolic pairs. For a given isotropic \(v\), choose \(w\) with pairing one and subtract \(\langle w,w\rangle v/2\) from \(w\). The two planes now have the same Gram matrix and their complements are isometric by the classification. This realizes the required first row. This proves the assertions about opposite signs.

\par\smallskip\noindent\textbf{Distinct labels.} Over the algebraic closure, the determinant of a generic symmetric matrix is irreducible. The set of singular symmetric matrices is the image of \(U\mapsto UU^{\mathsf T}\) for rectangular matrices with one fewer column than row, by diagonalization. It is irreducible and the determinant has a nonzero derivative at a matrix of corank one, excluding repeated factors. For \(s\ne0\) the Schur complement above makes \(P\) a constant times such a determinant after an invertible polynomial change of coordinates.

For \(s=0\) and zero offset the polynomial is \(-l^{\mathsf T}\operatorname{adj}(M)l\). Over the field of rational functions in \(l\) one can take \(l\) to the first basis vector by a simultaneous row and column change, leaving a nonzero multiple of the determinant of a generic symmetric \((k-1)\)-matrix. This is irreducible since \(k\ge2\). The polynomial is primitive over the polynomial ring in \(l\) because its coefficients include \(-l_i^2\) on the diagonal monomials \(\prod_{j\ne i}M_{jj}\). Gauss's lemma and translation give irreducibility.

Every label polynomial has the same top part \(-l^{\mathsf T}\operatorname{adj}(M)l\) of total degree \(k+1\). In degree \(k\) the term independent of \(l\) recovers \(s\) from \(s\det M\). The part linear in \(l\) recovers \(a\) by specializing \(M\) to the identity. The quadratic part recovers \(B\) because the derivative of \(\operatorname{adj}(M)\) in direction \(B\) cannot vanish identically for \(B\ne0\). At diagonal \(M=\operatorname{diag}(z_i)\) its off-diagonal entries are \(-B_{ij}\prod_{h\ne i,j}z_h\). The diagonal entries are \(\sum_{j\ne i}B_{jj}\prod_{h\ne i,j}z_h\). Thus every coefficient is detected. Distinct labels are nonassociate.

\par\smallskip\noindent\textbf{Counting.} Each polynomial is linear in \(M_{kk}\) with nonzero polynomial coefficient since \(k\ge2\). Discard the zeros of these coefficients and the pairwise resultants in the other variables. Their combined density is \(O_r(b_0^2/q)\) by the degree bound and primitivity. On each remaining line the \(b_0\) roots are simple and different. For one representative of each label expand \[
          2^{-b_0}\prod_i(1-\chi(d_i P_i)).
\] Off the roots this counts exactly the simultaneous wrong signs. At the roots the error is at most \(b_0\) per line. Each nonempty product is squarefree on the line, so the character bound of 16.2 gives error \(O(b_0\sqrt q)\) per line. The projection is uniform and the preceding converse holds off the roots, proving the theorem. \qed

\par\smallskip\noindent\textbf{Example in six dimensions.} For \(r=3\) take the projection dropping the last coordinate of \[
       X_f=\{(x,y,x^2,xy,y^2,f(x,y)):x,y\in\mathbb F_q\}.
\] If the first five coordinates have no offsets and all weights are one, every mixed triple has the same label, however many different \(f\) are used. Its determinant is \(-27G\) in Section 16.1. For \(p>3\) the fraction excluded simultaneously, even using every possible \(f\), is exactly \[
             \frac{(q-1)(q-\chi(-3))}{2q^2}.
\] Indeed, after centering, the determinant equals three times the determinant of a general symmetric two by two matrix. For each nonzero \(t\) the equation \(ac-b^2=t\) has \(q(q-1)\) solutions with \(a\ne0\) and \(q(1+\chi(-t))\) with \(a=0\). Sum over \(t\) with \(\chi(3t)=-1\). With unrestricted fibers all remaining vectors lift, by the projection converse. In particular the four functions \(x^2y\), \(x^3+y^3\), \(x^3+xy^2\) and \(x^3+x^2y+y^3\) can be used simultaneously without removing this obstruction.

\par\smallskip\noindent\textbf{The precise limit of the test.} Suppose \(p>r\) and choose \(z\) with \(1-z^2\) a nonsquare. Such a \(z\) exists since \(\sum_z\chi(1-z^2)=-\chi(-1)\), by counting factorizations \((z-y)(z+y)=1\). Compare the two weight lists \[
           (1,\ldots,1),\qquad (1+z,1-z,1,\ldots,1).
\] They have identical total weight and opposite product signs. Their full projected sums cover \(W\) exactly. For example over \(\mathbb F_{11}\) the triples \((1,1,1)\) and \((3,-1,1)\) cover the \(161051\) projected targets together. The projection converse does not choose the remaining coordinates of a lift. In particular, it does not produce a basis with bounded square mean.

\subsection{Covering and energy for higher-dimensional graphs}\label{covering-and-energy-for-higher-dimensional-graphs}

Now set \(N=rk\) and \(h=N-\dim W=k(k-1)/2\). For a function \(f:\mathbb F_q^k\to\mathbb F_q^h\) write \(X_f\) for the graph \((Q(x),f(x))\). Suppose that \(A\) is a union of translates of such full graphs, with different functions permitted. The ambient splitting is fixed up to a common invertible linear change.

\pdfbookmark[2]{Theorem 16.5}{res53}\hypertarget{hitres53}{}
\begin{statement523}[optimal orders for graphs]

Fix \(r\ge3\) and \(k=r-1\). In odd characteristic any such union covering \(\mathbb F_q^N\) in order \(r\) requires \(\gg_r(\log q)^{1/r}\) distinct projected translates and satisfies \(E_r(A)\gg_r q^N(\log q)^2\). For \(p>r^N\) both orders are attained, for all sufficiently large \(q\), using translates of one graph of a polynomial map of degree at most \(r\).

\end{statement523}

\emph{Proof of necessity.} For \(t\) distinct projected translates there are at most \(\binom{t+r-1}{r}\) sum labels. For any fixed \(0<\epsilon<1/2\) the estimate in Theorem 16.4 is positive up to \((1/2-\epsilon)\log_2 q\) labels for large \(q\). This gives the first bound. Two distinct translates of \(\mathcal Q\) meet in at most one point. Indeed if the first-coordinate displacement is \(v\ne0\), the map \(x\mapsto xv^{\mathsf T}+vx^{\mathsf T}\) is injective by using a nonzero entry of \(v\) and odd characteristic. For zero displacement the different translates are disjoint. Select \(\asymp_r(\log q)^{1/r}\) distinct projected translates. Their union has size \(\gg_r q^k(\log q)^{1/r}\), bounded above by \(|A|\). Cauchy--Schwarz gives \(E_r(A)\ge |A|^{2r}/q^N\). \qed

\pdfbookmark[2]{Lemma 16.6}{res54}\hypertarget{hitres54}{}
\begin{statement525}[one polynomial graph]

Suppose \(p>r\). There exists \(f\) of degree at most \(r\) with \(E_r(X_f)\ll_r q^N\).

\end{statement525}

\noindent\emph{Proof.} First consider the projected energy. Parametrize linear functionals on the symmetric matrices by \(\operatorname{tr}(BM)\) for symmetric \(B\), a nondegenerate pairing in odd characteristic. For a fixed nontrivial additive character the Fourier sum on \(\mathcal Q\) with frequency \((a,B)\) has magnitude zero unless \(a\in\operatorname{im} B\), and then has magnitude \(q^{k-j/2}\) for \(j=\operatorname{rank}B\). This follows by diagonalizing the quadratic form and completing squares, with a free summation on the radical. There are \(O_k(q^{j(k-j)})\) possible radicals by counting ordered bases and at most \(q^{j(j+1)/2}\) forms on the quotient. Including the \(q^j\) choices of \(a\) and using orthogonality yields \[
 E_r(\mathcal Q)\ll_r q^{2rk-\dim W}
       \sum_{j=0}^k q^{(k+1-r)j-j(j-1)/2}
      \ll_r q^{N+h}.
\]

Choose the \(h\) coordinate polynomials independently and uniformly in the vector space of polynomials of total degree at most \(r\). If two ordered \(r\)-tuples of parameters are different as multisets, some polynomial of degree at most \(r\) has different sums on them. Otherwise evaluating the power sums of a linear form with indeterminate coefficients gives equality through degree \(r\). Newton's identities, valid since \(p>r\), give equality of the two monic polynomials with these linear forms as roots. Unique factorization recovers equal multisets of parameter vectors, a contradiction. Thus the difference functional on coefficients is nonzero. For a pair with matching projected sums but unequal multisets, the chance of equality in the remaining coordinates is \(q^{-h}\). Equal multisets account for at most \(r!q^N\) pairs. The expected energy is at most \(r!q^N+q^{-h}E_r(\mathcal Q)\ll_r q^N\). \qed

\pdfbookmark[2]{Lemma 16.7}{res55}\hypertarget{hitres55}{}
\begin{statement528}[translates of a polynomial image]

Let \(\Psi:\mathbb A^k\to\mathbb A^{rk}\) be a polynomial graph with coordinate degrees at most \(d\). Suppose the ordered \(r\)-sum map is dominant, generically separable of degree \(b\), with geometric splitting group of order prime to \(p\), and \(p>r\). Then \(O_{d,r,k}((\log q)^{1/r})\) translates of its rational image suffice for covering in order \(r\) for large \(q\). Both the implied constant and the threshold for \(q\) are uniform in the coefficients of \(\Psi\) under these hypotheses.

\end{statement528}

\noindent\emph{Proof.} Put \(n=rk\). The ordered source is affine \(n\)-space and the sum map \(F\) has coordinate degree at most \(d\). In particular \(b\le d^n\). Here are the details needed to reuse 13.3--13.4. For each of the \(n\) source coordinates \(x_j\) project the graph of \(F\) to \((F,x_j)\). Its image closure has an irreducible equation of degree at most \(d^n\) by the graph equations and linear projection. After inverting its leading coefficient, each coordinate is integral. Thus after inverting the product of these coefficients the map is finite. Delete in addition the image closure of the Jacobian zero locus. This is proper by generic separability, and lies in a hypersurface of bounded degree by Bézout on the graph and the projection argument in 7c. We have a nonzero exceptional polynomial of degree bounded in terms of \(d,n\). Over its complement the covering is finite étale of degree \(b\), with unramified splitting field there.

For \(M\) translated tests the complete ordering component has degree at most \(d^{nbM}\), using \(n\) equations per labeled solution. For \(M=o(\log q)\) this is \(q^{o(1)}\). The exceptional target equations and pairwise coincidences cost \(O_{d,n}(M)d^{nbM}q^{n-1}\) points per twist. As in 7b--f, on a retained target distinct geometric labels give all solutions. Each rational twist point corresponds to an ordering with the prescribed Frobenius action. The number of retained orderings on one component across all twists is at most the geometric group order by formal lifting, and fixed labels detect rational solutions. Hence the relative estimate of \cite[Theorem 7.1]{CM} in dimension \(n\) gives (14) with error \(O_{d,n}(q^{-2/5})\). This argument uses no critical-point hypotheses on the graph.

Take \(t=\lceil L(\log q)^{1/r}\rceil\) and \(M=\binom{t+r-2}{r-1}\). As in 13.4, the \(M\) multiset sums of \(r-1\) offsets can be chosen to separate the translated exceptional components since \(p>r\). \hyperlink{hitres42}{Lemma 13.4} gives a product of geometric groups. The projected Frobenius elements are independent, and each has probability at least \(1/b\) of fixing a letter. The missed fraction is at most \((1-1/b)^M+O_{d,n}(q^{-2/5})\le\exp(-M/(2b))\) for large \(q\), since \(M=o(\log q)\). Finally \(t\) independent offsets suffice if \(L^r>2bn(r-1)!\), by the same expectation calculation. For a uniform choice take \(L^r>2d^n n(r-1)!\). All degree bounds above use only \(d,n\) and \(b\le d^n\), so this also makes the threshold uniform. \qed

\par\smallskip\noindent\textbf{Completion of Theorem 16.5.} The graph in Lemma 16.6 has a sumset of size \(\gg_r q^N\) by Cauchy--Schwarz. The closure of the image of its ordered sum map has degree at most \(r^N\) by the graph argument. If proper it has \(O_r(q^{N-1})\) rational points, impossible for large \(q\). The map is thus dominant between spaces of equal dimension. Its generic fiber is zero-dimensional, defined by \(N\) equations of degrees at most \(r\). Affine B\'ezout bounds its scheme length by \(r^N\), including multiplicities after geometric base change. This length is the full function field degree \(b\). Since \(b<p\), the inseparable degree is one. The geometric splitting group embeds in \(S_b\), whose order is prime to \(p\). Apply Lemma 16.7. The union inequality bounds the energy of the covering union by \(O_r((\log q)^2) E_r(X_f)\). \qed

\subsection{Every polynomial completion in dimension six}\label{every-polynomial-completion-in-dimension-six}

\pdfbookmark[2]{Theorem 16.8}{res56}\hypertarget{hitres56}{}
\begin{statement534}

Let \(f(x,y)\) have total degree \(d\ge3\), with \(p>d\). Then \(E_3(X_f)\asymp_d q^6\). The ordered sum map is generically separable of degree at most \(4d\). For \(p>4d\) the least number of translates of this particular graph for a covering union is of order \((\log q)^{1/3}\) and the least energy is of order \(q^6(\log q)^2\), for sufficiently large \(q\) in terms of \(d\). For degree at most two, \(E_3(X_f)\ge q^7\).

\end{statement534}

\noindent\emph{Proof.} The last assertion follows since the sixth coordinate is then affine in the other five and the sumset lies in a hyperplane. For larger \(d\) write \(P_i=(x_i,y_i)\). On triples consider the infinitesimal variation \[
        \dot P_1=P_2-P_3,\quad\dot P_2=P_3-P_1,\quad
        \dot P_3=P_1-P_2 .
\] It preserves the first and second moments, by summing the first derivatives and pairing the cross terms. Its derivative on the last coordinate sum is the polynomial \[
           J=\sum_{i=1}^3 \nabla f(P_i)\cdot(P_{i+1}-P_{i+2})
\] with cyclic indices. This is nonzero. Subtract a linear polynomial to make \(\nabla f(0)=0\), and set \(P_3=0\). Identical vanishing would give \(\nabla f(P_1)\cdot P_2=\nabla f(P_2)\cdot P_1\). Choosing \(P_2\) to be each coordinate vector forces the gradient to be linear. As \(d<p\), the leading form of degree \(d\) has nonzero gradient, contradicting \(d\ge3\).

\par\smallskip\noindent\textbf{Nonsingular centered moments.} At fixed mean, regard the two rows of centered coordinates as vectors in the two-dimensional plane \(\sum_i t_i=0\) with its nondegenerate dot product. The first five target coordinates specify the mean and the symmetric Gram matrix of the rows. At a nonsingular row matrix \(U\) over the algebraic closure, the Gram derivative is onto. In orthonormal coordinates the variation \(\dot U=\frac12 S U^{-\mathsf T}\) gives any symmetric derivative \(S\). Its kernel is one-dimensional and is spanned by the displayed nonzero variation. Thus where \(J\ne0\) on this open the ordered map is étale, proving dominance and separability.

For each nonsingular Gram matrix the geometric fiber of the first five outputs is a translate of the orthogonal group in two variables. In isotropic coordinates an isometry preserves or exchanges the two isotropic lines, and acts by \(t,t^{-1}\) on them up to this exchange. Consequently there are two components, each parametrized by \(t\in\mathbb G_m\), with entries linear in \(t,t^{-1}\) after centering. Each component contains \(O(q)\) rational triples, since the first row of nonzero prescribed norm after a fixed row basis change has at most \(2q\) choices and its second row at most two choices. Such a basis change exists over \(\mathbb F_q\) by diagonalization. A nonconstant last sum on a component is a Laurent polynomial of exponents between \(-d\) and \(d\), hence has at most \(2d\) preimages for each value. On a constant component \(J\) vanishes everywhere. A generic component cannot be constant since the locus \(J=0\) has dimension at most five and cannot contain a one-dimensional component over the generic five-dimensional base. This proves the degree bound.

For the energy, at most \(O_d(q^5)\) rational triples in total are on constant components by the polynomial zero bound for \(J\). Each of those contributes at most \(O(q)\) possible partners. Pairs having either entry there thus cost \(O_d(q^6)\). Among the remaining triples over nonsingular Gram matrices each has at most \(4d\) remaining partners.

\par\smallskip\noindent\textbf{Singular centered moments.} For each of \(q^2\) means there are \(O(q^2)\) symmetric matrices of rank one. Diagonalize each over the ground field. The row of nonzero norm has at most \(2q\) choices, and the other is zero since its orthogonal line is nondegenerate and its norm is zero. Thus these fibers together contribute at most \(O(q^2 q^2 q^2)=O(q^6)\) pairs. For zero Gram matrix both rows lie on a common isotropic line or are zero. There are at most two such lines, so \(O(q^2)\) choices for each mean and again \(O(q^6)\) pairs. This establishes the upper energy bound. The lower bound is Cauchy--Schwarz. Apply Lemma 16.7 and the necessity argument of Theorem 16.5 for the covering statements. \qed

\subsection{Distance from a basis and the remaining construction problem}\label{distance-from-a-basis-and-the-remaining-construction-problem}

Let \(N=r(r-1)\) as in Section 16.7. Suppose \(E_r(A)\le K q^N\) for an arbitrary \(A\subseteq\mathbb F_q^N\). For any linear surjection \(\pi\) as in Section 16.6 and any union \(U\) of \(t\) translates of \(\mathcal Q\), put \(e=|A\setminus\pi^{-1}(U)|\), \(M=\binom{t+r-1}{r}\). \hyperlink{hitres52}{Theorem 16.4} implies \[
   1-\frac{|rA|}{q^N}
       +\frac{e}{q^N}\binom{|A|+r-2}{r-1}
   \ \ge\ 2^{-M}-O_r(Mq^{-1/2}+M^2/q).
\] Indeed each new represented point outside the projected sums needs an exceptional summand. Since \(|A|\le K^{1/(2r)}q^{r-1}\), an almost basis with fixed \(t\) has \(e\gg_{r,t,K}q^{r-1}\). This holds even with arbitrary sets in the fibers and for every choice of the projection.

There is also a direct integer consequence. Use \(N\) base-\(p\) digits of integers below \(p^N\) and let \(A\) now be an asymptotic basis in the positive integers with square mean at most \(K\) for large truncations. Write \(B=A\cap[0,p^N)\) and let \(e\) count the elements of \(B\) whose digit vectors project outside \(U\). There are at most \(r^{N-1}\) carry offsets by the recursion of \hyperlink{hitres36}{Lemma 12.1}. Thus, for fixed \(t\), \[
 O_A(1)+ e\binom{|B|+r-2}{r-1}
       \ge (2^{-r^{N-1}M}-o(1))p^N .
\] Every missed digit target either represents a missing integer or needs an exceptional summand. As \(|B|^{2r}\le r p^N E_r(B)\le r^2 K p^{2N}\), this forces \(e\gg_{r,t,K}p^{r-1}\). At order three this excludes concentration on a fixed number of projected quadratic surfaces even if all sixth coordinates are free.

The weighted example in Section 16.6 shows why these consequences cannot follow from the same determinant test once opposite signs are available for a label. For the integer basis problem one still needs simultaneous coverage and low energy in the entire ambient group. Projection coverage alone leaves that question open.

\subsection{Why two complementary projected tests do not suffice}\label{why-two-complementary-projected-tests-do-not-suffice}

Let \(p>r\) and \(\chi(1-z^2)=-1\). Use the two lists in Section 16.6. For the graph \(X_f\) of Section 16.7 write \[
 S_0=rX_f,\qquad S_z=(1+z)\cdot X_f+(1-z)\cdot X_f+(r-2)X_f ,
\] where the centered dots mean scalar dilation and the other integer coefficients denote iterated sums.

\pdfbookmark[2]{Proposition 16.9}{res57}\hypertarget{hitres57}{}
\begin{statement546}[two prescribed sums]

The projection of \(S_0\cup S_z\) is all of \(W\), yet the fraction missing in \(\mathbb F_q^N\) is at least \(1/2-1/r!-O_r(q^{-1})\). For \(r=3\) write \(\sigma=\chi(-3)\). In at least \(q^3(q-1)(q+\sigma)/2\) projected fibers the two sums together attain at most \((q-\sigma)/3\) of the \(q\) possible final coordinates. Neither assertion imposes any regularity on \(f\).

\end{statement546}

\noindent\emph{Proof.} On the nonzero square class of the determinant only \(S_0\) can contribute. For a single label this class occupies \(1/2+O_r(1/q)\) of the base. Indeed outside the zeros of the leading coefficient the determinant is a nonconstant linear function of \(M_{kk}\) and takes each value once, and the exceptional input fraction is \(O_r(1/q)\). Every base value has \(q^h\) ambient lifts. The number of targets in \(S_0\) is at most \(\binom{q^k+r-1}{r}\) by counting multisets. Dividing by \(q^{rk}\) gives \(1/r!+O_r(q^{-k})\), proving the first estimate.

For \(r=3\) the count of nonsingular square fibers follows by summing \(q^2+q\chi(-t)\) over the nonzero \(t\) with \(\chi(3t)=1\) as in 16.6, and allowing the \(q^2\) means. In such a fiber the two centered rows form a basis of the plane of coordinate sum zero. Its Gram matrix in the basis \((1,0,-1),(0,1,-1)\) has determinant three. The ordered choices of the rows with prescribed nonsingular Gram matrix form a torsor for its orthogonal group, since any two bases with this Gram matrix are related by exactly one isometry.

The group has order \(2(q-\sigma)\). Indeed in diagonal coordinates with form \(au^2+bv^2\), the number of vectors of any prescribed nonzero norm \(c\) is \(q+\chi(a)\sum_v\chi(c-bv^2)=q-\chi(-ab)\). Here \(\sum_v\chi(v^2-d)=-1\) for \(d\ne0\) by counting factorizations of \(d\). Each possible first vector of an orthogonal basis of prescribed norms has exactly two choices for the second since the orthogonal line has the required determinant class. All permutations of the original three points act freely, since repeated points force zero determinant. Each of the six orderings gives the same last sum. Dividing the group order by six proves the bound. \qed

For example at \(q=13\), \(z=3\), this excludes at least \(1660932\) targets. For \(f=x^2y\) the two specified sums miss \(2184156\) targets by direct enumeration. These conclusions apply to the two tests only. The full union of the three dilates also generates other mixed triples. Ruling out or exploiting those triples requires further analysis.

\subsection{The omission law for every binary cubic}\label{the-omission-law-for-every-binary-cubic}

The two tests in \hyperlink{hitres50}{Proposition 16.2} have a common interpretation for binary cubics. One test describes how the quadratic moments constrain the two Fourier directions. The other describes the two possible cubic contributions. When all three factors of the cubic coincide the first test becomes a single sign.

Let \(p>3\) and let \(P\) be a nonzero binary cubic over \(\mathbb F_q\). Write \(V_P=X_P\) and \(S_P=3V_P\). A \textbf{pure power} means \(\lambda L^3\) for a nonzero scalar and a nonzero linear form over \(\mathbb F_q\). This includes scalars that are not cubes. A triple root over the algebraic closure is Frobenius fixed, so this definition also detects geometric triple roots. Lower-degree terms added to \(P\) give a common affine change of target coordinates by using the five earlier coordinates. The following statement uses offsets in the coordinates after removing those terms.

\pdfbookmark[2]{Theorem 16.10}{res58}\hypertarget{hitres58}{}
\begin{statement554}[binary cubics]

The ordered sum map has separable degree twelve. For \(m\) distinct translates of \(S_P\) the omitted fraction, up to an additive error \(O(m6^m q^{-1/2}+m^2/q)\) with absolute constants, is given as follows.

\end{statement554}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(P\) has at least two distinct geometric factors, the answer is the product of \(L(j_\alpha)\) in \hyperlink{hitres51}{Theorem 16.3} with exactly the same projection classes.
\item
For \(P=\lambda L^3\) choose \(x=L\) as the first input coordinate, transform the first and second moments accordingly and rescale \(h\) by \(\lambda^{-1}\). Apply the same linear map to every offset. This gives \(P=x^3\) even for a noncube \(\lambda\). Make a bipartite graph. The left vertices are the distinct offsets on \((l,m_1,n,o,k)\), the right vertices the distinct offsets on \((l,n,h)\). Each translate joins its two projections. Select each left vertex independently with probability \(1/2\) and each right vertex independently with probability \(1/6\), all choices mutually independent. The answer is the probability that no edge has both ends selected.
\end{enumerate}

In particular, the respective one-sum limits are \(31/36\) and \(11/12\). In both cases \(E_3(V_P)\asymp q^6\). The least number of translates for a covering union is of order \((\log q)^{1/3}\) and the minimum energy of such unions is of order \(q^6(\log q)^2\) for sufficiently large \(q\). These statements hold throughout \(p>3\).

\noindent\emph{Proof.} \par\medskip\noindent\textbf{Step 1. Centering and two directions.} Write \(P=\alpha x^3+\beta x^2y+\gamma xy^2+\delta y^3\) and keep \(A,B,C,\mu,\nu,G\) as in 16.1 and 16.3. Define \[
 3H=h-(3\alpha\mu+\beta\nu)n-2(\beta\mu+\gamma\nu)o
          -(\gamma\mu+3\delta\nu)k+6P(\mu,\nu).
\] Expanding about the mean gives \(3H=\sum_i P(X_i,Y_i)\). The mixed Fourier terms vanish upon summation, since their exponents are \(1\) or \(-1\) modulo three. Hence \(H=P(u,w)+P(v,z)\). On \(A\ne0\) put \[
 s=w/u,\quad t=z/v,\quad s+t=B/A,\quad st=C/A,\qquad
 L_s=P(1,s),\quad L_t=P(1,t).
\] The ordered pair \(s,t\) consists of the roots of \(AZ^2-BZ+C\). Let \[
 R=A^3 L_sL_t,\qquad F_P=H^2-4R,\qquad
 D_1+D_2=H,\quad D_1D_2=R .
\] In fact \(R\) is polynomial. If \(P=\lambda\prod_{j=1}^3(a_jx+b_jy)\) over the algebraic closure, then \[
 R=\lambda^2\prod_{j=1}^3(a_j^2 A+a_jb_j B+b_j^2 C).
\] On \(AGR F_P\ne0\) choose the two orderings of \(s,t\), the two orderings of \(D_1,D_2\) and a root \(u^3=D_1/L_s\). Set \(v=A/u\), \(w=us\) and \(z=vt\). Then \(v^3L_t=D_2\). These choices recover exactly the ordered solutions, and each step is étale. This proves the asserted degree. It also puts the geometric splitting field inside a tower obtained by adjoining square roots and then cube roots of all the conjugate radicands. Its group has order prime to \(p\).

\par\medskip\noindent\textbf{Step 2. The rational test.} Put \[
 f_P(Z)=Z^3-3Z+2-H^2/R,\qquad
 g_P(Z)=Z^3-3Z+2-(L_s+L_t)^2/(L_sL_t).
\] The second cubic is used only for a form with at least two distinct factors. In addition to the preceding exclusions remove \(H=0\) and, in that case, \(L_s=\pm L_t\). These latter equations cut out proper closed subsets after clearing denominators since \(s,t\) are independent at the generic point and \(P(1,s)\) is then nonconstant. The total excluded proportion for \(m\) offsets is \(O(m/q)\).

Use \(\epsilon\) and the cyclic group \(T\) of \hyperlink{hitres50}{Proposition 16.2}. Frobenius must act on both ordered pairs by fixing them for \(\epsilon=1\) and exchanging them for \(\epsilon=-1\). For \(s,t\) the condition is \(\chi(G)=\epsilon\), and for \(D_1,D_2\) it is \(\chi(F_P)=\epsilon\). The discriminant of a cubic \(Z^3-3Z+2-(a+b)^2/(ab)\) is \[
            -27\left((a+b)(a-b)/(ab)\right)^2 .
\] For \(g_P\), \((L_s-L_t)/(s-t)\) is symmetric, so the condition on \(G\) is equivalent to \(n(g_P)\ne1\). The corresponding condition for \(f_P\) is \(n(f_P)\ne1\).

For compatible pairs the remaining equation in \(T\) is \[
             \tau^3=(D_1/D_2)(L_t/L_s).
\] Indeed \(\tau=u/v\). Conversely each such \(\tau\) gives \(u=D_1/(A L_s\tau)\), since squaring yields \(u^2=A\tau\) and thus \(u^3=D_1/L_s\). In the exchange case \(u^q=D_2\tau/(A L_t)=v\), and in the fixed case \(u^q=u\). This gives rational inverse Fourier coordinates. The cube test of Proposition 16.2 applied to the two ratios now gives exactly twelve solutions for two split cubics, six for two irreducible cubics, and zero otherwise. For \(P=x^3\), \(L_s=L_t=1\). There are twelve solutions precisely when \(\chi(G)=\epsilon\) and \(f_P\) splits, and zero otherwise.

\par\medskip\noindent\textbf{Step 3. Which tests in the last coordinate coincide?} Regard the first five raw coordinates as independent variables. For each translate the numerator \(9F_P\) has the form \((h-c)^2-36R\). It is absolutely irreducible. Indeed the displayed product for \(R\) has odd total degree three in the independent centered moments and therefore is not a square in their rational function field, even after adjoining the means. Apply Gauss's lemma in \(h\).

If the cubic has at least two distinct factors, equality of two such monic polynomials gives equality of centers and radii squared. The coefficients of \(n,o,k\) in the center recover the offsets on \(l,m_1\) because the matrix \[
          \begin{pmatrix}3\alpha&\beta\\2\beta&2\gamma\\
                    \gamma&3\delta\end{pmatrix}
\] has rank two. A kernel vector would give a vanishing directional derivative of \(P\), which in adapted coordinates and degree less than \(p\) forces a pure power. With those offsets fixed, equality of the radii says that a fixed translation of \(A,B,C\) preserves the factored polynomial \(R\). Each translated linear factor must have zero constant term by unique factorization. With three distinct factor directions the resulting three linear equations are independent, since three distinct points of the quadratic Veronese conic are noncollinear.

With a double factor one cannot infer this independence. Make an invertible change over the algebraic closure taking \(P\) to \(x^2y\) up to scaling. This changes the first moments linearly and the second moments by the corresponding symmetric square. Now \(R=A^2C\) up to scaling and its periods can change \(B\). Equality of the radii fixes the offsets on \(n,k\), and equality of the centers fixes the offset on \(o\) by the coefficient \(2\mu\) in the center. Finally the constant term fixes the offset on \(h\) in both cases. For \(P=x^3\) the radius uses \(A^3\), while \(3H=h-3\mu n+6\mu^3\). The coefficients recover exactly the offsets on \(l,n,h\). This proves the right-vertex identification.

\par\medskip\noindent\textbf{Step 4. Average over \(h\) first.} Outside \(O(m^2q^4)\) exceptional choices of the first five coordinates the distinct retained quadratics \(9F_P\) have simple roots and pairwise disjoint zero sets. This follows from the nonzero discriminants and pairwise resultants just proved, all of bounded degree. For each such slice the geometric group of each \(f_P\) over the \(h\)-line is \(S_3\). A rational root would have a pole at infinity of order \(2/3\), impossible. The discriminant has square class \(-3F_P\) and has simple zeros. The distinct zero sets give independent sign classes and hence the full direct product as in 16.4, Step 2. Remove infinity, the discriminant zeros and the zeros of the \(H\)'s.

Thus for fixed first five coordinates the right tests may be averaged as independent uniform permutations, with the quantitative error detailed below. For forms with at least two distinct factors this replaces all edges at a left vertex of size \(j\) by the function \[
     1-\big(1-(5/6)^j\big)I(g_P)-\big(1-(2/3)^j\big)J(g_P)
\] using the indicators of 16.4. In the pure case each right vertex succeeds precisely at the identity. For a fixed set of selected right vertices all their left neighbors must fail.

\par\medskip\noindent\textbf{Step 5. Average over \(k\).} The left tests depend only on the first five coordinates. Keep one per distinct projected offset. The polynomials \(G\) are linear in \(k\) with distinct roots on all but \(O(m^2q^3)\) choices of \(l,m_1,n,o\) by 16.4, Step 1. For pure powers their signs therefore have the requisite independent uniform means, by the quadratic character bound or by the product of degree-two covers.

In the remaining case we verify geometric irreducibility of each \(g_P\) on this second line. Make a common invertible change of input coordinates over \(\mathbb F_q\) so that \(P(0,1)\ne0\), possible since there are at most three root directions. The change is an invertible linear transformation of the first five coordinates and preserves their equality classes. Use these coordinates from Step 1 onward. With \(A\ne0\) fixed, \(s+t=B/A\) is fixed and \(st=C/A\) varies linearly in \(k\). Over the algebraically closed constant field the quadratic extension obtained by adjoining \(s,t\) is the rational function field in \(s\), with \(t=B/A-s\). Exclude the finitely many values of \(B/A\) that are sums of two geometric roots of \(P(1,Z)\), allowing the same root twice even when simple. These exclusions cost \(O(mq^3)\) outer choices. Then \(L_s/L_t\) has a zero of order one or two at a root of \(P(1,s)\), since \(P\) is not a pure power. It cannot be a cube.

If \(g_P\) had a rational root \(z_0\), solve \(y+y^{-1}=z_0\) in an extension of degree at most two of that rational function field. Then \(y^3\) equals \(L_s/L_t\) or its inverse. A noncube cannot acquire a cube root in a quadratic extension, since the cubic binomial is irreducible. This proves irreducibility. The geometric discriminant class is \(G\), since the other factors are squares in the rational function field and the constant field is algebraically closed. The distinct simple roots of the \(G\)'s give the full product of \(S_3\) groups again. Delete poles, discriminant zeros, the excluded loci of Step 2 and infinity. All have bounded degree per test. In particular \(L_s/L_t\) is nonconstant by the zero just exhibited, so \(L_s=\pm L_t\) does not hold identically. The left average of the displayed function is \(L(j)\).

\par\medskip\noindent\textbf{Step 6. Error and covering.} In both averages the geometric product fills the arithmetic permutation group. On either line only \(O(m)\) points have been deleted, and the covers are tame. Apply 16.4, Step 4. On the first line, after fixing the left outcomes, each retained right test costs at most three in the permutation-character expansion, for it is \(1\), \(1-I\) or \(1-J\). On the second line the displayed function costs at most four per vertex. For pure powers first average the right vertices under the uniform model, then use a convex combination of products of left failures. A sign indicator costs at most two, by writing the identity indicator of the group of order two as half its regular character and its complement as one minus that indicator. Exceptional slices of Step 4 can be restored at cost \(O(m^2/q)\) before averaging over \(k\), since the modeled probabilities are bounded by one. The two errors add, giving the asserted bound.

Energy follows from \hyperlink{hitres56}{Theorem 16.8}. The lower covering orders follow from \hyperlink{hitres53}{Theorem 16.5}, while Step 1 verifies the prime-to-\(p\) hypothesis of \hyperlink{hitres55}{Lemma 16.7} even at \(p=5,7,11\). Thus its upper construction and the union inequality give both matching orders. \qed

\par\smallskip\noindent\textbf{Two translates.} For \(P=x^3\) the two limiting omission probabilities when only \(k\) or only \(h\) is shifted by a nonzero constant are respectively \(7/8\) and \(61/72\). The first pair shares its right vertex and the second shares its left vertex. When both projections differ the limit is \((11/12)^2\). For \(P=x^2y\) the corresponding \(k,h\) limits are \((31/36)^2\) and \(55/72\). The tests depend on which moments the shift preserves, even for an identical number of translates.

\par\smallskip\noindent\textbf{Scope.} This theorem allows any one fixed nonzero binary cubic and arbitrary translates in a common frame. A list built from different cubic forms has no such joint law proved here. The projection test of Theorem 16.4 still applies under its sign condition.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.

\end{document}